\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,bm}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks
\setlist[enumerate]{itemsep=2pt,topsep=3pt}
\setlist[itemize]{itemsep=2pt,topsep=3pt}
\hypersetup{
  pdftitle={A Planet's Gravity Field Sets an Exact Floor for the Stress Inside It, Whatever Its Material Law},
  pdfauthor={Dave Goel}
}

\newtheorem{masterlemma}{Master Lemma}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}{Theorem}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\dd}{\mathrm{d}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\MoI}{\mathrm{MoI}}
\newcommand{\vM}{\mathrm{vM}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\fl}{\mathrm{fl}}
\newcommand{\hyd}{\mathrm{hyd}}
\newcommand{\solid}{\mathrm{solid}}
\newcommand{\fluid}{\mathrm{fluid}}
\newcommand{\harm}{\mathrm{harm}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\nl}{\mathrm{nl}}
\newcommand{\rms}{\mathrm{rms}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\R}{\mathbb{R}}

\title[Stress and pressure inside planets]{A Planet's Gravity Field Sets an Exact Floor for the Stress Inside It, Whatever Its Material Law}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize\fontencoding{T1}\selectfont $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25774421}{December 30, 2026, 03:25 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/LFWCG.ZVZKK}{mathpreprints.org/LFWCG.ZVZKK}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Spacecraft measure the gravity field of a planet from outside, but infinitely many interiors fit the same field, and the material law of rock or ice at depth is not known. We prove exact three-dimensional inequalities for the interior that hold for every material law. The first group concerns static equilibrium linearized around a given layered spherical reference planet, with density anomalies of any form. Every gravity harmonic of degree at least two that differs from the first-order response of a fluid planet to rotation and tides forces a definite amount of deviatoric stress, on solid regions of any shape. On spherical shells the bound for finitely many harmonics is the exact infimum, if the reference density is twice continuously differentiable in each layer and no limit is set on the density anomaly or the topography. Surface topography needs stress in a spherical shell even when it leaves no trace in the gravity field, if no external force acts in the same harmonic, the interfaces of the reference planet are not deflected, and the density anomaly is bounded in $L^s$ for some $s>1$; for $s=1$ this fails. A strength limit bounds how deep the top of the stressed region can lie. The second group needs no linearization. We split the gravitational self-energy of any bounded density exactly and bound it sharply from below by mass, radius and moment of inertia. For a body in static equilibrium that rotates about a principal axis, this bounds the mean pressure from below without an equation of state. We apply the bounds to spacecraft data for eight bodies, with gravity coefficients reduced in magnitude by three standard deviations and fixed reference models. If no deviatoric stress is carried below the outer solid shell, the linearized bounds require a root-mean-square von Mises stress of at least 7.73 MPa in the shell of Mars, 2.83 MPa in Earth, 2.49 MPa in Venus, 1.10 MPa in the Moon, and 4.58 kPa in a 30 km thick ice shell of Enceladus. For the seismic reference model of Earth without its ocean, the pressure bound gives 75.93 GPa; the mean pressure of that model is 76.63 GPa.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright\fontencoding{T1}\selectfont Public chronology (UTC; \href{https://mathpreprints.org/LFWCG.ZVZKK}{mathpreprints.org/LFWCG.ZVZKK} and \href{https://github.com/david44hello/paper_planetary_stress_laws/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 03:25 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25774421}{doi:10.5281/zenodo.25774421} (latest \href{https://doi.org/10.5281/zenodo.25774420}{25774420}) \textperiodcentered{} \href{https://github.com/david44hello/paper_planetary_stress_laws/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_planetary_stress_laws/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

Spacecraft have measured the gravity fields and the shapes of the terrestrial planets, the Moon, icy moons and large asteroids with great precision~\citep{Kvas2021,Konopliv2013,Konopliv2020,Genova2019,Konopliv1999,Konopliv2018,Konopliv2014,Park2024,Smith2010,Wieczorek2024_Mars}. What do these exterior data say about the forces inside? Two obstacles stand in the way. Infinitely many distributions of density have the same exterior gravity field. And the material law of rock or ice at depth is not known: it may be elastic, viscous, plastic, or a mixture. This paper proves inequalities that avoid both obstacles. They use only Newton's law of gravity and the balance of forces, so they hold for every material law. What they need to know about the density is stated in each theorem: a layered reference planet in the linearized theorems, and mass, radius and moment of inertia in the nonlinear bound for energy and pressure.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig1_solar_system_stress.pdf}
  \caption{What the measured gravity fields demand of eight bodies: linearized theory of Theorem~\ref{thm:1}, gravity coefficients reduced in magnitude by three standard deviations ($-3\sigma$), layered reference models held fixed, no deviatoric stress below the base of the outer solid shell. (a)~Blue (\texttt{Sym-free}): minimum root-mean-square von Mises stress in the solid shell, computed only from gravity harmonics that vanish in every fluid equilibrium with the symmetry of the forcing (Section~\ref{sec:data}), so that no hydrostatic model has to be subtracted. Solid orange: the minimum from all degrees $\ell\ge 2$ after subtraction of the first-order hydrostatic field, for the slowly rotating Moon, Mercury and Venus. Hatched: the same quantity for the five faster rotators, where second-order effects of rotation contaminate it; there it is a diagnostic, not a lower bound. Green: numerical estimates of the lower bound for the peak stress (uniform reference planet, $\ell=3$--$20$). For Ceres, Vesta and Enceladus, the nonlinear effects of rotation and tides on the blue bars are not quantified. (b)~Enceladus: the minimum stress in the floating ice shell against its thickness $d_{\mathrm{ice}}$, from the nominal gravity coefficients (thick green line) and at $-3\sigma$ (lower edge of the green band), and the minimum of the average over ice and rocky core together when the core may also carry stress (dotted). Orange and blue dashed lines: linearized diagnostic of degrees $\ell=2,3$. Crosses: the signal that first-order subtraction would report for a stress-free fluid body. Gray band: thickness $30\pm 3\,\mathrm{km}$ of~\citep{Park2024}.}
  \label{fig:1}
\end{figure}

\begin{table}[t]
\centering
\caption{What was known and what this paper adds. References and details are in Section~\ref{sec:earlier}.}
\label{tab:known}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}@{}}
\toprule
Question & Known before & Added here \\
\midrule
Stress forced by gravity & Whole-body averages for degree $\ell=2$; for all degrees, an exact relation between gravity and stress in layered spheres~\citep{ValetteChambat2004}, and a least-squares inversion for the smallest stresses in the Moon~\citep{ChambatValette2008} & Lower bounds for root-mean-square and peak stress in all degrees $\ell\ge 2$, on solid regions of any shape; exact infimum on spherical shells for finitely many harmonics (Theorem~\ref{thm:1}) \\
\addlinespace
Topography without a gravity signal & Minimum-stress models of isostasy for spherical shells & On spherical shells, without external forcing and without deflected interfaces: the stress has a positive lower bound under any $L^{q'}$ bound on the density contrast with $q'>1$; false for $q'=1$ (Theorem~\ref{thm:2}) \\
\addlinespace
Depth of support & Bounds on the depth of the density anomaly (ideal bodies) & A separate bound on the depth of the stress; both cannot be confined together; a sharper bound for each gravity harmonic if the density does not increase outward (Theorem~\ref{thm:3}) \\
\addlinespace
Energy and mean pressure & Energy of spherical harmonics and of surface layers; equilibrium measures of confined Coulomb gases & Exact splitting of the energy for any density in a ball; sharp lower bound at fixed moment of inertia; mean pressure without an equation of state (Theorem~\ref{thm:4}) \\
\addlinespace
Beyond linearization & Exact virial identities for degree $\ell=2$ & Exact identity for every degree $\ell\ge 2$, with a conditional bound for its quadratic interior term; stress left for the shell when a solid core has limited strength (Theorem~\ref{thm:5}) \\
\addlinespace
\bottomrule
\end{tabular}
\end{table}

\subsection{The results in plain words}
The simplest case shows the form of the stress bound. Take a homogeneous reference planet with density $\bar{\rho}$, radius $R$ and surface gravity $g_s$, and suppose that the deviatoric stress $\boldsymbol{\tau}$ (the part of the stress that is not pressure) is carried only by the solid shell $\eta R<r<R$. Its size is measured by the von Mises stress $\sigma_{\vM}=\sqrt{3/2}\,\|\boldsymbol{\tau}\|_F$, where $\|\cdot\|_F$ is the Frobenius norm. Let $\Delta\bar{C}_{\ell m}$ be the non-hydrostatic part of the $4\pi$-normalized gravity coefficient of degree $\ell$ and order $m$, that is, the measured coefficient minus the first-order response of a fluid planet to the same rotation and tides. Then the root-mean-square von Mises stress $\sigma_{\vM,\rms}$ in the shell satisfies
\begin{equation}
  \sigma_{\vM,\rms}^2 \;\ge\; \frac{2\,(\bar{\rho} g_s R)^2}{1-\eta^3}\sum_{\ell=2}^\infty \frac{\ell(\ell-1)}{(2\ell+1)(1-\eta^{2\ell-1})}\sum_{m=-\ell}^\ell \Delta\bar{C}_{\ell m}^2 .
  \label{eq:intro_law}
\end{equation}
The thinner the shell, the larger the stress. For a layered reference planet the same bound holds with other coefficients, which come from one ordinary differential equation for each degree. We prove five theorems.
\begin{itemize}
  \item \emph{Theorem~\ref{thm:1}: gravity forces stress.} Every non-hydrostatic gravity harmonic of degree $\ell\ge 2$ requires deviatoric stress, with explicit lower bounds for its root mean square and its peak, on solid regions of any shape, connected or not. On a spherical shell and for finitely many harmonics, the root-mean-square bound is the exact infimum if the reference density is piecewise $C^2$ and density and topography are otherwise free. If the reference density does not increase outward and one of the harmonics is not zero, no equilibrium with bounded density reaches the bound. For a given strength of the material, the shell has a minimum thickness.
  \item \emph{Theorem~\ref{thm:2}: topography needs stress even without a gravity signal.} Light roots under mountains can cancel their gravity, and then Theorem~\ref{thm:1} gives nothing. We consider one harmonic of the topography that is not zero, while the same harmonic of the gravity field is zero and neither external forces nor internal interfaces act in it. The stress in a spherical shell is then bounded from below by a positive number as soon as the internal density contrast is bounded in $L^{q'}$ for some $q'>1$. With a bound in $L^1$ only, this is false: the infimum is zero as soon as the bound allows such a topography at all.
  \item \emph{Theorem~\ref{thm:3}: depth.} A bound on the density contrast limits how deep the whole density anomaly can lie, and a bound on the strength limits how deep the top of the stressed region can lie. These are two different problems: for a harmonic of degree $\ell\ge 2$ without external forcing, density anomaly and stress cannot both be confined to a smaller ball unless the harmonic is zero. Part (b) uses no linearization: if the density does not increase outward along any ray, the elementary bound for each gravity harmonic becomes sharper by the factor $3/(\ell+3)$.
  \item \emph{Theorem~\ref{thm:4}: energy and pressure, without linearization.} For any bounded nonnegative density inside a ball of radius $R$, the gravitational self-energy splits exactly into a radial part, a part determined by the exterior gravity field, and a nonnegative rest. A harmonic $\bar{C}_{\ell m}$ of degree $\ell\ge1$ contributes at least $(2\ell+1)\frac{GM^2}{2R}\bar{C}_{\ell m}^2$. The radial part has a sharp lower bound in terms of mass, radius and moment of inertia. For a body in exact static equilibrium that rotates about a principal axis, this gives a lower bound for the mean pressure, for every equation of state and every deviatoric stress.
  \item \emph{Theorem~\ref{thm:5}: how far linearization can be trusted.} In the exact equations, the identity behind Theorem~\ref{thm:1} has additional terms: one that is quadratic in the unknown interior gravity perturbation, and others that contain the exterior field and the rotational and tidal forces. The exterior gravity field determines the boundary term. The other terms we bound in terms of the $L^2$ norm of the density anomaly, and we show why exterior gravity alone cannot replace this information. For a body with a solid core of limited strength, we bound from below the stress that is left for the shell.
\end{itemize}
Theorems~\ref{thm:1}, \ref{thm:2} and~\ref{thm:3}(a) are statements about static equilibrium linearized around a spherical reference planet. Theorems~\ref{thm:3}(b), \ref{thm:4} and~\ref{thm:5} concern the exact equations. The proofs are analytical and do not use a computer. Section~\ref{sec:data} evaluates the bounds with data for Mercury, Venus, Earth, the Moon, Mars, Ceres, Vesta and Enceladus (Fig.~\ref{fig:1}, Tables~\ref{tab:thm1} and~\ref{tab:thm4}) and tests the formulas numerically on three-dimensional grids.

\subsection{Earlier work}
\label{sec:earlier}
Classical bounds have overcome parts of the non-uniqueness in three largely separate traditions:
\begin{enumerate}
  \item \emph{Mechanical stress lower bounds and virtual work:} Jeffreys~\citep{Jeffreys1943,Jeffreys1976} examined inelastic loading across harmonic degrees $\ell = 2, 3, 10, 30$ while excluding stress differences inside interior fluid radii ($0.545 R$ and $0.9 R$), and Caputo~\citep{Caputo1965} and McKenzie~\citep{McKenzie1967} developed minimum-strength bounds for prescribed surface loads and gravity anomalies. Backus~\citep{Backus1967} established the spherical tensor-harmonic classification of equilibrium stress fields in spherical shells. For self-gravitating compact stars, Johnson-McDaniel \& Owen~\citep{JohnsonMcDaniel2013} (Eqs.~12--23) derived a quadrupole stress-to-multipole kernel with cancellation of density-gradient terms, while Chandrasekhar~\citep{Chandrasekhar1969}, Holsapple~\citep{Holsapple2001,Holsapple2004}, and Kiss \& Farkas-Tak\'{a}cs~\citep{Kiss2026} developed whole-body virtual-work stress averages, yield-criterion restrictions, and degree-$\ell=2$ tensor-virial diagnostics for rotating triaxial and differentiated bodies (with~\citep{Kiss2026} emphasizing the ambiguity of partitioning stress between a core and outer shell when core strength is unconstrained).
  \item \emph{Spherical isostasy and minimum-stress shells:} Artyushkov~\citep{Artyushkov1973}, Turcotte et al.~\citep{Turcotte1981}, Dahlen~\citep{Dahlen1981,Dahlen1982}, Valette \& Chambat~\citep{ValetteChambat2004} (who formulated rheology-free relations between exterior gravity and general internal deviatoric stresses) and Chambat \& Valette~\citep{ChambatValette2008} (who introduced the continuous potential-over-gravity variable $h_\phi = \delta\phi/g$ with interface jump cancellation across layered crust, mantle, and core density discontinuities and derived the all-degree rheology-free gravity--stress integral for transversely isotropic deviatoric stresses, Eqs.~12, 15, 18, 20--21, and~30, applied to the Moon up to $\ell=20$), Beuthe, Rivoldini \& Trinh~\citep{Beuthe2016}, and Beuthe~\citep{Beuthe2021} developed spherical gravity--topography stress interpretations and minimum-stress isostatic formulations for lithospheres and floating ice shells (distinct from equal-pressure compensation models such as Hemingway \& Matsuyama~\citep{Hemingway2017}).
  \item \emph{Kinematic gravity inversion, modified tidal potentials, and constrained Coulomb/gravitational self-energy:} Bott \& Smith~\citep{BottSmith1958}, Parker~\citep{Parker1974,Parker1975}, and Ander \& Huestis~\citep{AnderHuestis1987} proved the bang-bang ``ideal-body'' theorem bounding minimum density contrast and maximum burial depth from exterior gravity alone. In relativistic and Newtonian tidal theory, Yip \& Leung~\citep{Yip2017} (Sec.~5, Eqs.~20--24) introduced a continuous modified tidal variable proportional to $H/m(r)$ whose radial derivative cancels across internal density discontinuities. Separately, Chandrasekhar~\citep{Chandrasekhar1969} and Rubincam~\citep{Rubincam1979} analyzed spherical and spherical-harmonic gravitational self-energy $|W|$ (with an equivalent $(2\ell+1)$ harmonic coefficient appearing for surface mass sheets in~\citep{Rubincam1979}), while Cunden et al.~\citep{Cunden2019} (Theorem~4) characterized equilibrium measures for hard-wall Coulomb gases with uniform bulk and surface-charge components.
\end{enumerate}

Some elements of our proofs have known counterparts. The tidal variable $H/m(r)$ of Yip and Leung~\citep{Yip2017} has a radial derivative without a jump where the density jumps, as our function $u_\ell$ has, and Johnson-McDaniel and Owen~\citep{JohnsonMcDaniel2013} found the corresponding cancellation for degree $\ell=2$ in compact stars. For Theorem~\ref{thm:4}, the factor $2\ell+1$ is known for mass layers on a sphere~\citep{Rubincam1979}, and minimizers of the same structure are known for confined Coulomb gases~\citep{Cunden2019}; we prove the splitting for every bounded density in a ball, the lower bound at fixed moment of inertia, and the bound for the mean pressure.

During the preparation and submission of this manuscript, we learned that Valette and Chambat~\citep{ValetteChambat2004,ChambatValette2008} had also derived the exact relation between gravity and stress from which our stress bounds start. Our result was derived independently, and answers a question that theirs leaves open: how small the stress can possibly be, in solid regions of any shape, with exact answers for spherical shells, and with further laws for depth, energy and pressure. Specifically, around a layered, spherical, hydrostatic reference planet, they express each harmonic of the geoid as a radial integral of the deviatoric stress, for general stress in~\citep{ValetteChambat2004} (Eq.~75) and for transversely isotropic stress in~\citep{ChambatValette2008} (Eq.~30). The weight in the integral comes from the regular solution of the homogeneous Clairaut system for the perturbation of the potential divided by gravity, $h_\phi=\delta\phi/g$. Our linearized identity~\eqref{eq:L0_id} is a three-dimensional form of their relation, and our function $u_\ell$ is their variable up to a constant factor. In the other direction, Chambat and Valette use the relation in a regularized least-squares inversion for the smallest stresses that fit the gravity and topography of the Moon, and obtain the stress differences at several depths, which our bounds do not give. They do not prove a lower bound. Our bounds rest on the vector fields that belong to this variable: divergence-free test fields with bounded strain on the whole ball, for every degree $\ell\ge 2$ and every positive piecewise-$C^1$ reference density. These fields lead to the lower bounds on solid regions of any shape, the proofs of sharpness and non-attainment, the bounds on the depth of the stress, and the exact nonlinear identity. The same construction with other radial functions gives the bounds for topography without a gravity signal.

\section{Idea of the Proof}
\label{sec:idea}
\emph{One test field for each harmonic.} Move the material of the planet by a small divergence-free displacement $\mathbf{w}$. In equilibrium, the work of the deviatoric stress, $\int\boldsymbol{\tau}:\mathbf{D}(\mathbf{w})\,\dd V$ with the strain $\mathbf{D}(\mathbf{w})$, equals the work of gravity. For a general $\mathbf{w}$ this work contains the unknown density. For each harmonic $(\ell,m)$ there is one choice for which all unknown interior terms cancel. In a fluid planet, a tide of degree $\ell$ changes the potential by a multiple of a function $y_\ell(r)$ times the harmonic, and it lifts the level surfaces by $u_\ell=y_\ell/g_0$ times the harmonic, where $g_0$ is the gravity of the reference planet. We let $\mathbf{w}$ have this radial part and choose the tangential part so that the divergence is zero. The unknown density, the pressure and the topography of all interfaces then drop out, and what remains is one boundary term: the measured gravity coefficient (Master Lemma~\ref{lem:master0}). At a jump of the density both $y_\ell$ and $g_0$ have a kink, and the kinks cancel in the quotient. Therefore the strain of $\mathbf{w}$ is bounded, and no artificial forces appear at the interfaces.

\emph{Stress (Theorem~\ref{thm:1}).} The Cauchy--Schwarz inequality turns the identity into a bound for the mean square of the stress, and H\"older's inequality into a bound for its peak. On spherical shells, the strains of different harmonics are orthogonal, and the bounds add up. Equality needs a stress proportional to the strain of $\mathbf{w}$, but in general such a stress violates the traction conditions at the surface and at the interfaces. We cut it off in layers of thickness $\epsilon$ there and let the density restore equilibrium. As $\epsilon\to 0$ the stress converges to the optimal one, which proves that the bound is sharp, while the density in the layer below the surface grows without limit. If the reference density does not increase outward, the optimal stress always has a tangential traction at the surface, and no equilibrium with bounded density reaches the bound.

\emph{Topography and depth (Theorems~\ref{thm:2} and~\ref{thm:3}).} With a test field concentrated near the surface, the internal density no longer cancels, but H\"older's inequality with $q'>1$ makes its weight as small as we like, while the load of the topography keeps its full weight. For $q'=1$, a thin layer of density just below the surface balances the load, and the stress tends to zero. For the depth, the strain energy of $\mathbf{w}$ in a ball of radius $R_a$ falls like $R_a^{2\ell-1}$ in a homogeneous reference planet, so stress that is confined to a small ball must be large. If the density does not increase outward, it is on each ray a superposition of homogeneous segments $0<r<a$ with $a\le R$. For each segment, the moment of degree $\ell$ is at most $3R^\ell/(\ell+3)$ times its mass, which gives the factor. Jensen's inequality gives a matching lower bound for the moment on each ray.

\emph{Energy (Theorem~\ref{thm:4}).} Inside the ball we split the potential into the harmonic function with the same boundary values and a rest that vanishes on the boundary. The two parts are orthogonal in energy. The exterior field contributes $\ell+1$ and the harmonic part inside contributes $\ell$, which gives $2\ell+1$. The radial part is a convex problem for the enclosed mass, with the moment of inertia as a linear constraint, and its minimizer is explicit. The virial theorem turns the energy into the mean pressure; the deviatoric stress drops out because its trace is zero.

\emph{Exact equations (Theorem~\ref{thm:5}).} We use the same test field in the exact equations. The gravity of the perturbation acting on itself is the divergence of a Maxwell-type stress tensor, which gives the quadratic terms. Their interior part is bounded by the energy splitting of Theorem~\ref{thm:4} and the first eigenvalue of the Laplacian in the ball.

\section{Conventions, Function Spaces, and Stress Dual Norms}
\label{sec:setup}

\subsection{Domain, Reference Stratification, and Solid--Fluid Partition}
Let $B_R = \{\mathbf{x}\in\R^3 : |\mathbf{x}| < R\}$ ($R > 0$) be a reference sphere containing the planetary body $\Omega \subseteq B_R$. In linearized Theorems~\ref{thm:1}--\ref{thm:3}(a), $B_R$ is the mean-radius reference sphere with linearized surface topography $h(\hat{\mathbf{x}})$ on $\partial B_R$; in fully nonlinear Theorems~\ref{thm:3}(b) and~\ref{thm:4}--\ref{thm:5}, $B_R$ is any circumscribing Brillouin sphere containing $\Omega$. Let $\Omega_{\solid} \subseteq B_R$ be any Lebesgue-measurable subset (possibly disconnected or laterally varying in thickness) representing the stress-supporting solid regions (mantle, lithosphere, solid inner core, or floating ice shell), and let $\Omega_{\fluid} = B_R \setminus \Omega_{\solid}$ be its complement (inviscid fluid outer core, subsurface ocean, or exterior vacuum $B_R \setminus \Omega$), where the deviatoric Cauchy stress vanishes almost everywhere: $\boldsymbol{\tau} \equiv \mathbf{0}$ a.e.\ on $\Omega_{\fluid}$.

Let $\rho_0 : [0, R] \to (0, \infty)$ satisfy our standing reference hypothesis ($\mathbf{H}_{\mathrm{ref}}$): $\rho_0$ is strictly positive ($\inf_{[0,R]} \rho_0 > 0$, in particular $\rho_0(0^+) > 0$ and $\rho_0(R^-) > 0$) and piecewise $C^1$ on a finite partition $0 = r_0 < r_1 < \dots < r_K < r_{K+1} = R$ in the sense that each open-layer restriction $\rho_0|_{(r_{k-1}, r_k)}$ admits a $C^1([r_{k-1}, r_k])$ extension to both endpoints (written concisely as piecewise-$C^1$ on $[r_{k-1}, r_k]$), with finite jumps $\Delta\rho_0(r_k) \equiv \rho_0(r_k^+) - \rho_0(r_k^-)$ at internal interfaces and $\rho_0(r) \equiv 0$ for $r > R$. Define the enclosed mass $M_0(r) = 4\pi \int_0^r \rho_0(s) s^2\,\dd s$, radial gravity $g_0(r) = G M_0(r)/r^2 > 0$ ($r\in(0,R]$), hydrostatic potential $\Phi_0'(r) = -g_0(r)$, and hydrostatic pressure $p_0'(r) = -\rho_0(r) g_0(r)$ with $p_0(R)=0$. Near the origin, $h_0(r) \equiv g_0(r)/r \in C^1([0, r_1])$ satisfies $h_0(0^+) = \frac{4\pi G}{3}\rho_0(0^+) > 0$. On each smooth layer $(r_{k-1}, r_k)$, Gauss's law gives
\begin{equation}
  g_0'(r) + \frac{2}{r} g_0(r) = 4\pi G \rho_0(r), \qquad \mathcal{L}_1 g_0(r) = 4\pi G\rho_0'(r), \qquad [g_0']_{r_k^-}^{r_k^+} = 4\pi G\,\Delta\rho_0(r_k),
  \label{eq:gauss}
\end{equation}
where $\mathcal{L}_\ell \equiv r^{-2}\frac{\dd}{\dd r}(r^2\frac{\dd}{\dd r}) - L_\ell r^{-2}$. For every $\ell \ge 2$, the distributional Clairaut--Radau Robin quadratic form
\begin{equation}
  \begin{aligned}
    \mathcal{Q}_\ell^{\mathrm{Robin}}[y]
    &\equiv \int_0^R \left[ r^2 (y'(r))^2 + L_\ell\, y(r)^2 \right] \dd r
      + \int_{(0, R)} \frac{4\pi G r^2}{g_0(r)} y(r)^2\,\dd\rho_0(r) \\
    &\quad + R\left((\ell+1) - \frac{4\pi G\rho_0(R^-) R}{g_0(R)}\right) y(R)^2,
  \end{aligned}
  \label{eq:Hstab}
\end{equation}
with $\dd\rho_0(r) = \rho_0'(r)\,\dd r + \sum_{k=1}^K \Delta\rho_0(r_k)\,\delta_{r_k}(r)$, transforms identically under the ground-state substitution $y = g_0 u$ (proved in Master Lemma~\ref{lem:master0}, Step~1) into the strictly positive-definite form
\begin{equation}
  \mathcal{Q}_\ell^{\mathrm{Robin}}[g_0 u] = \int_0^R g_0(r)^2\big[r^2 (u'(r))^2 + (L_\ell - 2) u(r)^2\big]\,\dd r + R(\ell - 1)\,g_0(R)^2 u(R)^2 > 0
  \label{eq:Hstab_pos}
\end{equation}
for every nonzero admissible $u$ and \emph{every} positive profile $\rho_0$ satisfying $\mathbf{H}_{\mathrm{ref}}$ (without needing $\rho_0' \le 0$). Where additional smoothness (piecewise $C^2$) or radial monotonicity ($\rho_0' \le 0, \Delta\rho_0 \le 0$) is required, we state it explicitly.

\subsection{Spherical-Harmonic and Geodesy Normalizations}
Let $\{Y_{\ell m}(\hat{\mathbf{x}})\}_{\ell\ge 0,\, |m|\le\ell}$ be real unit-sphere orthonormal spherical harmonics ($\int_{S^2} Y_{\ell m} Y_{\ell' m'}\,\dd\Omega = \delta_{\ell\ell'}\delta_{mm'}$, $-\Delta_{S^2} Y_{\ell m} = L_\ell Y_{\ell m}$ with $L_\ell \equiv \ell(\ell+1)$), and let $\bar{Y}_{\ell m} \equiv \sqrt{4\pi}\,Y_{\ell m}$ denote the standard $4\pi$-normalized geodesy harmonics ($\frac{1}{4\pi}\int_{S^2} \bar{Y}_{\ell m}^2\,\dd\Omega = 1$, NASA PDS \texttt{SHADR} and GFZ \texttt{ICGEM} convention). Outside $B_R$, the Newtonian potential $\Phi(\mathbf{x}) = G\int_{\R^3} \frac{\rho(\mathbf{x}')}{|\mathbf{x}-\mathbf{x}'|}\,\dd V'$ ($\Delta\Phi = -4\pi G\rho$, $\Phi \to 0$ at infinity) expands as
\begin{equation}
  \Phi(r, \hat{\mathbf{x}}) = \frac{GM}{r}\sum_{\ell=0}^\infty \left(\frac{R}{r}\right)^\ell \sum_{m=-\ell}^\ell \bar{C}_{\ell m}\,\bar{Y}_{\ell m}(\hat{\mathbf{x}}) = \sum_{\ell=0}^\infty \sum_{m=-\ell}^\ell \frac{4\pi G}{2\ell+1}\frac{Q_{\ell m}}{r^{\ell+1}} Y_{\ell m}(\hat{\mathbf{x}}) \qquad (r \ge R),
  \label{eq:pot_exp}
\end{equation}
where $\bar{C}_{\ell m}$ denotes cosine coefficients for $m \ge 0$ and sine coefficients $\bar{S}_{\ell,|m|}$ for $m < 0$. The unit-normalized multipole moment $Q_{\ell m} \equiv \int_{B_R} \rho(\mathbf{x}) r^\ell Y_{\ell m}(\hat{\mathbf{x}})\,\dd V$ (extended to $B_R^+ \equiv \bar{B}_R$ when surface mass sheets on $\partial B_R$ are present) satisfies the exact conversion
\begin{equation}
  \frac{Q_{\ell m}}{R^\ell} = \frac{2\ell+1}{\sqrt{4\pi}}\,M\,\bar{C}_{\ell m} \qquad (\ell \ge 0,\; |m| \le \ell), \qquad J_2 = -\sqrt{5}\,\bar{C}_{20}.
  \label{eq:Q_C_conv}
\end{equation}

\subsection{Deviatoric Stress Spaces and Exact Von Mises / Tresca Dual Norms}
Let $\R^{3\times 3}_{\mathrm{sym},0} = \{\mathbf{A}\in\R^{3\times 3} : \mathbf{A}^T=\mathbf{A},\, \tr(\mathbf{A})=0\}$ with Frobenius inner product $\mathbf{A}:\mathbf{B}=\tr(\mathbf{A}\mathbf{B})$ and norm $\|\mathbf{A}\|_F=(\mathbf{A}:\mathbf{A})^{1/2}$. Decomposing the symmetric Cauchy stress tensor uniquely as $\boldsymbol{\sigma} = -p\mathbf{I} + \boldsymbol{\tau}$ with $p = -\frac{1}{3}\tr(\boldsymbol{\sigma})$ and $\boldsymbol{\tau}\in L^2(\Omega_{\solid};\R^{3\times 3}_{\mathrm{sym},0})$, let $\lambda_1 \ge \lambda_2 \ge \lambda_3$ ($\sum\lambda_i = 0$) be the eigenvalues of $\boldsymbol{\tau}$. Define the \emph{von Mises equivalent stress} $\sigma_{\vM}(\boldsymbol{\tau}) \equiv \sqrt{\frac{3}{2}}\,\|\boldsymbol{\tau}\|_F$ and the \emph{Tresca maximum shear stress} $\tau_{\Tr}(\boldsymbol{\tau}) \equiv \frac{1}{2}(\lambda_1 - \lambda_3)$.

\begin{lemma}[Exact Von Mises and Tresca Dual Norms]
\label{lem:stress_duals}
For any $\boldsymbol{\tau}, \mathbf{D} \in \R^{3\times 3}_{\mathrm{sym},0}$ with ordered eigenvalues $\lambda_1 \ge \lambda_2 \ge \lambda_3$ and $d_1 \ge d_2 \ge d_3$,
\begin{enumerate}
  \item[\emph{(i)}] $\sigma_{\vM}(\boldsymbol{\tau}) \le 2\tau_{\Tr}(\boldsymbol{\tau}) \le \frac{2}{\sqrt{3}}\,\sigma_{\vM}(\boldsymbol{\tau})$, with left equality in uniaxial tension/compression and right equality in pure shear;
  \item[\emph{(ii)}] The exact dual norms on $\R^{3\times 3}_{\mathrm{sym},0}$ are
  \begin{equation}
    \sup_{\sigma_{\vM}(\boldsymbol{\tau}) \le 1} \boldsymbol{\tau}:\mathbf{D} = \sqrt{\frac{2}{3}}\,\|\mathbf{D}\|_F, \qquad \sup_{\tau_{\Tr}(\boldsymbol{\tau}) \le 1} \boldsymbol{\tau}:\mathbf{D} = 2\,\|\mathbf{D}\|_{\op} = 2\max(d_1, -d_3).
    \label{eq:dual_norms}
  \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\lambda_1 = \tau_{\Tr}+s$, $\lambda_3 = -\tau_{\Tr}+s$, $\lambda_2 = -2s$; the ordering $\lambda_1 \ge \lambda_2 \ge \lambda_3$ is equivalent to $|s| \le \frac{1}{3}\tau_{\Tr}$. Then $\|\boldsymbol{\tau}\|_F^2 = 2\tau_{\Tr}^2 + 6s^2 \in [2\tau_{\Tr}^2, \frac{8}{3}\tau_{\Tr}^2]$, proving~(i). In~(ii), the von Mises dual follows by Cauchy--Schwarz. For Tresca, von Neumann's trace inequality~\citep{HornJohnson2013} shows that $\max_{\tau_{\Tr}\le 1}\boldsymbol{\tau}:\mathbf{D}$ is achieved when $\boldsymbol{\tau}$ and $\mathbf{D}$ share an eigenbasis in matching order:
\[
  \max_{|s|\le 1/3}\big[(1+s)d_1 - 2s d_2 + (-1+s)d_3\big] = (d_1 - d_3) + \max_{|s|\le 1/3} s(-3 d_2) = (d_1 - d_3) + |d_2|,
\]
since $d_1 + d_3 = -d_2$. When $d_2 \ge 0$, $(d_1 - d_3) + d_2 = -2 d_3$; when $d_2 \le 0$, $(d_1 - d_3) - d_2 = 2 d_1$. In both cases the maximum equals $2\max(d_1, -d_3) = 2\|\mathbf{D}\|_{\op}$.
\end{proof}

\subsection{Further Notation}
\label{sec:notation}
We write $(x)_+=\max(x,0)$. $\nabla_S$ is the gradient on the unit sphere. On a spherical shell, $\boldsymbol{\tau}_{\ell m}$ is the component of $\boldsymbol{\tau}$ in the tensor spherical harmonics that belong to $Y_{\ell m}$. The superscript ``hyd'' marks the first-order response of a fluid planet, and ``NH'' marks non-hydrostatic parts, that is, differences from it. EOS stands for equation of state. A \emph{witness} is an admissible test function or test field that gives an explicit bound. $\Omega_0$ is the rate of rotation; for a body with tides, $M_p$ is the mass of the tide-raising primary, $a$ its distance, $\hat{\mathbf{e}}_S$ the unit vector towards it and $\phi_S$ its longitude, and $I_{\parallel z}$, $I_{\perp z}$ are the products of inertia of the axis $\hat{\mathbf{z}}$ with $\hat{\mathbf{e}}_S$ and with the equatorial direction perpendicular to $\hat{\mathbf{e}}_S$. $R_{\mathrm{ref}}$ is the radius to which published gravity coefficients refer, and $C_{22}^{\mathrm{un}}=\sqrt{5/12}\,\bar{C}_{22}$, $S_{22}^{\mathrm{un}}=\sqrt{5/12}\,\bar{S}_{22}$ are unnormalized coefficients. In Theorem~\ref{thm:1}(c), $A(r)=4\pi G r\rho_0(r)/g_0(r)$ and $f(r)=ru_\ell'(r)/u_\ell(r)$, $\tau^*_{rS,\ell m}$ is the radial factor of the tangential traction of the optimal stress $\boldsymbol{\tau}^*=\frac{b_{\ell m}}{\mathcal{E}_\ell(r_c,R)}\mathbf{D}(\mathbf{w}_{\ell m})$, and $\varphi$ is the cutoff function of the proof. In Theorem~\ref{thm:2}(c), $a=\alpha R^\ell/g_s$, and $h_{\ell m}^{\mathrm{unit}}=h_{\ell m}$ is the coefficient of the topography with respect to the orthonormal $Y_{\ell m}$. In Theorem~\ref{thm:5}, $j_1$ is the spherical Bessel function of order one, and $B_c=\int_{\Omega_c}\boldsymbol{\tau}:\mathbf{D}(\mathbf{w}_{\ell m})\,\dd V$.

\section{Master Lemma 0: 3D Clairaut--Cauchy Poloidal Duality}
\label{sec:lemma0}

\begin{masterlemma}[3D Clairaut--Cauchy Poloidal Duality, Exact Jump Cancellation, and Nonlinear Maxwell Identity]
\label{lem:master0}
Assume the standing hypotheses $\mathbf{H}_{\mathrm{ref}}$ of Section~\ref{sec:setup}. For every degree $\ell \ge 2$ and order $|m| \le \ell$:
\begin{enumerate}
  \item[\emph{(a)}] \emph{Clairaut--Poloidal Test Field, Exact Jump Cancellation, and $k_\ell^{\fl} > 0$.} The radial Clairaut--Radau Sturm--Liouville boundary-value problem on $(0,R)$,
  \begin{equation}
    \mathcal{L}_\ell y_\ell(r) - \frac{4\pi G\,\rho_0'(r)}{g_0(r)}\,y_\ell(r) = 0 \quad \text{on } (r_{k-1}, r_k),
    \label{eq:L0_ode}
  \end{equation}
  with center regularity $y_\ell(r) = r^\ell z_\ell(r)$ ($z_\ell \in C^1([0,r_1])$, $z_\ell(0) > 0$), continuity $[y_\ell]_{r_k^-}^{r_k^+}=0$ and derivative jump
  \begin{equation}
    [y_\ell']_{r_k^-}^{r_k^+} = \frac{4\pi G\,\Delta\rho_0(r_k)}{g_0(r_k)}\,y_\ell(r_k) \qquad (k = 1,\dots,K),
    \label{eq:L0_jump}
  \end{equation}
  and normalization $y_\ell(R) = g_0(R)$ admits a unique solution $y_\ell \in W^{1,\infty}([0,R])$ that is strictly positive on $(0, R]$. Defining the continuous potential-over-gravity variable $u_\ell = y_\ell/g_0$ (matching the jump-continuous variable $h_\phi = \delta\phi/g$ and kernel $x = u_\ell/D_\ell$ of Chambat \& Valette~\citep{ChambatValette2008}, Eqs.~12, 15, 18, 20--21, and equivalently $r^2(H/m)/G$ of Yip \& Leung~\citep{Yip2017} up to normalization) and the divergence-free poloidal field
  \begin{equation}
    u_\ell(r) \equiv \frac{y_\ell(r)}{g_0(r)}, \quad v_\ell(r) \equiv \frac{r u_\ell'(r) + 2 u_\ell(r)}{L_\ell}, \quad \mathbf{w}_{\ell m}(\mathbf{x}) \equiv u_\ell(r) Y_{\ell m}(\hat{\mathbf{x}})\hat{\mathbf{r}} + v_\ell(r)\nabla_S Y_{\ell m}(\hat{\mathbf{x}}),
    \label{eq:L0_w}
  \end{equation}
  the radial component satisfies \textbf{exact derivative jump cancellation} $[u_\ell']_{r_k^-}^{r_k^+} = 0$ at every density jump $r_k$ and solves the globally jump-free Sturm--Liouville ODE
  \begin{equation}
    \frac{\dd}{\dd r}\!\left(r^2 g_0(r)^2 u_\ell'(r)\right) = (L_\ell - 2)\,g_0(r)^2 u_\ell(r) \qquad \text{on } (0, R).
    \label{eq:L0_uode}
  \end{equation}
  Hence $u_\ell \in C^1([0,R])\cap W^{2,\infty}([0,R])$ with $u_\ell > 0$ and $u_\ell' > 0$ on $(0, R]$, $v_\ell \in W^{1,\infty}([0,R])$, $\mathbf{w}_{\ell m} \in W^{1,\infty}(B_R;\R^3)$ is globally divergence-free ($\nabla\cdot\mathbf{w}_{\ell m} = 0$ a.e.), and $\mathbf{D}(\mathbf{w}_{\ell m}) = \frac{1}{2}(\nabla\mathbf{w}_{\ell m} + \nabla\mathbf{w}_{\ell m}^T) \in L^\infty(B_R; \R^{3\times 3}_{\mathrm{sym},0})$ is globally bounded with no distributional singularities at any $r_k$. Moreover,
  \begin{equation}
    D_\ell \equiv \frac{R\,y_\ell'(R^-)}{y_\ell(R)} + (\ell+1) - \frac{4\pi G\,\rho_0(R^-)\,R}{g_0(R)} = (\ell - 1) + \frac{R\,u_\ell'(R)}{u_\ell(R)} = \frac{2\ell+1}{1 + k_\ell^{\fl}} \in (\ell - 1,\, 2\ell + 1),
    \label{eq:L0_love}
  \end{equation}
  which proves strictly positive hydrostatic fluid Love number $k_\ell^{\fl} > 0$ for every positive piecewise-$C^1$ profile $\rho_0$. (For $\ell=1$, $L_1-2=0$ gives the rigid-translation zero-mode $y_1=g_0$, $u_1=v_1\equiv 1$, $\mathbf{w}_{1m}=\text{const}$, $\mathbf{D}(\mathbf{w}_{1m})\equiv\mathbf{0}$, and $D_1 = 0$.)

  \item[\emph{(b)}] \emph{Exact Three-Square Strain-Rate Energy and $SO(3)$ Orthogonality.} For any radial profile $u \in H^2_{\mathrm{loc}}(0, R]$ with $v = (ru'+2u)/L_\ell \in H^1_{\mathrm{loc}}(0,R] \subset C^0((0,R])$ (locally continuous across every $r_k$ with no distributional shear sheets) and poloidal field $\mathbf{w}_{\ell m}[u] \equiv u Y_{\ell m}\hat{\mathbf{r}} + v\nabla_S Y_{\ell m}$ (written $\mathbf{w}[u]$ when $(\ell,m)$ is fixed), the angular Frobenius energy density equals the exact $m$-independent sum of three squares
  \begin{equation}
    d_\ell[u](r) \equiv \int_{S^2} \|\mathbf{D}(\mathbf{w}_{\ell m}[u])\|_F^2\,\dd\Omega = \frac{3}{2}\big(u'(r)\big)^2 + \frac{L_\ell(L_\ell - 2)}{2\,r^2}\,v(r)^2 + \frac{L_\ell}{2}\left(\frac{u(r)}{r} + v'(r) - \frac{v(r)}{r}\right)^2.
    \label{eq:L0_3sq}
  \end{equation}
  Setting $\mathcal{E}_\ell[u](r_1, r_2) \equiv \int_{r_1}^{r_2} d_\ell[u](r)\,r^2\,\dd r$ (with $\mathcal{E}_\ell[u](B_R) \equiv \mathcal{E}_\ell[u](0, R)$), define the weighted poloidal energy space as $\mathcal{U}_\ell \equiv \{u \in H^2_{\mathrm{loc}}(0, R] : r^{-1}u, u' \in L^2((0,R);r^2\dd r),\; \mathcal{E}_\ell[u](B_R) < \infty\}$. On any general measurable domain $\Omega \subseteq B_R$, define the single-mode strain-rate energies $\mathcal{E}_{\ell m}[u](\Omega) \equiv \int_\Omega \|\mathbf{D}(\mathbf{w}_{\ell m}[u])\|_F^2\,\dd V$ and $\mathcal{E}_{\ell m}(\Omega) \equiv \mathcal{E}_{\ell m}[u_\ell](\Omega) = G_{(\ell m),(\ell m)}(\Omega)$ (which generally depend on $m$ on non-spherical domains). On any spherical shell $S(r_1, r_2) = \{r_1 < r < r_2\}$, $\int_{S(r_1,r_2)} \mathbf{D}(\mathbf{w}_{\ell m}) : \mathbf{D}(\mathbf{w}_{\ell' m'})\,\dd V = \delta_{\ell\ell'}\delta_{mm'}\,\mathcal{E}_\ell(r_1, r_2)$ with $m$-independent $\mathcal{E}_{\ell m}(S(r_1,r_2)) = \mathcal{E}_\ell(r_1, r_2) \equiv \int_{r_1}^{r_2} d_\ell[u_\ell](r)\,r^2\,\dd r$.

  \item[\emph{(c)}] \emph{Exact Linearized All-Degree Clairaut--Cauchy Identity.} Let $\boldsymbol{\tau} \in L^2(\Omega_{\solid};\R^{3\times 3}_{\mathrm{sym},0})$ (extended by $\mathbf{0}$ outside $\Omega_{\solid}$), $\delta p \in L^2(B_R)$ (extended by $0$ outside $B_R$), $\delta\rho_{\mathrm{int}} \in L^2(B_R)$, $h, h_k \in L^2(S^2)$, and $\delta\Phi \in \dot{H}^1(\R^3)$ ($\delta\Phi \to 0$ at infinity) be any weak static solution of linearized self-gravitating Cauchy equilibrium around $\rho_0(r)$ with external harmonic centrifugal/tidal potential $\Phi_{\ext} = \sum_{\ell\ge 2, m} \Phi_{\ext,\ell m}(R)(r/R)^\ell Y_{\ell m} \in H^1(B_R)$ (plus optional radial degree-zero centrifugal potential $\frac{1}{3}\Omega_0^2 r^2$, orthogonal to $\mathbf{w}_{\ell m}$ for $\ell \ge 2$; for any fixed single mode $(\ell,m)$, finiteness of $\Phi_{\ext,\ell m}(R)$ suffices via modal projection):
  \begin{equation}
    \nabla\cdot(\boldsymbol{\tau} - \delta p\,\mathbf{I}) + \delta\rho_{\mathrm{tot}}\,\nabla\Phi_0 + \rho_0\,\nabla(\delta\Phi + \Phi_{\ext}) = \mathbf{0} \quad \text{in } \mathcal{D}'(\R^3), \qquad \Delta\delta\Phi = -4\pi G\,\delta\rho_{\mathrm{tot}} \text{ in } \mathcal{D}'(\R^3),
    \label{eq:L0_lin_pde}
  \end{equation}
  where $\delta\rho_{\mathrm{tot}} = \delta\rho_{\mathrm{int}}\mathbf{1}_{B_R} + \sum_{k=1}^K (-\Delta\rho_0(r_k)) h_k\delta(r-r_k) + \rho_0(R^-) h\,\delta(r-R)$ encodes the layerwise PDE plus traction jumps $[(\boldsymbol{\tau}-\delta p\mathbf{I})\hat{\mathbf{r}}]_{r_k^-}^{r_k^+} = -\Delta\rho_0(r_k) g_0(r_k) h_k\hat{\mathbf{r}}$ and outer linearized traction $(\boldsymbol{\tau}-\delta p\mathbf{I})\hat{\mathbf{r}}|_{R^-} = -\rho_0(R^-) g_0(R) h\hat{\mathbf{r}}$, generating $Q_{\ell m} = \int_{B_R^+} r^\ell \delta\rho_{\mathrm{tot}} Y_{\ell m}\,\dd V$ (where $B_R^+ \equiv \bar{B}_R$ denotes integration over the closed ball inclusive of the surface mass sheet on $\partial B_R$) and $Q_{\ell m}^{\hyd} \equiv \frac{2\ell+1}{4\pi G} R^{\ell+1} k_\ell^{\fl}\Phi_{\ext,\ell m}(R)$. Then $\delta p$, arbitrary 3D $\delta\rho_{\mathrm{int}}$, all topographies $h, h_k$, and all fluid-region tractions eliminate identically (without boundary-trace hypotheses on irregular $\Omega_{\fluid}$):
  \begin{equation}
    \int_{\Omega_{\solid}} \boldsymbol{\tau} : \mathbf{D}(\mathbf{w}_{\ell m})\,\dd V = -\frac{g_0(R)}{1 + k_\ell^{\fl}}\,\frac{\Delta Q_{\ell m}}{R^\ell}, \qquad \Delta Q_{\ell m} \equiv Q_{\ell m} - Q_{\ell m}^{\hyd} \qquad (\forall\,\ell \ge 2,\; |m| \le \ell).
    \label{eq:L0_id}
  \end{equation}

  \item[\emph{(d)}] \emph{Exact Non-Perturbative 3D Nonlinear Maxwell--Cauchy Identity.} Let $\rho \in L^\infty(\R^3)$ ($\rho \ge 0$, vanishing a.e.\ outside a measurable region $\Omega\subseteq B_R$), $p \in L^\infty(\R^3)$ ($p=0$ a.e.\ outside $\Omega$), and $\boldsymbol{\tau} \in L^2(\Omega_{\solid};\R^{3\times 3}_{\mathrm{sym},0})$ ($\boldsymbol{\tau}=\mathbf{0}$ a.e.\ outside $\Omega_{\solid}\subseteq\Omega$) satisfy exact nonlinear zero-extended-traction static equilibrium $\nabla\cdot(\boldsymbol{\tau}-p\mathbf{I}) + \rho\nabla(\Phi+\Phi_{\ext}) = \mathbf{0}$ in $\mathcal{D}'(\R^3)$ with $\Delta\Phi = -4\pi G\rho$ in $\mathcal{D}'(\R^3)$ and $\Phi \to 0$ at infinity, where $\Phi_{\ext} = \frac{1}{3}\Omega_0^2 r^2 + \sum_{\ell\ge 2, m}\Phi_{\ext,\ell m}(R)(r/R)^\ell Y_{\ell m} \in H^1(B_R)$ inherits the harmonic external-potential form of part~(c) (plus the radial degree-zero centrifugal term $\frac{1}{3}\Omega_0^2 r^2$). For any $\rho_0$ satisfying $\mathbf{H}_{\mathrm{ref}}$, writing $\delta\rho = \rho - \rho_0$, $\delta\Phi = \Phi - \Phi_0$ on $B_R$ (with exact $\delta\rho = -\rho_0$ a.e.\ in $B_R\setminus\Omega$), and $\delta\mathbf{T}_g \equiv \frac{1}{4\pi G}(\nabla\delta\Phi\otimes\nabla\delta\Phi - \frac{1}{2}|\nabla\delta\Phi|^2\mathbf{I})$,
  \begin{equation}
    \begin{aligned}
      \int_{\Omega_{\solid}} \boldsymbol{\tau}:\mathbf{D}(\mathbf{w}_{\ell m})\,\dd V
      &= -\frac{g_0(R)}{1+k_\ell^{\fl}}\,\frac{\Delta Q_{\ell m}}{R^\ell}
         + \frac{1}{4\pi G}\int_{B_R} (\nabla\delta\Phi)^T \mathbf{D}(\mathbf{w}_{\ell m})\,\nabla\delta\Phi\,\dd V \\
      &\quad - \int_{\partial B_R} \mathbf{w}_{\ell m}\cdot\delta\mathbf{T}_g\mathbf{n}\,\dd S
         + \int_{B_R} \delta\rho\,\nabla\Phi_{\ext}\cdot\mathbf{w}_{\ell m}\,\dd V.
    \end{aligned}
    \label{eq:L0_nl}
  \end{equation}
  (Furthermore, testing exact nonlinear static equilibrium against all three infinitesimal rigid rotations $\mathbf{w}_{\mathrm{rot}}^{(j)} = \hat{\mathbf{e}}_j\times\mathbf{x}$ ($j\in\{x,y,z\}$, each with $\mathbf{D}(\mathbf{w}_{\mathrm{rot}}^{(j)})\equiv\mathbf{0}$ and zero self-gravitational torque) requires zero total external torque about all three axes. For rigid rotation $\boldsymbol{\omega}=\Omega_0\hat{\mathbf{z}}$ ($\Omega_0\neq 0$) plus an optional pure degree-2 equatorial primary tide $\Phi_{\mathrm{tide}}(\mathbf{x}) = t\big((\mathbf{x}\cdot\hat{\mathbf{e}}_S)^2 - \frac{1}{2}|\mathbf{x}\times\hat{\mathbf{e}}_S|^2\big)$ ($t = GM_p/a^3 \ge 0$) at sub-primary longitude $\phi_S$, the external acceleration matrix in the $\hat{\mathbf{e}}_S$-aligned frame is $\operatorname{diag}(\Omega_0^2+2t,\,\Omega_0^2-t,\,-t)$, so the two transverse torque equations $(\Omega_0^2+3t)I_{\parallel z} = 0$ and $-\Omega_0^2 I_{\perp z} = 0$ force $I_{xz}=I_{yz}=0$, equivalently $\bar{C}_{21}=\bar{S}_{21}=0$ (spin axis aligned with a principal axis of inertia). When $t > 0$, the axial ($z$) torque equation additionally forces $\bar{C}_{22}\sin(2\phi_S) - \bar{S}_{22}\cos(2\phi_S) = 0$: for $(\bar{C}_{22},\bar{S}_{22})\neq(0,0)$ this admits two orthogonal equatorial principal-axis roots $\phi_S = \frac{1}{2}\operatorname{atan2}(\bar{S}_{22},\bar{C}_{22}) \pmod{\pi/2}$ [and arbitrary $\phi_S$ if $\bar{C}_{22}=\bar{S}_{22}=0$]; the long-axis sub-primary root $\phi_{\mathrm{PA}} = \frac{1}{2}\operatorname{atan2}(\bar{S}_{22},\bar{C}_{22})$ is selected by tidal stability or observation.)
\end{enumerate}
\end{masterlemma}

\begin{proof}
\emph{Step 1 (Volterra center regularity, transformed ODE~\eqref{eq:L0_uode}, ground-state form~\eqref{eq:Hstab_pos}, and $W^{1,\infty}$ regularity).} On $[0, r_1]$, $h_0(r) = g_0(r)/r \in C^1([0,r_1])$ with $h_0(0^+) = \frac{4\pi G}{3}\rho_0(0^+) > 0$, so $q(r) \equiv 4\pi G\rho_0'(r)/g_0(r)$ satisfies $|r q(r)| \le C$. Writing $y(r) = r^\ell z(r)$ converts~\eqref{eq:L0_ode} to $(r^{2\ell+2} z')' = q(r) r^{2\ell+2} z$, whose integrated Volterra equation $z(r) = 1 + \int_0^r \frac{t}{2\ell+1}(1-(t/r)^{2\ell+1}) q(t) z(t)\,\dd t$ has bounded kernel on $0 < t \le r \le r_1$ and yields by Picard iteration a unique $z \in C^1([0, r_1])$ with $z(0)=1$, propagated uniquely across every $r_k$ via $[y]=0$ and~\eqref{eq:L0_jump}.

Setting $u = y/g_0$, substituting $y = g_0 u$ into~\eqref{eq:L0_ode} and using $\mathcal{L}_1 g_0 = 4\pi G\rho_0'$ cancels $\rho_0'$ identically and gives~\eqref{eq:L0_uode} on each $(r_{k-1}, r_k)$. Across every density jump $r_k$, $y$ and $g_0$ are continuous while~\eqref{eq:gauss} and~\eqref{eq:L0_jump} yield exact derivative jump cancellation:
\begin{equation}
  [u']_{r_k^-}^{r_k^+} = \frac{[y']_{r_k^-}^{r_k^+}\,g_0(r_k) - y(r_k)\,[g_0']_{r_k^-}^{r_k^+}}{g_0(r_k)^2} = \frac{4\pi G\,\Delta\rho_0(r_k)\,y(r_k) - y(r_k)\,4\pi G\,\Delta\rho_0(r_k)}{g_0(r_k)^2} \equiv 0.
  \label{eq:jump_cancel}
\end{equation}
Thus~\eqref{eq:L0_uode} holds globally on $(0, R)$ with $u \in C^1((0,R])$. Multiplying~\eqref{eq:L0_uode} by $u$ and integrating over $(0, r]$ gives $r^2 g_0^2 u u' = \int_0^r g_0^2[s^2(u')^2 + (L_\ell-2)u^2]\,\dd s > 0$ for all $r\in(0,R]$ ($\ell\ge 2$), proving $u > 0$ and $u' > 0$ on $(0, R]$ and unique normalization $y_\ell(R)=g_0(R)$ ($u_\ell(R)=1$). Integrating the cross term $r^2 g_0 g_0' (u^2)'$ piecewise by parts in~\eqref{eq:Hstab} cancels all $\rho_0'$ and $\Delta\rho_0$ terms identically via~\eqref{eq:gauss}, yielding~\eqref{eq:Hstab_pos}. Writing $u_\ell = r^{\ell-1}\phi$ with $\phi = z/h_0 \in C^1([0,r_1])$ in~\eqref{eq:L0_uode} yields
\[
  u_\ell'' = (\ell-1)(\ell-2)r^{\ell-3}\phi - 4r^{\ell-2}\phi' - 2\frac{h_0'}{h_0}r^{\ell-2}\big((\ell-1)\phi+r\phi'\big),
\]
in which the $1/r$ singularity cancels identically at $\ell=2$. Hence $u_\ell \in C^1([0,R])\cap W^{2,\infty}([0,R])$, $v_\ell \in W^{1,\infty}([0,R])$, $\nabla\cdot\mathbf{w}_{\ell m} \equiv 0$ a.e., $\mathbf{w}_{\ell m} \in W^{1,\infty}(B_R;\R^3)$, and $\mathbf{D}(\mathbf{w}_{\ell m}) \in L^\infty(B_R;\R^{3\times 3}_{\mathrm{sym},0})$.

\emph{Step 2 (Fluid Love-number identity~\eqref{eq:L0_love} and Riccati proof of $k_\ell^{\fl} > 0$).} In hydrostatic tidal theory~\citep{Jeffreys1976,Kopal1960,DahlenTromp1998}, an external potential $A(r/R)^\ell Y_{\ell m}$ induces an interior potential perturbation $\phi_\ell(r) Y_{\ell m}$ with internal density sheets $-\Delta\rho_0(r_k)\phi_\ell(r_k)g_0(r_k)^{-1}\,\delta(r-r_k)$ and outer sheet $+\rho_0(R^-)\phi_\ell(R)g_0(R)^{-1}\,\delta(r-R)$, solving~\eqref{eq:L0_ode}--\eqref{eq:L0_jump} so $\phi_\ell = c\,y_\ell$. Matching $\phi_\ell(R)=A(1+k_\ell^{\fl})$ and $\phi_\ell'(R^+)=\frac{A}{R}[\ell-(\ell+1)k_\ell^{\fl}]$ across the jump $\phi_\ell'(R^+)-\phi_\ell'(R^-)=-4\pi G\rho_0(R^-)\phi_\ell(R)/g_0(R)$ gives $D_\ell = (\ell-1)+R u_\ell'(R)/u_\ell(R) = (2\ell+1)/(1+k_\ell^{\fl})$. Setting $f(r) \equiv r u_\ell'(r)/u_\ell(r) > 0$ (continuous on $[0,R]$ by~\eqref{eq:jump_cancel}) and $A(r) \equiv 4\pi G r\rho_0(r)/g_0(r) > 0$, Eq.~\eqref{eq:L0_uode} yields the Riccati ODE
\begin{equation}
  r f'(r) = L_\ell - 2 + \big(3 - 2 A(r)\big) f(r) - f(r)^2, \qquad f(0^+) = \ell - 1.
  \label{eq:riccati}
\end{equation}
At $f = \ell + 2$, the RHS equals $-2A(r)(\ell+2) < 0$ everywhere; since $f(0^+) = \ell - 1 < \ell + 2$, $f$ cannot reach $\ell+2$ from below. Thus $0 < f(R) < \ell + 2$, giving $\ell - 1 < D_\ell < 2\ell + 1$ and $k_\ell^{\fl} = \frac{2\ell+1}{D_\ell} - 1 > 0$.

\emph{Step 3 (Three-square identity~\eqref{eq:L0_3sq} and $SO(3)$ orthogonality).} In spherical coordinates, $\mathbf{D}(\mathbf{w}[u])$ has components $D_{rr} = u' Y_{\ell m}$, $\mathbf{D}_{rS} = \frac{1}{2}(u/r + v' - v/r)\nabla_S Y_{\ell m}$, and $\mathbf{D}_{SS} = \frac{u}{r}Y_{\ell m}\mathbf{I}_S + \frac{v}{r}\nabla_S^2 Y_{\ell m}$. Splitting $\mathbf{D}_{SS}$ into its trace part $-\frac{1}{2}u' Y_{\ell m}\mathbf{I}_S$ ($\tr\mathbf{D}=0$) and traceless part $\mathbf{D}_{SS}^0 = \frac{v}{r}(\nabla_S^2 Y_{\ell m} - \frac{1}{2}(\Delta_S Y_{\ell m})\mathbf{I}_S)$, we have $D_{rr}^2 + \|\frac{1}{2}(\tr_S\mathbf{D}_{SS})\mathbf{I}_S\|_F^2 = \frac{3}{2}(u')^2 Y_{\ell m}^2$. By the Bochner--Weitzenb\"{o}ck identity on $(S^2, K=1)$, $\int_{S^2} \|\nabla_S^2 Y_{\ell m}\|_F^2\,\dd\Omega = \int_{S^2}[(\Delta_S Y_{\ell m})^2 - |\nabla_S Y_{\ell m}|^2]\,\dd\Omega = L_\ell^2 - L_\ell$, giving $\int_{S^2} \|\mathbf{D}_{SS}^0\|_F^2\,\dd\Omega = \frac{L_\ell(L_\ell-2)}{2r^2}v^2$. Adding $2\int_{S^2}|\mathbf{D}_{rS}|^2\,\dd\Omega = \frac{L_\ell}{2}(u/r + v' - v/r)^2$ yields~\eqref{eq:L0_3sq} (extended to $\mathcal{U}_\ell$ by density). Distinct degrees $\ell \neq \ell'$ span inequivalent irreducible representations of $SO(3)$ while distinct $m$ within a given $\ell$ form an orthonormal basis of its $(2\ell+1)$-dimensional irreducible representation~\citep{Backus1967}; hence $\{\mathbf{D}(\mathbf{w}_{\ell m})\}$ are mutually $L^2$-orthogonal on every spherical shell $S(r_1,r_2)$.

\emph{Step 4 (Linearized Clairaut--Cauchy identity~\eqref{eq:L0_id}).} Extending $\mathbf{w}_{\ell m} \in W^{1,\infty}(B_R;\R^3)$ continuously to a compactly supported $\tilde{\mathbf{w}}_{\ell m}\in W^{1,\infty}_c(\R^3;\R^3)$ and testing~\eqref{eq:L0_lin_pde} against $\tilde{\mathbf{w}}_{\ell m}$ (using $\nabla\cdot\mathbf{w}_{\ell m}=0$ a.e.\ in $B_R$, continuity across $r_k$ and $\partial B_R$, and $\boldsymbol{\tau}=\mathbf{0}$ a.e.\ outside $\Omega_{\solid}$) gives
\begin{equation}
  \int_{\Omega_{\solid}} \boldsymbol{\tau}:\mathbf{D}(\mathbf{w}_{\ell m})\,\dd V = -\int_0^{R^+} g_0(r) u_\ell(r)\,\delta\rho_{\mathrm{tot},\ell m}(r)\,r^2\,\dd r + \int_{B_R} \rho_0(r)\nabla(\delta\Phi + \Phi_{\ext})\cdot\mathbf{w}_{\ell m}\,\dd V.
  \label{eq:L0_ibp}
\end{equation}
Writing $\rho_0\nabla\psi\cdot\mathbf{w}_{\ell m} = \nabla\cdot(\rho_0\psi\mathbf{w}_{\ell m}) - \rho_0' u_\ell \psi Y_{\ell m}$ on each $(r_{k-1},r_k)$ and setting $F(r) \equiv y_\ell(r)/(4\pi G) = g_0(r) u_\ell(r)/(4\pi G)$ ($\mathcal{L}_\ell F = \rho_0' u_\ell$, $[F']_{r_k^-}^{r_k^+} = \Delta\rho_0(r_k) u_\ell(r_k)$), Green's second identity summed over $k=1,\dots,K+1$ cancels all internal interface jumps and converts the interior integral of $\delta\Phi_{\ell m}$ into $+4\pi G\int_0^{R^+} F\,\delta\rho_{\mathrm{tot},\ell m}\,r^2\,\dd r$, cancelling the first term of~\eqref{eq:L0_ibp} identically. Only outer boundary terms at $r=R$ survive, where $\delta\Phi_{\ell m}(R) = \frac{4\pi G}{2\ell+1}\frac{Q_{\ell m}}{R^{\ell+1}}$ and $\Phi_{\ext,\ell m}'(R) = \frac{\ell}{R}\Phi_{\ext,\ell m}(R)$. Substituting~\eqref{eq:L0_love} yields $-\frac{g_0(R)}{1+k_\ell^{\fl}}\frac{Q_{\ell m}}{R^\ell} + \frac{g_0(R)}{1+k_\ell^{\fl}}\frac{Q_{\ell m}^{\hyd}}{R^\ell}$, proving~\eqref{eq:L0_id}.

\emph{Step 5 (Exact nonlinear identity~\eqref{eq:L0_nl}).} Extending $p_0\equiv 0, \rho_0\equiv 0$ outside $B_R$ and subtracting $-\nabla p_0 + \rho_0\nabla\Phi_0 = \mathbf{0}$ from exact nonlinear equilibrium in $\mathcal{D}'(\R^3)$ yields $\nabla\cdot(\boldsymbol{\tau}-\delta p\mathbf{I}) + \delta\rho\nabla\Phi_0 + \rho_0\nabla(\delta\Phi+\Phi_{\ext}) + \delta\rho\nabla\delta\Phi + \delta\rho\nabla\Phi_{\ext} = \mathbf{0}$ in $\mathcal{D}'(\R^3)$ with zero extended stress outside $B_R$. Testing against $\tilde{\mathbf{w}}_{\ell m}$, the linear terms reproduce $-\frac{g_0(R)}{1+k_\ell^{\fl}}\frac{\Delta Q_{\ell m}}{R^\ell}$ verbatim by Step~4 (with $h=h_k=0$ since all finite topography resides in $\delta\rho\in L^\infty(B_R)$, and with the degree-zero centrifugal potential $\frac{1}{3}\Omega_0^2 r^2$ orthogonal to $\rho_0\mathbf{w}_{\ell m}$ while remaining in $\int_{B_R}\delta\rho\nabla\Phi_{\ext}\cdot\mathbf{w}_{\ell m}\,\dd V$). By elliptic regularity, $\delta\rho\in L^\infty(B_R)$ implies $\delta\Phi \in W^{2,q}_{\mathrm{loc}}(\R^3)$ ($q<\infty$), so $\delta\rho\nabla\delta\Phi = -\nabla\cdot\delta\mathbf{T}_g$ a.e.\ in $B_R$; integrating by parts with $\mathbf{I}:\mathbf{D}(\mathbf{w}_{\ell m})=0$ yields~\eqref{eq:L0_nl}.
\end{proof}

\section{Theorem 1: All-Degree Rheology-Free Stress Floors and Shell-Thickness No-Go}
\label{sec:thm1}

Let $\mathcal{I}$ be any finite or countable set of modes $(\ell, m)$ with $\ell \ge 2$, and define the observed Clairaut forcing $b_{\ell m} \equiv -\frac{g_0(R)}{1+k_\ell^{\fl}}\frac{\Delta Q_{\ell m}}{R^\ell}$.

\begin{theorem}[All-Degree $L^2$ and $L^\infty$ Stress Laws, Sharpness, and Fluid-Core/Ocean-Shell No-Go]
\label{thm:1}
Under the linearized hypotheses of Master Lemma~\ref{lem:master0}(c) (with nonlinear residual quantified conditionally by Theorem~\ref{thm:5}):
\begin{enumerate}
  \item[\emph{(a)}] \emph{Arbitrary 3D Solid Domain $\Omega_{\solid}$ (Gram--Schur Law).} For any finite subset $\mathcal{I}_0 \subseteq \mathcal{I}$, define the positive-semidefinite Gram matrix $G_{(\ell m),(\ell' m')}(\Omega_{\solid}) \equiv \int_{\Omega_{\solid}} \mathbf{D}(\mathbf{w}_{\ell m}):\mathbf{D}(\mathbf{w}_{\ell' m'})\,\dd V$. Every finite coefficient vector $\mathbf{c} = (c_{\ell m})_{(\ell m)\in\mathcal{I}_0}$ satisfies
  \begin{equation}
    \big(\mathbf{c}^T \mathbf{G}(\Omega_{\solid})\,\mathbf{c}\big)\int_{\Omega_{\solid}} \|\boldsymbol{\tau}\|_F^2\,\dd V \;\ge\; (\mathbf{c}^T \mathbf{b})^2.
    \label{eq:T1_gram}
  \end{equation}
  Whenever $\Vol(\Omega_{\solid}) > 0$, $\mathbf{G}(\Omega_{\solid}) \succ 0$ holds unconditionally under $\mathbf{H}_{\mathrm{ref}}$ for every finite set $\mathcal{I}_0$ of distinct modes: if $\sum_{(\ell m)\in\mathcal{I}_0} c_{\ell m}\mathbf{D}(\mathbf{w}_{\ell m}) = \mathbf{0}$ a.e.\ on $\Omega_{\solid}$, then its radial--radial component $\sum_{\ell,m} c_{\ell m} u_\ell'(r) Y_{\ell m}(\hat{\mathbf{x}}) = 0$ a.e.\ on $\Omega_{\solid}$; by Fubini's theorem, there exists a radius $r \in (0, R)$ where the finite spherical-harmonic polynomial vanishes on a positive-area subset of $S^2$ and hence vanishes identically on $S^2$, and since $u_\ell'(r) > 0$ for every $\ell \ge 2$ (Master Lemma~\ref{lem:master0}(a)), every $c_{\ell m} = 0$. Setting $\mathbf{c} = \mathbf{G}^{-1}\mathbf{b}$ then gives $\int_{\Omega_{\solid}}\|\boldsymbol{\tau}\|_F^2\,\dd V \ge \mathbf{b}^T \mathbf{G}^{-1}\mathbf{b}$; for countable $\mathcal{I}$, take the supremum over finite truncations $\mathcal{I}_0$.

  \item[\emph{(b)}] \emph{Spherical Shell $\Omega_{\solid} = \{r_c < r < R\}$ ($r_c = \eta R$, $\eta\in[0,1)$).} $\mathbf{G}$ is diagonal with entries $\mathcal{E}_\ell(r_c, R) = \int_{r_c}^R d_\ell[u_\ell](r)\,r^2\,\dd r > 0$, giving
  \begin{equation}
    \int_{r_c < r < R} \|\boldsymbol{\tau}\|_F^2\,\dd V \;\ge\; \sum_{\ell=2}^\infty \frac{g_0(R)^2}{(1+k_\ell^{\fl})^2\,\mathcal{E}_\ell(r_c, R)}\sum_{m=-\ell}^\ell \left|\frac{\Delta Q_{\ell m}}{R^\ell}\right|^2.
    \label{eq:T1_shell}
  \end{equation}
  For a uniform reference shell ($\rho_0 = \bar{\rho}$, reference mass $M = \frac{4\pi}{3}\bar{\rho} R^3$, surface gravity $g_s \equiv g_0(R) = GM/R^2 = \frac{4\pi G}{3}\bar{\rho} R$, $u_\ell=(r/R)^{\ell-1}$, $k_\ell^{\fl}=\frac{3}{2\ell-2}$), writing $\Delta\bar{C}_{\ell m} \equiv \frac{\sqrt{4\pi}}{(2\ell+1)M}\frac{\Delta Q_{\ell m}}{R^\ell}$ (normalized by the reference mass $M$), direct integration gives $\mathcal{E}_\ell(\eta R, R) = R\frac{(\ell-1)(2\ell+1)}{\ell}(1-\eta^{2\ell-1})$, yielding the closed-form geodesy law for $\tau_{\rms}^2 \equiv \Vol(\Omega_{\solid})^{-1}\int_{\Omega_{\solid}}\|\boldsymbol{\tau}\|_F^2\,\dd V$ and $\sigma_{\vM,\rms} = \sqrt{\frac{3}{2}}\,\tau_{\rms}$:
  \begin{equation}
    \tau_{\rms}^2 \;\ge\; \frac{4}{3}\,(\bar{\rho} g_s R)^2\,\frac{1}{1-\eta^3}\sum_{\ell=2}^\infty \frac{\ell(\ell-1)}{(2\ell+1)(1-\eta^{2\ell-1})}\sum_{m=-\ell}^\ell \Delta\bar{C}_{\ell m}^2.
    \label{eq:T1_unif}
  \end{equation}
  At $\ell=2, m=0, \eta=0$, $\mathbf{D}(\mathbf{w}_{20})$ is spatially constant and~\eqref{eq:T1_unif} recovers the exact uniform-sphere quadrupole tensor-virial floors $\operatorname{ess\,sup}_{B_R}\sigma_{\vM} \ge \sigma_{\vM,\rms} \ge \frac{2}{5}\bar{\rho} g_s R|\Delta J_2|$ and $\operatorname{ess\,sup}_{B_R}\tau_{\Tr} \ge \frac{1}{5}\bar{\rho} g_s R|\Delta J_2|$~\citep{Chandrasekhar1969,Holsapple2001,Holsapple2004}.

  \item[\emph{(c)}] \emph{Exact Sharpness and Monotone Non-Attainment at Bounded Density.}
  Assume $\rho_0|_{[r_{k-1}, r_k]} \in C^2([r_{k-1}, r_k])$ on every layer. On $S(r_c,R)$ for any finite mode set $\mathcal{I}_0$ with prescribed forcing $\{\Delta Q_{\ell m}\}_{(\ell m)\in\mathcal{I}_0}$ (under any fixed external harmonic potential $\Phi_{\ext} \in H^1(B_R)$, i.e.\ $\sum_{\ell\ge 2,m}\ell|\Phi_{\ext,\ell m}(R)|^2 < \infty$, so the linear hydrostatic fluid response lies in the weak equilibrium spaces of Master Lemma~\ref{lem:master0}(c)), the truncated finite-mode RHS of~\eqref{eq:T1_shell} summed over $\mathcal{I}_0$ is the \textbf{exact infimum} over linearized equilibria~\eqref{eq:L0_lin_pde} with $\boldsymbol{\tau}=\mathbf{0}$ on $r<r_c$ and otherwise unconstrained internal density and topography responses. When $\Delta Q_{\ell m}=0$ for all $(\ell,m)\in\mathcal{I}_0$, the infimum $0$ is attained trivially by the hydrostatic equilibrium ($\boldsymbol{\tau}\equiv\mathbf{0}$). When any $\Delta Q_{\ell m}\neq 0$, an explicit $\epsilon\to 0^+$ non-hydrostatic boundary-layer family approaches the infimum while exiting every fixed $L^2(B_R)$ or $L^\infty(B_R)$ density-contrast class with a sharp two-regime rate:
  \begin{itemize}
    \item Whenever at least one selected forced mode has nonzero optimized surface shear $\tau_{rS,\ell m}^*(R^-)\neq 0$ (which holds unconditionally whenever $\rho_0$ is radially non-increasing), the non-hydrostatic modal density satisfies $\|\delta\rho_{\mathrm{int},\ell m}^{\mathrm{NH},(\epsilon)}\|_{L^\infty(R-\epsilon, R-\epsilon/2)}$ $\ge c\,\epsilon^{-2} \to +\infty$ and the complete density satisfies $\|\delta\rho_{\mathrm{int}}^{(\epsilon)}\|_{L^2(B_R)}$ $\ge c_2\,\epsilon^{-3/2} \to +\infty$ (by $SO(3)$ orthogonality), with complete-field pointwise rate $\|\delta\rho_{\mathrm{int}}^{(\epsilon)}\|_{L^\infty(R-\epsilon, R-\epsilon/2)} \asymp \epsilon^{-2}$ whenever $\Phi_{\ext}$ additionally induces a bounded hydrostatic density near $\partial B_R$ (e.g.\ finite-mode $\Phi_{\ext}$ or $\sum_{\ell,m}\sqrt{2\ell+1}|\Phi_{\ext,\ell m}(R)| < \infty$);
    \item Even on an arbitrary non-monotone piecewise-$C^2$ profile where $\tau_{rS,\ell m}^*(R^-)=0$ in every selected mode (which can occur when $L_\ell - 2 - (A(R^-)-2)f(R)=0$), the $\epsilon^{-2}$ term vanishes, yet linear independence of $\varphi'(t)$ and $t\varphi''(t)$ (when $(\tau_{rS}^*)'(R^-)\neq 0$) together with the Ricci surface-stress fallback identity (when $(\tau_{rS}^*)'(R^-)=0$) still guarantee modal and complete-field blow-up $\|\delta\rho_{\mathrm{int},\ell m}^{\mathrm{NH},(\epsilon)}\|_{L^\infty(R-\epsilon, R-\epsilon/2)}$ $= \Omega(\epsilon^{-1}) \to +\infty$ and $\|\delta\rho_{\mathrm{int}}^{(\epsilon)}\|_{L^2(B_R)} = \Omega(\epsilon^{-1/2}) \to +\infty$, so the family still exits every fixed $L^2$ or $L^\infty$ contrast class.
  \end{itemize}
  Conversely, if $\rho_0$ is \emph{radially non-increasing} ($\rho_0' \le 0, \Delta\rho_0(r_k) \le 0$) and any $\Delta Q_{\ell m}\neq 0$ (for finite or countable mode sets, with $\Phi_{\ext} \in H^1(B_R)$ carrying over, or simply smooth harmonic $\Phi_{\ext,\ell_0 m_0}$ in the selected nonzero mode), then \textbf{no} equilibrium with $\delta\rho_{\mathrm{int}} \in L^\infty(B_R)$ attains equality in~\eqref{eq:T1_shell}.

  \item[\emph{(d)}] \emph{Exact $L^\infty$ Peak Deviatoric Stress Lower Bounds and Fixed-Reference Shell-Thickness No-Go.} For any finite linear combination $\mathbf{W}_{\mathbf{c}} = \sum_{(\ell m)\in\mathcal{I}_0} c_{\ell m}\mathbf{D}(\mathbf{w}_{\ell m})$: if $\mathbf{W}_{\mathbf{c}}=\mathbf{0}$ a.e.\ on $\Omega_{\solid}$ (including $\mathbf{c}=\mathbf{0}$), then Master Lemma~\ref{lem:master0}(c) forces $\mathbf{c}^T\mathbf{b}=0$ directly (certifying infeasibility if $\mathbf{c}^T\mathbf{b}\neq 0$ without forming $0\cdot\infty$ when $\|\sigma_{\vM}\|_{L^\infty}=\infty$); whenever $\int_{\Omega_{\solid}}\|\mathbf{W}_{\mathbf{c}}\|_F\,\dd V > 0$,
  \begin{equation}
    \begin{aligned}
      \left(\int_{\Omega_{\solid}} \sqrt{\frac{2}{3}}\|\mathbf{W}_{\mathbf{c}}\|_F\,\dd V\right)\|\sigma_{\vM}(\boldsymbol{\tau})\|_{L^\infty(\Omega_{\solid})} &\ge |\mathbf{c}^T\mathbf{b}|, \\
      \left(\int_{\Omega_{\solid}} 2\|\mathbf{W}_{\mathbf{c}}\|_{\op}\,\dd V\right)\|\tau_{\Tr}(\boldsymbol{\tau})\|_{L^\infty(\Omega_{\solid})} &\ge |\mathbf{c}^T\mathbf{b}|.
    \end{aligned}
    \label{eq:T1_linf}
  \end{equation}
  Moreover, for a fixed reference $\rho_0$ satisfying $\mathbf{H}_{\mathrm{ref}}$, single solid shell $S(r_c, R)$, and any fixed finite collection of modes with nonzero forcing $\mathbf{b}\neq\mathbf{0}$, the explicit lower-bound curve $\sigma_{\vM,\rms}^{\min}(r_c)$ from~\eqref{eq:T1_shell} (which equals the exact infimum when $\rho_0$ is piecewise $C^2$ by part~(c)) is strictly increasing in $r_c\in[0,R)$ and scales as $C_0(R-r_c)^{-1} + O(1) \to +\infty$ as $r_c \to R^-$ ($C_0 > 0$), so any feasible yield-strength ceiling $\sigma_Y \ge \sigma_{\vM,\rms}^{\min}(0)$ enforces a necessary radius ceiling $r_{c,\max}(\sigma_Y) < R$ and minimum solid-shell thickness $d_{\min}(\sigma_Y) = R - r_{c,\max}(\sigma_Y) > 0$ (with strict inequality $r_c < r_{c,\max}(\sigma_Y)$ when the infimum is unattained).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Parts (a)--(b).} By Master Lemma~\ref{lem:master0}(c), $\int_{\Omega_{\solid}} \boldsymbol{\tau}:\mathbf{W}_{\mathbf{c}}\,\dd V = \mathbf{c}^T\mathbf{b}$; Cauchy--Schwarz in $L^2(\Omega_{\solid};\R^{3\times 3}_{\mathrm{sym},0})$ yields~\eqref{eq:T1_gram}, and Master Lemma~\ref{lem:master0}(b) diagonalizes $\mathbf{G}$ on $S(r_c, R)$ to give~\eqref{eq:T1_shell}. Inserting $u_\ell=(r/R)^{\ell-1}$, $v_\ell=\ell^{-1}(r/R)^{\ell-1}$ into~\eqref{eq:L0_3sq} yields $d_\ell[u_\ell](r) = \frac{(\ell-1)(2\ell-1)(2\ell+1)}{\ell} R^{2-2\ell} r^{2\ell-4}$ and $\mathcal{E}_\ell(\eta R, R) = R\frac{(\ell-1)(2\ell+1)}{\ell}(1-\eta^{2\ell-1})$; applying~\eqref{eq:Q_C_conv} and $1+k_\ell^{\fl}=\frac{2\ell+1}{2\ell-2}$ produces~\eqref{eq:T1_unif}.

\emph{Part (c), Step 1 (Boundary-layer construction and layerwise forcing).} When all $\Delta Q_{\ell m} = 0$, the exact hydrostatic fluid response $(\mathbf{0},\delta p^{\hyd},\delta\rho^{\hyd},h^{\hyd},\delta\Phi^{\hyd})$ (which satisfies $\delta\rho^{\hyd}_{\mathrm{int},\ell m} = -(\rho_0'/g_0)\phi^{\hyd}_{\ell m} = O(r^{\ell-1}) \in L^\infty(B_R)$, $\delta p^{\hyd}=\rho_0\phi^{\hyd}\in L^2(B_R)$, $h^{\hyd}, h_k^{\hyd}\in L^2(S^2)$, and $\delta\Phi^{\hyd}\in\dot{H}^1(\R^3)$) attains the infimum $0$. For nonzero forcing under fixed $\Phi_{\ext}$, decompose any equilibrium into that hydrostatic response plus a purely non-hydrostatic ($\Phi_{\ext}=0$) perturbation carrying $\Delta Q_{\ell m}$; by $SO(3)$ orthogonality and linearity, it suffices to construct the non-hydrostatic family for a single mode $(\ell,m)$ with $b_{\ell m}\neq 0$, rescale only the non-hydrostatic part by $b_{\ell m}/b_{\ell m}^{(\epsilon)}\to 1$, and superpose the hydrostatic response. Because $\rho_0\in C^2([r_{k-1},r_k])$, we have $g_0\in C^3$, $u_\ell\in C^4((r_{k-1},r_k))$, and $\boldsymbol{\tau}^* \equiv \frac{b_{\ell m}}{\mathcal{E}_\ell(r_c,R)}\mathbf{D}(\mathbf{w}_{\ell m}) \in C^2$ on each open layer of $S(r_c,R)$. Let $\varphi\in C^\infty(\R;[0,1])$ equal $0$ for $t\le \frac{1}{2}$ and $1$ for $t\ge 1$ (so $\max|\varphi''|>0$). Define the positive boundary/interface set $\mathcal{J} \equiv \{R\}\cup\{r_k\}_{k=1}^K$ when $r_c=0$ and $\mathcal{J} \equiv \{r_c, R\}\cup\{r_k\}_{k=1}^K$ when $r_c>0$ (no cutoff is placed at $r=0$ when $r_c=0$, since $r=0$ is an interior point with no traction jump), so $r_{\min} \equiv \min\mathcal{J} > 0$ (explicitly $r_{\min} = r_1$ for $r_c=0$, with $r_1 = R$ when $K=0$, and $r_{\min} = \min(r_c, r_1) \le r_c$ for $r_c > 0$, handling $0 < r_c < r_1/2$ cleanly) and $r_0^* \equiv \frac{1}{2}r_{\min} > 0$. Set $\chi_\epsilon(r) \equiv \prod_{s\in\mathcal{J}}\varphi(|r-s|/\epsilon)$ on $[r_c,R]$ for $0 < \epsilon < \frac{1}{4}\min(\{r_{\min}\}\cup\{|s-s'|:s,s'\in\mathcal{J}, s\neq s'\})$. Setting $\boldsymbol{\tau}^{(\epsilon)} = \chi_\epsilon(r)\boldsymbol{\tau}^*$ on $S(r_c,R)$ ($\mathbf{0}$ on $r<r_c$) gives $(\nabla\cdot\boldsymbol{\tau}^{(\epsilon)})_r = f_r^{(\epsilon)} Y_{\ell m}$ and $(\nabla\cdot\boldsymbol{\tau}^{(\epsilon)})_S = f_S^{(\epsilon)}\nabla_S Y_{\ell m}$ vanishing near $\mathcal{J}$. On $[0, r_0^*]$, $\chi_\epsilon$ and $F^{(\epsilon)} \equiv f_r^{(\epsilon)} - (r f_S^{(\epsilon)})'$ are strictly independent of $\epsilon$ ($\chi_\epsilon \equiv 0$, $F^{(\epsilon)} \equiv 0$ when $r_c > 0$ since $r_0^* \le r_c/2$; $\chi_\epsilon \equiv 1$, $F^{(\epsilon)} \equiv F^*$ when $r_c = 0$).

\emph{Part (c), Step 2 (Fuchsian center regularity and global Lipschitz potential).} When $r_c=0$, using $g_0(r) = r h_0(r)$ and $\nabla\cdot\mathbf{D}(\mathbf{w}_{\ell m}) = \frac{1}{2}\Delta\mathbf{w}_{\ell m}$ yields $f_r^* = -\frac{b_{\ell m}}{\mathcal{E}_\ell(0,R)}\frac{h_0'}{h_0}u_\ell'$, $f_S^* = (r^2 f_r^*)'/(L_\ell r)$, and $f_r^*, f_S^*, F^* = O(r^{\ell-2})$ near $r=0$ (at $\ell=2$, $f_r^*\in C^1([0,r_1])$ and $r(f_r^*)''\in C^0([0,r_1])$ vanishing at $0$---since $r h_0'''=4\pi G\rho_0''-5h_0''\to 0$ and $u_\ell\in C^3([0,r_1])$---so $F^*(r) = \frac{2}{3}f_r^* - \frac{2}{3}r(f_r^*)' - \frac{1}{6}r^2(f_r^*)''$ satisfies $(F^*(r)-F_0)/r \to 0$, giving $F^*(r) = F_0 + o(r)$ unconditionally for every $\rho_0\in C^2([0,r_1])$ with $F_0 = -\frac{2}{3}\frac{h_0'(0)}{h_0(0)}u_\ell'(0)\frac{b_{2m}}{\mathcal{E}_2(0,R)}$; note an $O(r^2)$ remainder does not hold at bare $C^2$ regularity, e.g.\ $h_0(r)=H(1+ar+cr^{5/2})$ produces a nonzero $r^{3/2}$ term in $F^*$), so $F^{(\epsilon)}/g_0 = O(r^{\ell-3}) \in L^2((0,r_1); r^2\,\dd r)$ (including $O(r^{-1})\in L^2$ at $\ell=2$). Choosing $\delta p_{\ell m}^{(\epsilon)} = \rho_0\phi + r f_S^{(\epsilon)}$, $h_{\ell m}^{(\epsilon)}=\phi(R)/g_0(R)$, $h_{k,\ell m}^{(\epsilon)}=\phi(r_k)/g_0(r_k)$, and $\delta\rho_{\mathrm{int},\ell m}^{(\epsilon)} = -\frac{\rho_0'}{g_0}\phi + \frac{F^{(\epsilon)}}{g_0}$ satisfies equilibrium and all jump conditions identically; Poisson's equation reduces via $U = \phi/g_0$ to the singular-endpoint Sturm--Liouville ODE $(r^2 g_0^2 U')' - (L_\ell-2)g_0^2 U = -4\pi G r^2 F^{(\epsilon)}$ on $(0,R]$ with $R U'(R) + (\ell-1)U(R)=0$, which has a Fuchsian regular singular point at $r=0$ ($r^2 U'' + (4 + 2 r h_0'/h_0) r U' - (L_\ell-2)U = -(4\pi G/h_0^2)F^{(\epsilon)}$, indicial exponents $\ell-1$ and $-\ell-2$). Let $u_1 = u_\ell$ ($R u_1'(R)+(\ell-1)u_1(R)=D_\ell>0$, $u_1 = O(r^{\ell-1})$) and let $u_2$ solve the homogeneous ODE with $u_2(R)=1, R u_2'(R)=-(\ell-1)$ ($u_2 = O(r^{-\ell-2})$); their constant Wronskian is $W = r^2 g_0^2(u_1' u_2 - u_1 u_2') = R g_0(R)^2 D_\ell > 0$, giving the unique bounded solution on $(0, R]$:
\begin{equation}
  U(r) = \frac{4\pi G}{W}\left[u_2(r)\int_0^r u_1(s) F^{(\epsilon)}(s) s^2\,\dd s + u_1(r)\int_r^R u_2(s) F^{(\epsilon)}(s) s^2\,\dd s\right].
  \label{eq:T1_green}
\end{equation}
For every $r\in(0,R]$, the inner integral $\int_0^r u_1 F^{(\epsilon)} s^2\,\dd s = O(r^{2\ell})$ converges absolutely at $0$ (so $u_2(r)\int_0^r = O(r^{\ell-2})$), while the truncated outer integral $\int_r^R u_2 F^{(\epsilon)} s^2\,\dd s = O(r^{-1})$ is well-defined (at $r_c=0$, $u_2 F^* s^2 = O(s^{-2})$ need not converge at $0$ when $F_0\neq 0$---e.g., when $h_0'(0)\neq 0$, whereas $F^*\equiv 0$ near $0$ for a uniform reference---but $u_1(r)\int_r^R u_2 F^* s^2\,\dd s$ always has a finite limit as $r\to 0^+$ with $O(r|\ln r|)$ correction at $\ell=2$ and $O(r^{\ell-2})$ for $\ell\ge 3$). Specifically, when $r_c=0, \ell=2$, and $h_0'(0)\neq 0$ ($\rho_0'(0^+)\neq 0$), writing $F^*(s) = F_0 + \omega(s) s$ ($\omega(s)\to 0$) yields $U(r) = \frac{\pi G F_0}{h_0(0)^2} + \gamma\,r\ln r + o(r|\ln r|)$ with $\gamma = -\frac{16\pi G h_0'(0)^2}{15 h_0(0)^4}u_1'(0)\frac{b_{2m}}{\mathcal{E}_2(0,R)} \neq 0$, so $U'(r) = \gamma\ln r + o(|\ln r|)$ diverges logarithmically; thus the exact regularity is $U \in C^0([0,R])\cap C^1((0,R])\cap C^2((r_{k-1},r_k))$ (with $[U']_{r_k}=0$ and $[U'']_{r_k} = -2([g_0']/g_0) U'(r_k)$ at density jumps). Multiplying by $g_0 = r h_0$ cancels the logarithmic singularity at $r=0$ (since $(\gamma h_0(0) r^2\ln r)' = 2\gamma h_0(0) r\ln r + \gamma h_0(0) r \to 0$) and yields \textbf{globally Lipschitz} $\phi = g_0 U \in W^{1,\infty}([0,R])$, layerwise $C^1$ on each continuous layer $[r_{k-1},r_k]$ with exact interface derivative jump $[\phi']_{r_k} = [g_0']_{r_k}U(r_k) + g_0(r_k)[U']_{r_k} = 4\pi G\,\Delta\rho_0(r_k)\,U(r_k)$ (matching the radial force balance across interface sheets); extending $\phi$ outside $B_R$ by exterior harmonic matching $\phi(r) = \phi(R)(R/r)^{\ell+1}$ ($r>R$) yields $\delta\Phi^{(\epsilon)}\in W^{1,\infty}(B_R)\cap\dot{H}^1(\R^3)$ with zero distributional point mass at $0$.

\emph{Part (c), Step 3 (Uniform $L^\infty$ potential bound and two-regime boundary-layer blow-up).} Because $F^{(\epsilon)}$ is independent of $\epsilon$ on $[0, r_0^*]$ while $u_1, u_2, g_0$ are bounded above and below by positive constants on $[r_0^*, R]$, integrating $-(s f_S^{(\epsilon)})'$ once by parts against $s^2 u_1$ and $s^2 u_2$ on $[r_0^*, R]$ (where the boundary terms at $s=r$ cancel identically between the two Green integrals, and $\|f_r^{(\epsilon)}\|_{L^1([r_0^*,R])} + \|f_S^{(\epsilon)}\|_{L^1([r_0^*,R])} = O(1)$) proves $\|U^{(\epsilon)}\|_{L^\infty([0,R])} = O(1)$ uniformly as $\epsilon\to 0^+$. Thus $|\frac{\rho_0'}{g_0}\phi^{(\epsilon)}| = O(1)$ on $[r_0^*, R]$. On $(R-\epsilon, R-\epsilon/2)$, $f_S^{(\epsilon)}(r) = \chi_\epsilon'(r)\tau_{rS}^*(R^-) + O(1)$, so $-(r f_S^{(\epsilon)})' = -R\chi_\epsilon''(r)\tau_{rS}^*(R^-) + O(\epsilon^{-1})$. Whenever $\tau_{rS}^*(R^-)\neq 0$ (guaranteed for non-increasing $\rho_0$ in Step~4), evaluating at $\arg\max|\varphi''|$ gives $\|F^{(\epsilon)}\|_{L^\infty(R-\epsilon,R-\epsilon/2)} \ge c_0\epsilon^{-2} - C_1\epsilon^{-1}$, proving $\|\delta\rho_{\mathrm{int},\ell m}^{\mathrm{NH},(\epsilon)}\|_{L^\infty(R-\epsilon,R-\epsilon/2)} \ge c\,\epsilon^{-2} \to +\infty$ and $\|\delta\rho_{\mathrm{int}}^{(\epsilon)}\|_{L^2(B_R)} \ge c_2\epsilon^{-3/2} \to +\infty$ (and complete-field $\|\delta\rho_{\mathrm{int}}^{(\epsilon)}\|_{L^\infty(R-\epsilon,R-\epsilon/2)} \asymp \epsilon^{-2}$ when $\delta\rho^{\hyd}$ is bounded near $\partial B_R$). Conversely, on a non-monotone outward-increasing profile where $L_\ell - 2 - (A(R^-)-2)f(R) = 0$ (e.g., on $R=1, \ell=2, r_c=0$ with $f(r)=1-\tfrac{1}{2}r^{19/2}$, where $f(1)=\tfrac{1}{2}$ and $A(1)=10$), $\tau_{rS}^*(R^-)=0$ cancels the $\epsilon^{-2}$ term; yet $F^{(\epsilon)}(R-\epsilon t) = \epsilon^{-1}[(R f_S^*(R^-)+R(\tau_{rS}^*)'(R^-)-\tau_{rr}^*(R^-))\varphi'(t) + R(\tau_{rS}^*)'(R^-)t\varphi''(t)] + O(1)$ still diverges as $\Omega(\epsilon^{-1})$ in $L^\infty$ and $\Omega(\epsilon^{-1/2})$ in $L^2$, because $\varphi'$ and $t\varphi''$ are linearly independent on $(1/2,1)$ when $(\tau_{rS}^*)'(R^-)\neq 0$, while spherical tensor divergence ($\mathrm{Ric}_{S^2} = g_{S^2}$) forces $R f_S^*(R^-)-\tau_{rr}^*(R^-) = \frac{b_{\ell m}}{\mathcal{E}_\ell}(-\frac{3}{2}u_\ell'(R) - \frac{L_\ell-2}{2R}v_\ell(R)) \neq 0$ whenever $\tau_{rS}^*(R^-)=(\tau_{rS}^*)'(R^-)=0$ (yielding $\|\delta\rho_{\mathrm{int},\ell m}^{\mathrm{NH},(\epsilon)}\|_{L^\infty(R-\epsilon,R-\epsilon/2)} = \Omega(\epsilon^{-1})$ and $\|\delta\rho_{\mathrm{int}}^{(\epsilon)}\|_{L^2(B_R)} = \Omega(\epsilon^{-1/2})$, with complete-field $\|\delta\rho_{\mathrm{int}}^{(\epsilon)}\|_{L^\infty} = \Omega(\epsilon^{-1})$ whenever $\delta\rho^{\hyd}$ is bounded near $\partial B_R$). By dominated convergence, $\int_{S(r_c,R)}\|\boldsymbol{\tau}^{(\epsilon)}\|_F^2\,\dd V \to b_{\ell m}^2/\mathcal{E}_\ell(r_c,R)$ and $b_{\ell m}^{(\epsilon)} \to b_{\ell m}$; rescaling the non-hydrostatic part by $b_{\ell m}/b_{\ell m}^{(\epsilon)}\to 1$ matches $\Delta Q_{\ell m}$ while converging to the infimum.

\emph{Part (c), Step 4 (Monotone non-attainment at bounded density).} For non-attainment when $\rho_0$ is non-increasing, equality forces $\boldsymbol{\tau} = \boldsymbol{\tau}^* = \sum_{\ell,m}\frac{b_{\ell m}}{\mathcal{E}_\ell}\mathbf{D}(\mathbf{w}_{\ell m})$ a.e.\ on $S(r_c,R)$. Pick any single nonzero mode $(\ell_0, m_0)$ with $b_{\ell_0 m_0}\neq 0$. Using~\eqref{eq:L0_uode}, its radial-tangential shear factor equals $\frac{2 u_{\ell_0}}{L_{\ell_0} r}[L_{\ell_0} - 2 - (A(r)-2)f(r)]$. Non-increasing $\rho_0$ implies $A(R^-) = 3\rho_0(R^-)/\bar{\rho} \le 3$, while $0 < f(R) < \ell_0+2$ (Master Lemma~\ref{lem:master0}, Step~2), so $L_{\ell_0} - 2 - (A(R^-)-2)f(R) > (\ell_0-1)(\ell_0+2) - (\ell_0+2) = (\ell_0-2)(\ell_0+2) \ge 0$ strictly for all $\ell_0 \ge 2$. Localizing to the outermost smooth solid layer $U = \{r_* < r < R\}$ ($r_* = \max(r_c, r_K) < R$), if $\delta\rho_{\mathrm{int}}\in L^\infty(B_R)$ then the $(\ell_0,m_0)$-projected stress $\boldsymbol{\sigma}_{\ell_0 m_0}^* = \boldsymbol{\tau}_{\ell_0 m_0}^* - \delta p_{\ell_0 m_0}\mathbf{I} \in H(\mathrm{div}; U)$~\citep{Brezis2011} (equivalently testing $\mathcal{D}'(\R^3)$ directly against a compactly supported extension of $\zeta(r)\nabla_S Y_{\ell_0 m_0}$). Testing $\boldsymbol{\sigma}_{\ell_0 m_0}^*$ in $H(\mathrm{div}; U)$ against a smooth tangential field $\zeta(r)\nabla_S Y_{\ell_0 m_0} \in C^\infty(\bar{U})$ ($\zeta(r_*)=0, \zeta(R)=1$) isolates the single $(\ell_0,m_0)$ mode cleanly: the outer boundary condition $(\boldsymbol{\sigma}_{\ell_0 m_0}^*\hat{\mathbf{r}})_S = \mathbf{0}$ in $H^{-1/2}(\partial B_R)$ forces zero tangential pairing, contradicting the strictly nonzero $(\ell_0,m_0)$ surface shear.

\emph{Part (d).} Inequalities~\eqref{eq:T1_linf} follow from Master Lemma~\ref{lem:master0}(c), $L^1$--$L^\infty$ H\"{o}lder, and Lemma~\ref{lem:stress_duals}(ii). Because $u_\ell'(r) > 0$ on $(0, R]$ (Master Lemma~\ref{lem:master0}(a)), \eqref{eq:L0_3sq} guarantees $d_\ell[u_\ell](r) \ge \frac{3}{2}(u_\ell'(r))^2 > 0$ everywhere on $(0, R]$, so both $\mathcal{E}_\ell(r_c,R)$ and $\Vol(S(r_c,R))$ are strictly decreasing on $[0, R)$ and $\sigma_{\vM,\rms}^{\min}(r_c)$ is strictly increasing across the entire interval $[0, R)$; near $R$, $\mathcal{E}_\ell(r_c,R) = R^2 d_\ell[u_\ell](R)(R-r_c) + O((R-r_c)^2)$ and $\Vol(S(r_c,R)) = 4\pi R^2(R-r_c) + O((R-r_c)^2)$, giving $\sigma_{\vM,\rms}^{\min}(r_c) = C_0(R-r_c)^{-1} + O(1) \to +\infty$ as $r_c \to R^-$.
\end{proof}

\section{Theorem 2: Joint Gravity--Topography--Contrast Trade-Off Family and Zero-Geoid Stress Floor}
\label{sec:thm2}

Theorem~\ref{thm:1}(c) shows that the Clairaut-only floor vanishes when $\Delta Q_{\ell m}=0$, and when $\Delta Q_{\ell m}\neq 0$ it cannot be attained at bounded density contrast for non-increasing $\rho_0$. Relaxing $u_\ell$ to arbitrary $u \in \mathcal{U}_\ell$ couples exterior gravity $Q_{\ell m}$, surface topography $h_{\ell m}$, stress, and internal density contrast $\delta\rho_{\mathrm{int},\ell m} \in L^{q'}((0,R);r^2\dd r)$ for any $q'\in(1,\infty]$ with conjugate $q=q'/(q'-1)\in[1,\infty)$ (note that on the bounded ball $B_R$, every weak equilibrium in~\eqref{eq:L0_lin_pde} already satisfies $\delta\rho_{\mathrm{int}}\in L^2(B_R)\subset L^{q'}(B_R)$ for $q'\in(1,2]$, and bounded radial witnesses $u\in\mathcal{U}_\ell\cap L^\infty([0,R])$ satisfy $\mathcal{M}_\ell[u]\in L^\infty([0,R])\subset L^q((0,R);r^2\dd r)$ for all $q<\infty$; in fact, $u\in\mathcal{U}_\ell\implies r u\in H^1(0,R)\subset C^0([0,R])$, so $\mathcal{M}_\ell[u]\in L^\infty([0,R])$ holds for every $u\in\mathcal{U}_\ell$).

\begin{theorem}[Joint Gravity--Topography--Contrast Convex Dual Trade-Off Law and Zero-Geoid Stress Floor]
\label{thm:2}
Under the linearized system~\eqref{eq:L0_lin_pde} for a fixed mode $(\ell,m)$ ($\ell\ge 2$) with $\Phi_{\ext,\ell m}=0$, vanishing internal interface topographies $h_{k,\ell m}=0$ (otherwise moved explicitly alongside $h_{\ell m}$), and $\delta\rho_{\mathrm{int},\ell m} \in L^{q'}((0,R);r^2\dd r)$ for any $q'\in(1,\infty]$ (conjugate $q = q'/(q'-1)\in[1,\infty)$):
\begin{enumerate}
  \item[\emph{(a)}] \emph{Adjoint-Buoyancy Identity and Convex Dual Trade-Off Law.} For any $u\in \mathcal{U}_\ell$, let $\psi_u \in W^{1,\infty}([0,R])$ be the unique solution of
  \begin{equation}
    \mathcal{L}_\ell\psi_u = \rho_0'(r) u(r) \text{ on } (r_{k-1},r_k), \quad [\psi_u']_{r_k^-}^{r_k^+} = \Delta\rho_0(r_k) u(r_k), \quad \psi_u'(R^-) + \frac{\ell+1}{R}\psi_u(R) = 0,
    \label{eq:T2_adj}
  \end{equation}
  given explicitly by the free-space radial Newtonian Green integral
  \begin{equation}
    \psi_u(r) = -\frac{1}{2\ell+1}\int_{(0,R)} \frac{r_<^\ell}{r_>^{\ell+1}}\,u(r')\,r'^2\,\dd\rho_0(r') \qquad \big(r_<=\min(r,r'),\; r_>=\max(r,r')\big),
    \label{eq:T2_green}
  \end{equation}
  and set $\mathcal{M}_\ell[u](r) \equiv g_0(r) u(r) - 4\pi G\,\psi_u(r)$. Then for every $u\in \mathcal{U}_\ell$ and every $\alpha \in \R$,
  \begin{equation}
    \begin{aligned}
      &\left|\left(\frac{4\pi G\rho_0(R^-)\,R\,u(R)}{2\ell+1} - \alpha R^\ell\right)\frac{Q_{\ell m}}{R^\ell} - \big(\mathcal{M}_\ell[u](R) - \alpha R^\ell\big)\rho_0(R^-) R^2 h_{\ell m}\right| \\
      &\qquad \le\; \sqrt{\mathcal{E}_{\ell m}[u](\Omega_{\solid})}\,\|\boldsymbol{\tau}\|_{L^2(\Omega_{\solid})} + \mathcal{K}_\ell^{(q)}[u,\alpha]\,\|\delta\rho_{\mathrm{int},\ell m}\|_{L^{q'}((0,R);\,r^2\dd r)},
    \end{aligned}
    \label{eq:T2_pareto}
  \end{equation}
  where $\mathcal{E}_{\ell m}[u](\Omega_{\solid}) = \int_{\Omega_{\solid}}\|\mathbf{D}(\mathbf{w}_{\ell m}[u])\|_F^2\,\dd V$ (reducing to $m$-independent $\mathcal{E}_\ell[u](r_c,R)$ on $S(r_c,R)$) and $\mathcal{K}_\ell^{(q)}[u,\alpha] = \big(\int_0^R |\mathcal{M}_\ell[u](r)-\alpha r^\ell|^q r^2\,\dd r\big)^{1/q}$. On a complete spherical shell $S(r_c, R)$, $SO(3)$ orthogonality tightens $\|\boldsymbol{\tau}\|_{L^2(\Omega_{\solid})}$ to the single-mode norm $\|\boldsymbol{\tau}_{\ell m}\|_{L^2(S(r_c,R))}$.

  \item[\emph{(b)}] \emph{Uncompensated Topographic Support ($\delta\rho_{\mathrm{int}}\equiv 0$, $Q_{\ell m} = \rho_0(R^-) R^{\ell+2} h_{\ell m}$).} Here $\alpha$ cancels identically in~\eqref{eq:T2_pareto}, giving the multiplicative bound for every $u\in\mathcal{U}_\ell$:
  \begin{equation}
    \sqrt{\mathcal{E}_{\ell m}[u](\Omega_{\solid})}\,\|\boldsymbol{\tau}\|_{L^2(\Omega_{\solid})} \;\ge\; \rho_0(R^-) R^2 |h_{\ell m}|\left|\mathcal{M}_\ell[u](R) - \frac{4\pi G\rho_0(R^-)\,R}{2\ell+1}u(R)\right|.
    \label{eq:T2_uncomp}
  \end{equation}
  When $h_{\ell m}=0$, the single-mode lower bound from~\eqref{eq:T2_uncomp} vanishes ($0$); global zero-stress attainment ($\boldsymbol{\tau}\equiv\mathbf{0}$) holds for the isolated single-mode problem (or whenever all other prescribed modes carry compatible zero-stress data), whereas incompatible constraints in another mode (such as nonzero external forcing with prescribed vanishing topography) can prevent global $\boldsymbol{\tau}\equiv\mathbf{0}$ (on spherical shells, the infimal modal norm $\|\boldsymbol{\tau}_{\ell m}\|_{L^2}$ vanishes and is attained by $\boldsymbol{\tau}_{\ell m}\equiv\mathbf{0}$, though nonzero self-equilibrated stresses remain admissible). When $h_{\ell m}\neq 0$, dividing by $\sqrt{\mathcal{E}_{\ell m}[u](\Omega_{\solid})}$ and taking the supremum over $\{u\in\mathcal{U}_\ell : \mathcal{E}_{\ell m}[u](\Omega_{\solid}) > 0\}$ (with $\sup\emptyset = 0$) generalizes Jeffreys~\citep{Jeffreys1943} and Caputo~\citep{Caputo1965} to stratified fluid-core planets, while any witness $u_0\in\mathcal{U}_\ell$ with $\mathcal{E}_{\ell m}[u_0](\Omega_{\solid}) = 0$ and nonzero RHS in~\eqref{eq:T2_uncomp} is an exact infeasibility certificate proving no uncompensated equilibrium exists on $\Omega_{\solid}$.

  \item[\emph{(c)}] \emph{Zero-Geoid Compensation Stress Floor ($Q_{\ell m} = 0$, $h_{\ell m} \neq 0$).} Even when surface topography $h_{\ell m}\neq 0$ produces \textbf{zero} exterior gravity anomaly, any prescribed finite $L^{q'}$ ($q'\in(1,\infty]$, in particular $L^2$ or $L^\infty$) internal density-contrast cap enforces a strictly positive infimal deviatoric stress $\|\boldsymbol{\tau}_{\ell m}\|_{L^2(S(r_c,R))} > 0$ on every spherical shell $S(r_c, R)$ (both stratified and uniform). The condition $q' > 1$ is strictly sharp against $L^1$ on both uniform and general stratified $\mathbf{H}_{\mathrm{ref}}$ shells: setting $H \equiv \rho_0(R^-) R^2 |h_{\ell m}|$, $Q_{\ell m} = 0$ strictly requires $\|\delta\rho_{\mathrm{int},\ell m}\|_{L^1((0,R);r^2\dd r)} > H$ (so budgets $\le H$ are infeasible), whereas for every budget $B > H$, an explicit two-scale boundary-layer equilibrium supported inside the outermost smooth solid layer $(R-\delta, R)$ achieves exact $Q_{\ell m}=0$, $h_{k,\ell m}=0$, $\|\delta\rho_{\mathrm{int},\ell m}\|_{L^1((0,R);r^2\dd r)} = H + O(\delta) < B$, and $\|\boldsymbol{\tau}_{\ell m}\|_{L^2(S(r_c,R))} = O(\delta) \to 0$ as $\delta\to 0^+$. On a uniform shell $S(\eta R, R)$ ($\rho_0=\bar{\rho}$, $\mathcal{M}_\ell[u] = g_s \frac{r}{R} u$), testing~\eqref{eq:T2_pareto} with $u_p(r) = (r/R)^p \in \mathcal{U}_\ell$ ($p > \ell-1$) yields
  \begin{equation}
    \begin{aligned}
      \mathcal{E}_\ell[u_p](S(\eta R, R)) &= R\,\frac{P(\ell, p)}{2 L_\ell(2p+1)}\big(1-\eta^{2p+1}\big), \\
      P(\ell,p) &\equiv 3 L_\ell p^2 + (L_\ell-2)(p+2)^2 + (L_\ell + p^2 + p - 2)^2,
    \end{aligned}
    \label{eq:T2_Ep}
  \end{equation}
  and yields explicit strictly positive closed-form zero-geoid floors:
  \begin{itemize}
    \item Under $L^2$ contrast $\|\delta\rho_{\mathrm{int},\ell m}\|_{L^2((0,R);\,r^2\dd r)} \le \Delta\rho_2$ (with $\alpha_* R^\ell/g_s = \frac{2\ell+3}{2p+5}$, uniquely maximizing the signal-to-kernel-norm ratio $|1-a|/\mathcal{K}_\ell^{(2)}[u_p,\alpha]$ over $a\neq 1$):
    \begin{equation}
      \|\boldsymbol{\tau}_{\ell m}\|_{L^2(S(\eta R,R))} \;\ge\; \sup_{p > \ell - 1} \frac{2(p-\ell+1)}{2p+5}\,\frac{g_s}{\sqrt{\mathcal{E}_\ell[u_p]}}\left(\bar{\rho} R^2 |h_{\ell m}| - \frac{R^{3/2}\,\Delta\rho_2}{\sqrt{2(\ell+p+4)}}\right)_+ > 0;
      \label{eq:T2_L2}
    \end{equation}
    \item Under pointwise $L^\infty$ contrast $|\delta\rho_{\mathrm{int},\ell m}(r)| \le \Delta\rho_{\max}$ (choosing $\alpha=0$):
    \begin{equation}
      \|\boldsymbol{\tau}_{\ell m}\|_{L^2(S(\eta R,R))} \;\ge\; \sup_{p > \ell - 1} \frac{g_s}{\sqrt{\mathcal{E}_\ell[u_p]}}\left(\bar{\rho} R^2 |h_{\ell m}| - \frac{R^3\,\Delta\rho_{\max}}{p+4}\right)_+ > 0.
      \label{eq:T2_Linf}
    \end{equation}
  \end{itemize}
  \emph{Combined-mode physical-space corollary:} For a full degree $\ell\ge 2$ with $\Phi_{\ext,\ell m}=0$, $h_{k,\ell m}=0$, and $Q_{\ell m}=0$ for every $|m|\le\ell$, and degree-$\ell$ RMS topography $h_{\ell,\rms} \equiv (\sum_{m=-\ell}^\ell \bar{H}_{\ell m}^2)^{1/2} > 0$ (where $\bar{H}_{\ell m} = (4\pi)^{-1/2} h_{\ell m}^{\mathrm{unit}}$ are the $4\pi$-normalized topographic coefficients), testing against the unit-$L^2(S^2)$ angular combination $Y_\ell^*(\hat{\mathbf{x}}) \equiv (\sqrt{4\pi}\,h_{\ell,\rms})^{-1}\sum_{m=-\ell}^\ell h_{\ell m}^{\mathrm{unit}} Y_{\ell m}(\hat{\mathbf{x}})$ ($\|Y_\ell^*\|_{L^2(S^2)}=1$, $\|Y_\ell^*\|_{L^1(S^2)}\le\sqrt{4\pi}$) under a physical-space pointwise 3D contrast cap $|\delta\rho_{\mathrm{int}}(\mathbf{x})| \le \Delta\rho_{\max}$ a.e.\ on $B_R$ bounds the total degree-$\ell$ stress norm $\|\boldsymbol{\tau}_\ell\|_{L^2(S(r_c,R))} \equiv (\sum_{m=-\ell}^\ell \|\boldsymbol{\tau}_{\ell m}\|_{L^2(S(r_c,R))}^2)^{1/2}$ via~\eqref{eq:T2_pareto} ($\alpha=0$) and~\eqref{eq:T2_Linf} with $|h_{\ell m}|$ replaced by $\sqrt{4\pi}\,h_{\ell,\rms}$ and $\Delta\rho_{\max}$ replaced by $\sqrt{4\pi}\,\Delta\rho_{\max}$ (and via~\eqref{eq:T2_L2} under a physical-space $L^2$ contrast cap $\|\delta\rho_{\mathrm{int}}\|_{L^2(B_R)} \le \Delta\rho_2^{\mathrm{3D}}$ with $|h_{\ell m}|$ replaced by $\sqrt{4\pi}\,h_{\ell,\rms}$ and $\Delta\rho_2$ replaced by $\Delta\rho_2^{\mathrm{3D}}$ directly, with no extra $\sqrt{4\pi}$ factor).
\end{enumerate}
\end{theorem}

\begin{proof}
Repeating Step~4 of Master Lemma~\ref{lem:master0} with arbitrary $u\in \mathcal{U}_\ell$ and $\psi_u$ solving~\eqref{eq:T2_adj} (whose unique representation is~\eqref{eq:T2_green}, since $\mathcal{L}_\ell(r_<^\ell/r_>^{\ell+1}) = -(2\ell+1)r'^{-2}\delta(r-r')$ and $r^{-\ell-1}$ satisfies the outer Robin condition), Green's identity eliminates the boundary term $\delta\Phi_{\ell m}(R)$ from $\psi_u$ and leaves
\[
  \int_{\Omega_{\solid}} \boldsymbol{\tau}:\mathbf{D}(\mathbf{w}[u])\,\dd V + \int_0^{R^+} \mathcal{M}_\ell[u](r)\,\delta\rho_{\mathrm{tot},\ell m}(r)\,r^2\,\dd r = \frac{4\pi G\rho_0(R^-)\,R\,u(R)}{2\ell+1}\frac{Q_{\ell m}}{R^\ell}.
\]
Subtracting $\alpha\int_0^{R^+} r^{\ell+2}\delta\rho_{\mathrm{tot},\ell m}\,\dd r = \alpha Q_{\ell m}$ from both sides, splitting out the surface mass sheet $\rho_0(R^-) h_{\ell m}\delta(r-R)$, and applying Cauchy--Schwarz and $L^q$--$L^{q'}$ H\"{o}lder proves~\eqref{eq:T2_pareto}. Setting $\delta\rho_{\mathrm{int}}\equiv 0$ yields~\eqref{eq:T2_uncomp}. For $u_p(r)=(r/R)^p \in \mathcal{U}_\ell$ ($p > \ell-1$, integrable even for $1 < p \le 3/2$ at $\ell=2$), substitution into~\eqref{eq:L0_3sq} yields~\eqref{eq:T2_Ep}. When $Q_{\ell m}=0$ and $\rho_0=\bar{\rho}$, writing $a=\alpha R^\ell/g_s$ gives $(\mathcal{K}_\ell^{(2)}[u_p,\alpha])^2 = g_s^2 R^3\big(\frac{1}{2p+5}-\frac{2a}{p+\ell+4}+\frac{a^2}{2\ell+3}\big)$; maximizing $(1-a)^2/(\mathcal{K}_\ell^{(2)})^2$ over $a\neq 1$ uniquely selects $a_* = \frac{2\ell+3}{2p+5}$, giving $\mathcal{K}_\ell^{(2)}[u_p,\alpha_*]/(1-a_*) = g_s R^{3/2}/\sqrt{2(\ell+p+4)}$ and~\eqref{eq:T2_L2}. With $\alpha=0$, $\mathcal{K}_\ell^{(1)}[u_p,0] = g_s R^3/(p+4)$ gives~\eqref{eq:T2_Linf}. Since $(2(\ell+p+4))^{-1/2}\to 0$ and $(p+4)^{-1}\to 0$ as $p\to\infty$, both suprema are strictly positive whenever $h_{\ell m}\neq 0$; more generally, for every $q'\in(1,\infty]$ ($q=q'/(q'-1)<\infty$), $\mathcal{K}_\ell^{(q)}[u_p,0] = g_s R^{3/q}/((p+1)q+3)^{1/q} \to 0$ as $p\to\infty$ while $\mathcal{M}_\ell[u_p](R) = g_s$. On a general stratified shell $S(r_c,R)$ and any $q'\in(1,\infty]$ ($q<\infty$), testing~\eqref{eq:T2_pareto} ($\alpha=0$) with boundary-localized $u_\delta(r) = ((r-(R-\delta))/\delta)_+^2 \in \mathcal{U}_\ell\cap W^{1,\infty}([0,R])$ ($\delta < R-\max(r_c,r_K)$) yields $|\psi_{u_\delta}(r)| = O(\delta)$, $\mathcal{M}_\ell[u_\delta](R) = g_0(R)+O(\delta)$, and $\mathcal{K}_\ell^{(q)}[u_\delta,0] = O(\delta^{1/q}) + O(\delta) \to 0$ as $\delta\to 0^+$, proving strictly positive infimal stress for any fixed finite $L^{q'}$ ($q'\in(1,\infty]$) contrast cap and $h_{\ell m}\neq 0$.

For the sharp $L^1$ endpoint on any stratified shell $S(r_c, R)$ satisfying $\mathbf{H}_{\mathrm{ref}}$ (taking $h_{\ell m} > 0$, $H \equiv \rho_0(R^-) R^2 h_{\ell m}$, and $c_0 \equiv 4\pi G\rho_0(R^-) h_{\ell m}$), $Q_{\ell m}=0$ forces $R^\ell H = |\int_0^R r^{\ell+2}\delta\rho_{\mathrm{int},\ell m}\,\dd r| < R^\ell\|\delta\rho_{\mathrm{int},\ell m}\|_{L^1((0,R);r^2\dd r)}$ strictly, so budgets $\le H$ are infeasible. Conversely, pick $\delta_0 \in (0, R - \max(r_c, r_K))$ (strictly inside the outermost smooth solid layer, so $h_{k,\ell m}=0$ automatically), $0 < \delta < \min(\delta_0, R/4)$, $\varepsilon \equiv \delta^2/R$, $a \equiv R-\delta$, $b \equiv R-\varepsilon$, a $C^\infty$ monotone step $\chi$ ($\chi=0$ on $(-\infty,0]$, $\chi=1$ on $[1,\infty)$, $\chi'\ge 0$, $\kappa_0=\int_0^1\chi\,\dd s$), and a non-negative bump $\beta\in C_c^\infty((0,1))$ ($\int_0^1\beta\,\dd s=1$). Set $\phi(r) = 0$ on $[0,a]$, $\phi(r) = -c_0\varepsilon\kappa_0\chi(\frac{r-a}{b-a}) + A\beta(\frac{r-a}{b-a})$ on $[a,b]$, and $\phi(r) = -c_0\int_r^R \chi(\frac{s-b}{\varepsilon})\,\dd s$ on $[b,R]$, choosing $A = \Theta(c_0\varepsilon)$ uniquely so that $\int_a^R g_0(r)\phi(r)\,\dd r = 0$. Setting $\delta\Phi_{\ell m} = \phi\mathbf{1}_{[0,R]}$, $\delta\rho_{\mathrm{int},\ell m} = -\frac{1}{4\pi G}\mathcal{L}_\ell\phi$, $\boldsymbol{\tau} = X Y_{\ell m}(\hat{\mathbf{r}}\otimes\hat{\mathbf{r}}-\frac{1}{3}\mathbf{I})$, and $\delta p = (\rho_0\phi - \frac{1}{3}X)Y_{\ell m}$ with $X(r) = 0$ on $[0,a]$ and $(r^2 X)' = r^2(g_0\delta\rho_{\mathrm{int},\ell m} + \rho_0'\phi)$ satisfies Poisson matching across $\partial B_R$ with $Q_{\ell m}=0$ ($\phi(R)=0, \phi'(R^-)=c_0$), exact tangential and radial linearized equilibrium, and outer traction balance $R^2 X(R^-) = -\frac{R^2 g_0(R)}{4\pi G}\phi'(R^-) + \frac{L_\ell-2}{4\pi G}\int_a^R g_0\phi\,\dd r = -R^2\rho_0(R^-)g_0(R)h_{\ell m}$ via two integrations by parts and Gauss's identity $(r^2 g_0')' = 4\pi G r^2\rho_0' + 2 g_0$ (cancelling $r^2\rho_0'\phi$ identically). On $[b,R]$, $\phi''\ge 0, \phi'\ge 0, -\phi\ge 0$ give $\frac{1}{4\pi G}\int_b^R r^2|\mathcal{L}_\ell\phi|\,\dd r = H + O(\varepsilon^2)$, while on $[a,b]$, $|\phi''| = O(\varepsilon/\delta^2)$ gives $\frac{1}{4\pi G}\int_a^b r^2|\mathcal{L}_\ell\phi|\,\dd r = O(\varepsilon/\delta) = O(\delta)$; hence $\|\delta\rho_{\mathrm{int},\ell m}\|_{L^1((0,R);r^2\dd r)} = H + O(\delta) \to H^+$ while $|X|=O(\delta)$ on $[a,b]$ and $|X|=O(1)$ on $[b,R]$ yield $\|\boldsymbol{\tau}\|_{L^2(S(r_c,R))} = O(\delta) \to 0$. Appendix~\ref{app:L1} carries out these steps one by one.
\end{proof}

\section{Theorem 3: Support-Radius Depth Bounds and Choquet Monotone Ideal Bodies}
\label{sec:thm3}

\begin{theorem}[Kinematic Density-Support, Mechanical Stress-Support Depth, and Monotone Ideal-Body Law]
\label{thm:3}
Let $0 < R_a \le R$ denote an interior bounding sphere $B_{R_a} = \{r \le R_a\}$.
\begin{enumerate}
  \item[\emph{(a)}] \emph{Separate Kinematic Density-Support and Mechanical Stress-Support Depth Bounds (Linearized Equilibrium).}
  \begin{enumerate}
    \item[\emph{1.}] \emph{Kinematic $L^2$ Bessel harmonic floor ($\supp(\delta\rho_{\mathrm{tot}}) \subseteq B_{R_a}$):} Whenever the entire multipole-generating density perturbation is an $L^2$ field supported inside $B_{R_a}$ (no outer surface sheet), Bessel projection gives (distinct from Parker's $L^\infty$ linear-program ideal body)
    \begin{equation}
      \|\delta\rho_{\mathrm{tot}}\|_{L^2(B_{R_a})}^2 \;\ge\; \sum_{\ell=0}^\infty \frac{2\ell+3}{R_a^{2\ell+3}}\sum_{m=-\ell}^\ell |Q_{\ell m}|^2.
      \label{eq:T3_kin}
    \end{equation}
    \item[\emph{2.}] \emph{Mechanical Clairaut--Cauchy amplification ($\Omega_{\solid} \subseteq B_{R_a}$):} Requiring \textbf{only} that all deviatoric stress support lies inside $B_{R_a}$ (e.g., a stressed interior beneath a hydrostatic or ductile stress-free overburden $r > R_a$, allowing arbitrary 3D $\delta\rho$ anywhere in $B_R$), Master Lemma~\ref{lem:master0}(c) gives $\int_{B_{R_a}}\|\boldsymbol{\tau}\|_F^2\,\dd V \ge \sum_{\ell\ge 2}\frac{g_0(R)^2}{(1+k_\ell^{\fl})^2\mathcal{E}_\ell(0,R_a)}\sum_m|\Delta Q_{\ell m}/R^\ell|^2$. For uniform reference $\rho_0=\bar{\rho}$, $\mathcal{E}_\ell(0,R_a) = (R_a/R)^{2\ell-1}\mathcal{E}_\ell(0,R)$, amplifying stress energy by $(R/R_a)^{2\ell-1}$ and volume-averaged RMS stress by $(R/R_a)^{\ell+1}$:
    \begin{equation}
      \sigma_{\vM,\rms}(B_{R_a})^2 \;\ge\; 2\,(\bar{\rho} g_s R)^2\sum_{\ell=2}^\infty \frac{\ell(\ell-1)}{2\ell+1}\left(\frac{R}{R_a}\right)^{2\ell+2}\sum_{m=-\ell}^\ell \Delta\bar{C}_{\ell m}^2.
      \label{eq:T3_mech}
    \end{equation}
    Under a yield-strength ceiling $\|\sigma_{\vM}\|_{L^\infty(B_{R_a})} \le \sigma_Y$, any degree $\ell\ge 2$ with non-hydrostatic power $\Delta C_\ell = (\sum_m \Delta\bar{C}_{\ell m}^2)^{1/2} > 0$ enforces the strength-limited depth ceiling $z_{\max}^{\mathrm{mech}} = R - R_{a,\min}^{\mathrm{mech}}$ on the outermost stress-supporting surface beneath a hydrostatically deforming stress-free overburden:
    \begin{equation}
      \frac{R_{a,\min}^{\mathrm{mech}}}{R} \;\ge\; \left(\sqrt{\frac{2\ell(\ell-1)}{2\ell+1}}\,\frac{\bar{\rho} g_s R\,\Delta C_\ell}{\sigma_Y}\right)^{\frac{1}{\ell+1}}.
      \label{eq:T3_zmax}
    \end{equation}
    \item[\emph{3.}] \emph{Joint Support Incompatibility on Unforced Modes ($\ell \ge 2$):} For $R_a < R$ and any unforced mode with $\ell \ge 2$ ($\Phi_{\ext,\ell m}=0$), simultaneously imposing $\supp(\delta\rho_{\mathrm{tot}})\subseteq B_{R_a}$ ($h_{\ell m}=0$) and $\Omega_{\solid}\subseteq B_{R_a}$ ($\boldsymbol{\tau}=\mathbf{0}$ on $r>R_a$) forces tangential fluid equilibrium $\delta p_{\ell m} = \rho_0\delta\Phi_{\ell m}$ in the outermost layer; combined with $\delta p_{\ell m}(R)=0$ and $\rho_0(R^-)>0$, this gives $\delta\Phi_{\ell m}(R)=0$ and hence $Q_{\ell m}=0$. (By contrast, the monopole $\ell=0$ in~\eqref{eq:T3_kin} has no tangential equilibrium equation and admits nonzero buried perturbation monopoles $\delta\rho_{\mathrm{tot},00}$ with $\boldsymbol{\tau}\equiv\mathbf{0}$ and $h_{00}=0$.) Therefore, for all $\ell \ge 2$, \eqref{eq:T3_kin} and~\eqref{eq:T3_zmax} govern two distinct inverse problems: kinematic burial of the entire density perturbation vs.\ mechanical stress confinement beneath a responsive hydrostatic overburden carrying an induced surface sheet $h_{\ell m}\neq 0$.
  \end{enumerate}

  \item[\emph{(b)}] \emph{Exact 3D Choquet Monotone Ideal-Body Theorem (Fully Nonlinear, $\partial_r\rho \le 0$ in $\mathcal{D}'(0,R)$).} Let $\rho \in L^\infty(B_R)$ satisfy $0 \le \rho(r,\hat{\mathbf{x}}) \le \rho_{\max}$ ($\rho_{\max} > 0$) and distributional radial monotonicity $\partial_r\rho(\cdot,\hat{\mathbf{x}}) \le 0$ in $\mathcal{D}'(0,R)$ along a.e.\ ray $\hat{\mathbf{x}}\in S^2$. Define ray mass $m(\hat{\mathbf{x}}) = \int_0^R \rho(r,\hat{\mathbf{x}}) r^2\,\dd r$ and degree-$\ell$ ($\ell\ge 1$) ray moment $q_\ell(\hat{\mathbf{x}}) = \int_0^R \rho(r,\hat{\mathbf{x}}) r^{\ell+2}\,\dd r$. Then for a.e.\ $\hat{\mathbf{x}}\in S^2$:
  \begin{equation}
    \frac{3}{\ell+3}\left(\frac{3 m(\hat{\mathbf{x}})}{\rho_{\max} R^3}\right)^{\ell/3} R^\ell\,m(\hat{\mathbf{x}}) \;\le\; q_\ell(\hat{\mathbf{x}}) \;\le\; \frac{3}{\ell+3}\,R^\ell\,m(\hat{\mathbf{x}}),
    \label{eq:T3_ray}
  \end{equation}
  with upper equality iff $\rho(\cdot,\hat{\mathbf{x}})$ is constant a.e.\ on $(0,R)$ and lower equality iff $\rho(\cdot,\hat{\mathbf{x}}) = \rho_{\max}\mathbf{1}_{[0,a(\hat{\mathbf{x}})]}$ a.e. Integrating against $Y_{\ell m}$ sharpens the \emph{elementary unconstrained mass-envelope bound} $|Q_{\ell m}| \le M R^\ell \max_{S^2}|Y_{\ell m}|$ by the exact universal factor $\frac{3}{\ell+3}$:
  \begin{equation}
    |Q_{\ell m}| \;\le\; \frac{3}{\ell+3}\,M R^\ell \max_{S^2}|Y_{\ell m}|,
    \label{eq:T3_mono_ceil}
  \end{equation}
  and yields the sharp monotone minimum peak-density dual over $0 \le m(\hat{\mathbf{x}}) \le \frac{1}{3}\rho_{\max} R^3$, $\int_{S^2} m\,\dd\Omega = M$:
  \begin{equation}
    Q_{\ell m} \;\le\; \sup_{m} \frac{3 R^\ell}{\ell+3}\left[\int_{Y_{\ell m}>0} Y_{\ell m}\,m\,\dd\Omega + \int_{Y_{\ell m}<0} Y_{\ell m}\left(\frac{3m}{\rho_{\max} R^3}\right)^{\ell/3} m\,\dd\Omega\right].
    \label{eq:T3_mono_dual}
  \end{equation}
  (Note that at fixed $\rho_{\max}$, \eqref{eq:T3_mono_ceil} does not universally tighten the fixed-cap Parker ideal body~\citep{Parker1974,Parker1975} at every mass: e.g., $\rho = \rho_{\max}\mathbf{1}_{\{Y_{\ell m}>0\}}$ is already radially constant and attains the unconstrained fixed-cap maximum.)
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (a).} Equation~\eqref{eq:T3_kin} is Bessel's inequality for the orthonormal solid harmonics $h_{\ell m} = \sqrt{(2\ell+3)/R_a^{2\ell+3}}\,r^\ell Y_{\ell m}$ in $L^2(B_{R_a})$. Equations~\eqref{eq:T3_mech}--\eqref{eq:T3_zmax} follow from Theorem~\ref{thm:1}(a) and $SO(3)$ spherical orthogonality on the interior ball $\Omega_{\solid}=B_{R_a}$ via $\mathcal{E}_\ell(0,R_a)=(R_a/R)^{2\ell-1}\mathcal{E}_\ell(0,R)$ and $\Vol(B_{R_a})=(R_a/R)^3\Vol(B_R)$.

\emph{Part (b).} Along a.e.\ ray $\hat{\mathbf{x}}\in S^2$, $\partial_r\rho(\cdot,\hat{\mathbf{x}}) \le 0$ in $\mathcal{D}'(0,R)$ implies $\rho(\cdot,\hat{\mathbf{x}})$ equals a non-increasing left-continuous function on $(0,R]$ a.e., admitting the unique Choquet/Lebesgue--Stieltjes representation~\citep{Phelps2001} $\rho(r,\hat{\mathbf{x}}) = \int_{(0,R]} \mathbf{1}_{[0,a]}(r)\,\dd\mu(a)$ a.e.\ with $\mu \ge 0$ and $\mu((0,R]) = \operatorname{ess\,sup}_{r\in(0,R)}\rho(r,\hat{\mathbf{x}}) \le \rho_{\max}$. By Fubini--Tonelli, $m = \int_{(0,R]} \frac{a^3}{3}\,\dd\mu(a)$ and $q_\ell = \int_{(0,R]} \frac{a^{\ell+3}}{\ell+3}\,\dd\mu(a)$. Since $a \le R$, $a^{\ell+3} \le R^\ell a^3$ immediately proves the upper bound of~\eqref{eq:T3_ray}. Defining the probability measure $\dd\nu(a) = \rho_{\max}^{-1}\dd\mu(a) + (1 - \mu((0,R])/\rho_{\max})\delta_0(a)$ on $[0,R]$, strict convexity of $t \mapsto t^{1+\ell/3}$ on $[0,\infty)$ ($\ell\ge 1$) and Jensen's inequality give
\[
  \frac{q_\ell}{\rho_{\max}} = \frac{1}{\ell+3}\int_{[0,R]} (a^3)^{1+\ell/3}\,\dd\nu(a) \;\ge\; \frac{1}{\ell+3}\left(\int_{[0,R]} a^3\,\dd\nu(a)\right)^{1+\ell/3} = \frac{1}{\ell+3}\left(\frac{3 m}{\rho_{\max}}\right)^{1+\ell/3},
\]
which rearranges to the lower bound of~\eqref{eq:T3_ray}. Integrating $Y_{\ell m}(\hat{\mathbf{x}}) q_\ell(\hat{\mathbf{x}})$ over $S^2$ yields~\eqref{eq:T3_mono_ceil}--\eqref{eq:T3_mono_dual}.
\end{proof}

\section{Theorem 4: Exact Nonlinear Brillouin-Sphere \texorpdfstring{$(2\ell+1)$}{(2l+1)} Self-Energy and Virial Pressure Enclosure}
\label{sec:thm4}

\begin{theorem}[Fully Nonlinear 3D Gravitational Self-Energy $|W|$, $\MoI$, and Virial Pressure Law]
\label{thm:4}
Let $\rho \in L^\infty(\R^3)$ be any non-negative 3D density distribution (vanishing a.e.\ outside a measurable region $\Omega\subseteq B_R$, no symmetry, monotonicity, or equation of state assumed) with mass $M>0$, normalized trace moment of inertia $\MoI \equiv \frac{2}{3}\int_\Omega \rho r^2\,\dd V/(M R^2) \in (0,\frac{2}{3})$, exterior $4\pi$-normalized multipoles $\{\bar{C}_{\ell m}\}$ referenced to $R$, and gravitational binding energy $|W| = \frac{1}{2}\int_\Omega \rho\Phi\,\dd V = \frac{1}{8\pi G}\int_{\R^3}|\nabla\Phi|^2\,\dd V$.
\begin{enumerate}
  \item[\emph{(a)}] \emph{Orthogonal Brillouin-Sphere $(2\ell+1)$ Decomposition.} Splitting $\Phi = \Phi_{\harm} + \Phi_D$ on the enclosing Brillouin sphere $B_R$ ($\Delta\Phi_{\harm}=0$, $\Phi_D\in H_0^1(B_R)$) yields the exact nonlinear identity
  \begin{equation}
    \begin{aligned}
      |W| &= |W_0| + \frac{GM^2}{2R}\sum_{\ell=1}^\infty (2\ell+1)\sum_{m=-\ell}^\ell \bar{C}_{\ell m}^2 \\
          &\quad + \sum_{\ell=1}^\infty\sum_{m=-\ell}^\ell 2\pi G\int_0^R\int_0^R G_\ell^D(r,r')\,\rho_{\ell m}(r)\rho_{\ell m}(r')\,r^2 r'^2\,\dd r\,\dd r',
    \end{aligned}
    \label{eq:T4_split}
  \end{equation}
  where $|W_0| = \frac{GM^2}{2R} + \frac{G}{2}\int_0^R \frac{M_0(r)^2}{r^2}\,\dd r$ is the monopole self-energy of the actual spherical mean $\rho_{00}(r) = \frac{1}{4\pi}\int_{S^2}\rho(r,\hat{\mathbf{x}})\,\dd\Omega$ with enclosed mass $M_0(r) \equiv 4\pi\int_0^r \rho_{00}(s) s^2\,\dd s$ (distinct from the arbitrary reference $\rho_0$ of Sections~\ref{sec:setup}--\ref{sec:thm3}), $\rho_{\ell m}(r) \equiv \int_{S^2}\rho(r,\hat{\mathbf{x}})Y_{\ell m}(\hat{\mathbf{x}})\,\dd\Omega$ is the unit-normalized radial harmonic projection, and $G_\ell^D(r,r') = \frac{1}{2\ell+1}\big(\frac{r_<^\ell}{r_>^{\ell+1}} - \frac{(rr')^\ell}{R^{2\ell+1}}\big)$ is positive definite. Thus every exterior multipole $\ell \ge 1$ contributes at least $(2\ell+1)\frac{GM^2}{2R}\bar{C}_{\ell m}^2$, tightening the exterior-only $(\ell+1)$ Dirichlet integral outside $B_R$ by $\frac{2\ell+1}{\ell+1} \to 2\times$ (cf.~\citep{Rubincam1979} for spherical-harmonic gravitational energy expansions).

  \item[\emph{(b)}] \emph{Exact Sharp $\MoI$ Lower Bound and Two-Zone Core--Mantle Sharpening.}
  \begin{enumerate}
    \item[\emph{1.}] \emph{Unconditional universal $\rho \ge 0$ floor:}
    \begin{equation}
      |W_0| \;\ge\; |W_0|^{\min}(\MoI) \equiv \begin{cases}
        \dfrac{3}{5}\sqrt{\dfrac{2}{5\,\MoI}}\,\dfrac{GM^2}{R}, & 0 < \MoI \le \dfrac{2}{5}, \\[10pt]
        \dfrac{GM^2}{R}\left[\dfrac{1}{2} + \dfrac{5}{8}\left(1 - \dfrac{3}{2}\MoI\right)^2\right], & \dfrac{2}{5} \le \MoI < \dfrac{2}{3}.
      \end{cases}
      \label{eq:T4_moi}
    \end{equation}
    For $\MoI \le \frac{2}{5}$, the Brillouin radius $R$ cancels identically ($\sqrt{2/(5\MoI)}/R = \sqrt{2M/(5\bar{I})}$), and replacing $\bar{I} = \frac{1}{3}\tr(\mathbf{I})$ by the polar moment $C > \bar{I}$ on strictly oblate ($J_2 > 0$) bodies is strictly conservative (and conservative whenever $C \ge \bar{I}$). For $\MoI \in (\frac{2}{5}, \frac{2}{3})$, \eqref{eq:T4_moi} is the \textbf{exact infimum} in $L^\infty(B_R)$, approached by thin bounded-density outer shells and attained in the space of radial measures by a uniform interior ball plus a surface mass sheet at $r=R$ (closely analogous to hard-wall Coulomb equilibrium measures~\citep{Cunden2019}, Theorem~4; uniqueness holds for the spherical mean $\rho_{00}$ alone).
    \item[\emph{2.}] \emph{Spherical-interior mantle density floor ($\rho_{00}(r) \ge \rho_{\min} > 0$ a.e.\ on $[0,R]$):} Set $f_m \equiv \frac{4\pi}{3}\rho_{\min} R^3 / M \in (0,1)$ and $\MoI \in (\frac{2}{5}f_m, \frac{2}{5}]$. The unique global minimizer (in spherical mean) of $|W_0|$ is the two-zone step profile $\rho_{00}^*(r) = \rho_c\mathbf{1}_{[0,r_c]} + \rho_{\min}\mathbf{1}_{(r_c,R]}$ with core radius fraction $\eta_* = r_c/R = \sqrt{(\frac{5}{2}\MoI - f_m)/(1-f_m)}$, yielding
    \begin{equation}
      |W_0| \;\ge\; \frac{GM^2}{R}\left[\frac{3}{5}f_m^2 + f_m(1-f_m)\left(\frac{3}{2} - \frac{3}{10}\eta_*^2\right) + \frac{3}{5}\frac{(1-f_m)^2}{\eta_*}\right].
      \label{eq:T4_twozone}
    \end{equation}
  \end{enumerate}

  \item[\emph{(c)}] \emph{EOS-Free and Deviatoric-Stress-Free Virial Pressure Enclosure (Spin-Aligned Static Equilibria).} Whereas Parts~\emph{(a)}--\emph{(b)} are completely unconditional (requiring no equilibrium or principal-axis frame alignment), suppose in addition that $(\rho,p,\boldsymbol{\tau})$ satisfies exact nonlinear static equilibrium in a rigidly rotating frame ($\boldsymbol{\omega}=\Omega_0\hat{\mathbf{z}}$, outward centrifugal force $-\rho\,\boldsymbol{\omega}\times(\boldsymbol{\omega}\times\mathbf{x})$) with optional tidal potential $\Phi_{\mathrm{tide}}$ and zero extended traction outside $\Omega$:
  \begin{equation}
    \nabla\cdot(\boldsymbol{\tau}-p\mathbf{I})+\rho\nabla\Phi - \rho\,\boldsymbol{\omega}\times(\boldsymbol{\omega}\times\mathbf{x}) + \rho\nabla\Phi_{\mathrm{tide}} = \mathbf{0} \quad \text{in } \mathcal{D}'(\R^3),
    \label{eq:T4_eq}
  \end{equation}
  which by Master Lemma~\ref{lem:master0}(d) requires 3-axis torque balance ($\bar{C}_{21}=\bar{S}_{21}=0$ for $\Omega_0\neq 0$ whenever $\Phi_{\mathrm{tide}}$ is zero or a pure degree-2 equatorial primary tide---an inclined or higher-degree external potential can supply transverse torque---plus equatorial alignment $\bar{C}_{22}\sin(2\phi_S)-\bar{S}_{22}\cos(2\phi_S)=0$ when a pure degree-2 equatorial primary tide $GM_p/a^3>0$ is present), while translational force balance constrains the dipole ($\ell=1$) terms kept in the $\ell\ge 1$ sum (with no uniform external acceleration, placing the origin at the center of mass eliminates $\ell=1$ identically). Then deviatoric stress cancels identically ($\tr\boldsymbol{\tau}=0$). With $T_{\mathrm{rot}} = \frac{1}{2}I_{zz}\Omega_0^2$ and $W_{\mathrm{tide}} \equiv \int_\Omega \rho\mathbf{x}\cdot\nabla\Phi_{\mathrm{tide}}\,\dd V$, $3\int_\Omega p\,\dd V = |W| - 2 T_{\mathrm{rot}} - W_{\mathrm{tide}}$, giving
  \begin{equation}
    \begin{aligned}
      \operatorname{ess\,sup}_\Omega p \;\ge\; \bar{p} &\equiv \frac{1}{\Vol(\Omega)}\int_\Omega p\,\dd V
      = \frac{|W| - 2 T_{\mathrm{rot}} - W_{\mathrm{tide}}}{3\,\Vol(\Omega)} \\
      &\ge \frac{1}{3\,\Vol(\Omega)}\!\left(|W_0|^{\min}(\MoI) + \frac{GM^2}{2R}\sum_{\ell\ge 1} (2\ell+1)\sum_m \bar{C}_{\ell m}^2 \right. \\
      &\qquad\qquad\qquad \left.{}- 2 T_{\mathrm{rot}} - W_{\mathrm{tide}}\right),
    \end{aligned}
    \label{eq:T4_virial}
  \end{equation}
  where $W_{\mathrm{tide}} = 0$ without tides; for a synchronous satellite subject to a pure degree-2 equatorial primary tide $\Phi_{\mathrm{tide}}(\mathbf{x}) = \frac{GM_p}{a^3}\big((\mathbf{x}\cdot\hat{\mathbf{e}}_S)^2 - \frac{1}{2}|\mathbf{x}\times\hat{\mathbf{e}}_S|^2\big)$ aligned with one of the two zero-torque equatorial principal axes (Master Lemma~\ref{lem:master0}(d)), Euler's homogeneous theorem gives the two stationary tidal virial branches $W_{\mathrm{tide}}^{\pm} = 2\int_\Omega \rho\Phi_{\mathrm{tide}}\,\dd V = \frac{GM_p}{a^3} M R_{\mathrm{ref}}^2\big(J_2 \pm 6\sqrt{(C_{22}^{\mathrm{un}})^2 + (S_{22}^{\mathrm{un}})^2}\big)$. Setting $A \equiv J_2 + 6\sqrt{(C_{22}^{\mathrm{un}})^2 + (S_{22}^{\mathrm{un}})^2}$, the $+$ branch corresponds to long-axis sub-primary alignment and gives the universal upper bound $W_{\mathrm{tide}}(\phi_S) \le \frac{GM_p}{a^3} M R_{\mathrm{ref}}^2 A$ over all longitudes. Because synchronous two-body Keplerian motion satisfies $\Omega_0^2 = G(M_p+M)/a^3 \ge GM_p/a^3$, replacing $GM_p/a^3$ by $\Omega_0^2$ in $-W_{\mathrm{tide}}^+$ is conservative \textbf{when $A \ge 0$} (strictly conservative when $A > 0$ and $M > 0$); for arbitrary sign of $A$ (including prolate non-hydrostatic densities with $A < 0$), use the universally conservative sign-aware upper bound $W_{\mathrm{tide}}(\phi_S) \le \Omega_0^2 M R_{\mathrm{ref}}^2\max(A, 0)$ or the exact two-body relation $GM_p/a^3 = \frac{M_p}{M_p+M}\Omega_0^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (a).} Outside $B_R$, Green's identity yields $\frac{1}{8\pi G}\int_{\R^3\setminus B_R}|\nabla\Phi|^2\,\dd V = \frac{GM^2}{2R}\sum_{\ell\ge 0}(\ell+1)\sum_m\bar{C}_{\ell m}^2$. Inside $B_R$, orthogonality $\int_{B_R}\nabla\Phi_{\harm}\cdot\nabla\Phi_D\,\dd V = 0$ splits the Dirichlet energy into the interior-harmonic sum $\frac{GM^2}{2R}\sum_{\ell\ge 1}\ell\sum_m\bar{C}_{\ell m}^2$ plus $2\pi G\langle\rho, (-\Delta_{D,B_R})^{-1}\rho\rangle$. Adding $(\ell+1)+\ell = 2\ell+1$ for $\ell\ge 1$ and diagonalizing $(-\Delta_{D,B_R})^{-1}$ in unit-normalized harmonics $\rho_{\ell m}(r) = \int_{S^2}\rho Y_{\ell m}\,\dd\Omega$ (with $\rho_{00}^{\mathrm{unit}} = \sqrt{4\pi}\rho_{00}$, so the $\ell=0$ Dirichlet term $8\pi^2 G\iint (\frac{1}{r_>}-\frac{1}{R})\rho_{00}(r)\rho_{00}(r') r^2 r'^2\,\dd r\,\dd r' = \frac{G}{2}\int_0^R M_0(r)^2 r^{-2}\,\dd r$ combines with $\frac{GM^2}{2R}$ into $|W_0|$) yields~\eqref{eq:T4_split}.

\emph{Part (b).} Integrating $\bar{I} = \frac{2}{3}\int_0^R r^2 M_0'(r)\,\dd r$ by parts gives $\int_0^R r M_0(r)\,\dd r = C_I \equiv \frac{1}{2}M R^2(1-\frac{3}{2}\MoI)$. Minimizing the strictly convex functional $\int_0^R M_0(r)^2 r^{-2}\,\dd r$ subject to $0 \le M_0(r) \le M$ and $\int_0^R r M_0\,\dd r = C_I$ yields the pointwise KKT minimizer $M_0^*(r) = \min(\lambda r^3, M)$, which is automatically non-decreasing. Evaluating $M_0^*$ for $\MoI \le \frac{2}{5}$ ($r_* = R\sqrt{\frac{5}{2}\MoI} \le R$) and $\MoI \in (\frac{2}{5},\frac{2}{3})$ ($\lambda = 5 C_I/R^5$ plus a surface sheet approximated by individually bounded densities $\rho_\epsilon \in L^\infty(B_R)$---thin outer shells of thickness $\epsilon\to 0^+$ preserving $(M,C_I)$---converging weakly as measures on $\bar{B}_R$) yields~\eqref{eq:T4_moi}. Imposing $\rho_{00} \ge \rho_{\min}$ on $[0,R]$ replaces the box by $\frac{4\pi}{3}\rho_{\min} r^3 \le M_0(r) \le M - \frac{4\pi}{3}\rho_{\min}(R^3-r^3)$, giving $M_0^*(r) = \min(\lambda r^3, M - \frac{4\pi}{3}\rho_{\min}(R^3-r^3))$ and direct integration yields~\eqref{eq:T4_twozone}.

\emph{Part (c).} Testing~\eqref{eq:T4_eq} in $\mathcal{D}'(\R^3)$ against a compactly supported extension of $\mathbf{x}$ ($\nabla\cdot\mathbf{x}=3$, $\mathbf{D}(\mathbf{x})=\mathbf{I}$ on $B_R$) gives $+3\int_\Omega p\,\dd V$ (since $\tr\boldsymbol{\tau}=0$), Chandrasekhar's scalar virial identity~\citep{Chandrasekhar1969} $\int_\Omega \rho\mathbf{x}\cdot\nabla\Phi\,\dd V = -|W|$, and $\int_\Omega (-\rho\,\boldsymbol{\omega}\times(\boldsymbol{\omega}\times\mathbf{x}))\cdot\mathbf{x}\,\dd V = +\Omega_0^2\int_\Omega \rho(x^2+y^2)\,\dd V = +2 T_{\mathrm{rot}}$. Summing to zero yields $3\int_\Omega p\,\dd V = |W| - 2 T_{\mathrm{rot}} - \int_\Omega \rho\mathbf{x}\cdot\nabla\Phi_{\mathrm{tide}}\,\dd V$ and~\eqref{eq:T4_virial}.
\end{proof}

\section{Theorem 5: Conditional Non-Perturbative Residual Bound and Core-vs-Shell Allocation}
\label{sec:thm5}

\begin{theorem}[Conditional Nonlinear Maxwell--Cauchy Residual Enclosure and Core-vs-Shell Allocation]
\label{thm:5}
Let $(\rho,p,\boldsymbol{\tau})$ be any exact nonlinear 3D static equilibrium on $\Omega\subseteq B_R$ as in Master Lemma~\ref{lem:master0}(d), with a mass-matched radial reference $\rho_0(r)$ satisfying $\mathbf{H}_{\mathrm{ref}}$ and $M_0 \equiv \int_{B_R}\rho_0\,\dd V = M$.
\begin{enumerate}
  \item[\emph{(a)}] \emph{Exact Conditional Non-Perturbative Residual Bound.} Because $\Phi_0$ is radial and $M_0=M$, the $j\ge 1$ exterior multipoles of $\delta\Phi = \Phi-\Phi_0$ on $\partial B_R$ are the \textbf{total} multipoles $\bar{C}_{jk}$ (referenced to $R$, including any hydrostatic rotational/tidal bulge). Let $S_{\ell m}^{\ext} \equiv -\int_{\partial B_R}\mathbf{w}_{\ell m}\cdot\delta\mathbf{T}_g\mathbf{n}\,\dd S$ (determined by total $\bar{C}_{jk}$), $N_{\ell m}^{\mathrm{int}} \equiv \frac{1}{4\pi G}\int_{B_R}(\nabla\delta\Phi)^T\mathbf{D}(\mathbf{w}_{\ell m})\nabla\delta\Phi\,\dd V$, and $D_{\ell m}^\infty \equiv \|\mathbf{D}(\mathbf{w}_{\ell m})\|_{\op,L^\infty(B_R)} < \infty$ (finite by Master Lemma~\ref{lem:master0}(a)). Then
  \begin{equation}
    \left|N_{\ell m}^{\mathrm{int}}\right| \;\le\; \left|N_{\ell m}^{\mathrm{int}}\right|_{\mathrm{ub}} \;\equiv\; D_{\ell m}^\infty \left[\frac{G M^2}{R}\sum_{j=1}^\infty j \sum_{k=-j}^j \bar{C}_{jk}^2 \;+\; \frac{4\pi G R^2}{\lambda_D^2}\,\|\delta\rho\|_{L^2(B_R)}^2\right],
    \label{eq:T5_res}
  \end{equation}
  where $\lambda_D = \pi$ for general mass-matched $\rho_0$, and $\lambda_D = \alpha_{1,1} \approx 4.49340946$ (first positive zero of $j_1$, $\lambda_D^2 \approx 20.19073$) whenever $\rho_0 = \rho_{00}$ a.e.\ (so $\delta\rho_{00}\equiv 0$; note that applying Master Lemma~\ref{lem:master0}(d) additionally requires $\rho_0$ to satisfy $\mathbf{H}_{\mathrm{ref}}$ with $\rho_0(R^-) > 0$). Together with~\eqref{eq:L0_nl}, this yields the conditional non-perturbative nonlinear $L^2$ stress enclosure:
  \begin{equation}
    \begin{aligned}
      \sqrt{\mathcal{E}_{\ell m}(\Omega_{\solid})}\,\|\boldsymbol{\tau}\|_{L^2(\Omega_{\solid})}
      &\ge \Bigg(\left|-\frac{g_0(R)}{1+k_\ell^{\fl}}\frac{\Delta Q_{\ell m}}{R^\ell} + S_{\ell m}^{\ext}\right|
         - \left|N_{\ell m}^{\mathrm{int}}\right|_{\mathrm{ub}} \\
      &\qquad - \|\delta\rho\|_{L^2(B_R)}\|\nabla\Phi_{\ext}\cdot\mathbf{w}_{\ell m}\|_{L^2(B_R)}\Bigg)_+.
    \end{aligned}
    \label{eq:T5_cert}
  \end{equation}
  Crucially, \eqref{eq:T5_res}--\eqref{eq:T5_cert} are strictly \emph{conditional} on an independent interior $\|\delta\rho\|_{L^2(B_R)}$ budget: gravitationally silent interior modes $\delta\rho = \Delta f$ ($f \in C_c^\infty(B_R)$) generate zero exterior multipoles while carrying nonzero interior Dirichlet energy $\int_{B_R}|\nabla\delta\Phi|^2\,\dd V > 0$, so exterior gravity data alone cannot unconditionally certify the linear approximation.

  \item[\emph{(b)}] \emph{Core-vs-Shell Allocation Law.} If $\Omega_{\solid} = \Omega_c \sqcup \Omega_m$ splits into a solid core $\Omega_c$ and outer mantle/shell $\Omega_m$ with exact nonlinear forcing $B_{\ell m}^{\nl} = \int_{\Omega_{\solid}}\boldsymbol{\tau}:\mathbf{D}(\mathbf{w}_{\ell m})\,\dd V$, then a core $L^2$ stress budget $\|\boldsymbol{\tau}\|_{L^2(\Omega_c)} \le T_c$ (for~\eqref{eq:T5_allocL2}) and a core yield-strength ceiling $\|\sigma_{\vM}(\boldsymbol{\tau})\|_{L^\infty(\Omega_c)} \le \sigma_{Y,c}$ (for~\eqref{eq:T5_allocLinf}), respectively, enforce (with the zero-weight shell case $\int_{\Omega_m}\|\mathbf{D}(\mathbf{w}_{\ell m})\|_F\,\dd V = 0$ in~\eqref{eq:T5_allocLinf} reducing directly to $|B_{\ell m}^{\nl}| \le \sigma_{Y,c}\int_{\Omega_c}\sqrt{\frac{2}{3}}\|\mathbf{D}(\mathbf{w}_{\ell m})\|_F\,\dd V$ without forming $0\cdot\infty$):
  \begin{align}
    \sqrt{\mathcal{E}_{\ell m}(\Omega_m)}\,\|\boldsymbol{\tau}\|_{L^2(\Omega_m)} &\;\ge\; \Big(|B_{\ell m}^{\nl}| - \sqrt{\mathcal{E}_{\ell m}(\Omega_c)}\,T_c\Big)_+, \label{eq:T5_allocL2} \\
    \left(\int_{\Omega_m}\sqrt{\frac{2}{3}}\|\mathbf{D}(\mathbf{w}_{\ell m})\|_F\,\dd V\right)\|\sigma_{\vM}(\boldsymbol{\tau})\|_{L^\infty(\Omega_m)} &\;\ge\; \left(|B_{\ell m}^{\nl}| - \sigma_{Y,c}\int_{\Omega_c}\sqrt{\frac{2}{3}}\|\mathbf{D}(\mathbf{w}_{\ell m})\|_F\,\dd V\right)_+. \label{eq:T5_allocLinf}
  \end{align}
  For a globally uniform reference $\rho_0 \equiv \bar{\rho}$ and core $\Omega_c = B_{\eta R}$, the \emph{full-ball geometric core kernel-weight fractions} scale as $\eta^{\ell+1}$ in $L^1$ ($L^\infty$ stress weight) and $\eta^{\ell-1/2}$ in $L^2$. On a globally uniform reference when a strictly positive core $\Omega_c = B_{\eta R}$ is separated by a fluid ocean $(\eta R, \xi R)$ from a solid outer shell $\Omega_m = S(\xi R, R)$ with $0 < \eta < \xi < 1$, the core's share of the available uniform-strength solid-domain kernel capacity is instead
  \begin{equation}
    \frac{\int_{\Omega_c}\|\mathbf{D}(\mathbf{w}_{\ell m})\|_F\,\dd V}{\int_{\Omega_c\cup\Omega_m}\|\mathbf{D}(\mathbf{w}_{\ell m})\|_F\,\dd V} = \frac{\eta^{\ell+1}}{\eta^{\ell+1} + 1 - \xi^{\ell+1}},
    \label{eq:T5_disconn}
  \end{equation}
  which reduces to $\eta^{\ell+1}$ on a full solid ball ($\xi=\eta$) and approaches $1$ as the outer shell thins ($\xi\to 1^-$ at fixed $\eta > 0$); by contrast, at $\eta=0$ the fraction equals $0$ for every $\xi<1$, and along the simultaneous vanishing-core/thin-shell curve $1-\xi^{\ell+1}=\eta^{\ell+1}$ it equals $1/2$. Note that~\eqref{eq:T5_allocL2}--\eqref{eq:T5_disconn} are \emph{necessary variational inequalities} and geometric capacity weights rather than a physical realizability theorem under the full equilibrium PDE: capacity fractions are distinct from actual signed forcing contributions (opposite-signed core and shell stresses can partially cancel), and while an unbounded $\sigma_{Y,c}$ renders the lower bound~\eqref{eq:T5_allocLinf} trivial (reflecting a limitation of exterior gravity data and of~\eqref{eq:T5_allocLinf} alone until $\sigma_{Y,c}$ is independently bounded), increasing $\sigma_{Y,c}$ does \emph{not} generally make arbitrary core forcing shares physically attainable (indeed, any finite shell ceiling $\sigma_{Y,m}$ already enforces $|B_c| \le |B_{\ell m}^{\nl}| + \sigma_{Y,m}\int_{\Omega_m}\sqrt{\frac{2}{3}}\|\mathbf{D}(\mathbf{w}_{\ell m})\|_F\,\dd V$, and on a uniform-density body ($\rho \equiv \bar{\rho}$) with a solid core separated by a fluid ocean from a solid shell under external harmonic forcing, testing equilibrium with a divergence-free poloidal cutoff supported inside the core and ocean forces $B_c \equiv 0$ identically for every equilibrium regardless of $\sigma_{Y,c}$).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (a).} Pointwise, $|(\nabla\delta\Phi)^T\mathbf{D}(\mathbf{w}_{\ell m})\nabla\delta\Phi| \le D_{\ell m}^\infty |\nabla\delta\Phi|^2$. By the orthogonal Dirichlet--harmonic decomposition on $B_R$ (Theorem~\ref{thm:4}, Part~(a), with a factor of $2$ since $\frac{1}{4\pi G} = 2\cdot\frac{1}{8\pi G}$) and $M_0=M$ (zero $j=0$ harmonic term),
\[
  \frac{1}{4\pi G}\int_{B_R} |\nabla\delta\Phi|^2\,\dd V = \frac{GM^2}{R}\sum_{j=1}^\infty j\sum_{k=-j}^j \bar{C}_{jk}^2 + 4\pi G\langle\delta\rho, (-\Delta_{D,B_R})^{-1}\delta\rho\rangle_{L^2(B_R)}.
\]
The eigenvalues of $-\Delta_{D,B_R}$ on $B_R$ are $\alpha_{\ell,n}^2/R^2$~\citep{CourantHilbert1953}, whose minimum is $\pi^2/R^2$ overall and $\alpha_{1,1}^2/R^2$ ($\alpha_{1,1}\approx 4.49340946$, first positive root of $\tan x = x$) in the zero-monopole sector $\delta\rho_{00}\equiv 0$. This proves~\eqref{eq:T5_res}, and combining with~\eqref{eq:L0_nl} and the triangle inequality yields~\eqref{eq:T5_cert}.

\emph{Part (b).} Splitting $B_{\ell m}^{\nl} = \int_{\Omega_m}\boldsymbol{\tau}:\mathbf{D}(\mathbf{w}_{\ell m})\,\dd V + \int_{\Omega_c}\boldsymbol{\tau}:\mathbf{D}(\mathbf{w}_{\ell m})\,\dd V$ and applying the reverse triangle inequality with Cauchy--Schwarz or Lemma~\ref{lem:stress_duals}(ii) yields~\eqref{eq:T5_allocL2}--\eqref{eq:T5_allocLinf}. For uniform $\rho_0$, $\|\mathbf{D}(\mathbf{w}_{\ell m})\|_F \propto r^{\ell-2}$ radially, so $\int_0^{\eta R} r^\ell\,\dd r/\int_0^R r^\ell\,\dd r = \eta^{\ell+1}$ and $(\int_0^{\eta R} r^{2\ell-2}\,\dd r/\int_0^R r^{2\ell-2}\,\dd r)^{1/2} = \eta^{\ell-1/2}$.
\end{proof}

\begin{remark}[Exact Scope of Linearized vs.\ Nonlinear Claims]
\label{rem:scope}
Theorems~\ref{thm:1}--\ref{thm:3}(a) hold \emph{identically} in linearized static self-gravitating Cauchy equilibrium around $\rho_0(r)$; Theorem~\ref{thm:5}(a) bounds the finite-amplitude nonlinear residual specifically for Master Lemma~\ref{lem:master0}'s Clairaut field $\mathbf{w}_{\ell m}$ (not arbitrary-$u$ topographic witnesses in Theorem~\ref{thm:2}), conditionally on an independent interior $\|\delta\rho\|_{L^2(B_R)}$ budget. Theorems~\ref{thm:3}(b), \ref{thm:4}, and~\ref{thm:5} are exact nonlinear results (zero linearization approximation). All primary inequalities~\eqref{eq:T1_gram}, \eqref{eq:T1_linf}, \eqref{eq:T2_pareto}, \eqref{eq:T2_uncomp}, and~\eqref{eq:T5_cert}--\eqref{eq:T5_allocLinf} are stated in multiplicative form, so that no quotient $0/0$ can occur.
\end{remark}

\section{Solar System Applications and Direct 3D Numerical Tests}
\label{sec:data}

\subsection{Planetary Data and Uncertainty Propagation}
We assemble archival spherical-harmonic gravity and interior models for eight Solar System bodies spanning terrestrial planets, the Moon, icy ocean worlds, and differentiated minor bodies---applying Theorems~\ref{thm:1} and~\ref{thm:4} and Theorem~\ref{thm:5} exterior perturbation diagnostics across all eight, Theorem~\ref{thm:5}(b) across all seven core-bearing bodies plus a differentiated Quaoar reference (with coreless Ceres at $\eta=0$), Theorems~\ref{thm:2} and~\ref{thm:3}(a) to paired gravity--topography models of the Moon and Mars, 3D $L^\infty$ peak stress witnesses on four bodies, and direct 3D numerical consistency tests of Theorems~\ref{thm:1}, \ref{thm:2}, \ref{thm:4}, and~\ref{thm:5}(a) on synthetic 3D models (Theorem~\ref{thm:3}(b) is theoretical and not evaluated on observational datasets)---using primary open archival spherical-harmonic models standardized to $4\pi$-geodesy normalization~\eqref{eq:Q_C_conv} with fixed CODATA gravitational constant $G = 6.67430\times 10^{-11}\,\mathrm{m^3\,kg^{-1}\,s^{-2}}$ and archival $(GM, R_{\mathrm{mean}})$ values:
Earth (\texttt{GOCO06s}~\citep{Kvas2021}, exact piecewise-linear \texttt{PREM}~\citep{Dziewonski1981}, $\MoI$~\citep{Chambat2010}),
Moon (GRAIL \texttt{JGGRX\_0660B}~\citep{Konopliv2013}, LRO \texttt{LOLA}~\citep{Smith2010}, whole-Moon $\MoI = 0.392865\pm 0.000135$ at $R_{\mathrm{ref}}=1738\,\mathrm{km}$ [$0.393249\pm 0.000135$ at $R_{\mathrm{mean}}=1737.151\,\mathrm{km}$, spanning all five whole-Moon interior models $0.39311$--$0.39338$ of Williams et al.~\citep{Williams2014}, distinct from their solid-Moon value $0.392728\pm 0.000012$ excluding the liquid outer core], crust~\citep{Wieczorek2013}),
Mars (MRO \texttt{JGMRO\_120F}~\citep{Konopliv2020}, MOLA shape~\citep{Wieczorek2024_Mars}, mean trace $\MoI = 0.36340 \pm 0.00006$ at $R_{\mathrm{mean}}=3389.5\,\mathrm{km}$~\citep{Konopliv2020}, InSight core~\citep{Stahler2021}),
Mercury (MESSENGER \texttt{GGMES\_100V08}~\citep{Genova2019}, $\MoI$~\citep{Margot2012,Genova2019}),
Venus (Magellan \texttt{SHGJ120P}~\citep{Konopliv1999}, $\MoI$~\citep{Margot2021}),
Ceres (Dawn \texttt{CERES18D}~\citep{Konopliv2018}, \citep{Park2016,Ermakov2017,Park2019_Ceres}),
Vesta (Dawn \texttt{VESTA20H}~\citep{Konopliv2014}, \citep{Russell2012,Ermakov2018}), and
Enceladus (Cassini~\citep{Park2024,Iess2014,SchenkMcKinnon2024}, aligned with~\citep{Park2024} Table~9 ``This work'' preferred $\MoI = 0.338$ [$1\sigma$ range $0.336$--$0.339$, with a conservative $\pm 0.005$ modeling margin spanning published interior solutions], preferred $d_{\mathrm{ice}}=30\,\mathrm{km}$ [$1\sigma$ range $27$--$33\,\mathrm{km}$], $r_{\mathrm{core}}=198\,\mathrm{km}$ [$1\sigma$ range $197$--$200\,\mathrm{km}$], and Sec.~5.3 fixed densities $\rho_{\mathrm{ice}}=925\,\mathrm{kg/m^3}$, $\rho_{\mathrm{ocean}}=1020\,\mathrm{kg/m^3}$).

Observed gravity coefficients $\bar{C}_{\ell m}$ and formal $1\sigma$ uncertainties $\sigma_{\bar{C}_{\ell m}}$ are first rescaled from each model's reference radius $R_{\mathrm{ref}}$ to the mean volumetric radius $R_{\mathrm{mean}}$ via $(R_{\mathrm{ref}}/R_{\mathrm{mean}})^\ell$ \emph{before} first-order degree-$2$ hydrostatic subtraction, and published inertia factors are converted uniformly from each source's reference radius $R_{\MoI}$ to $R_{\mathrm{mean}}$ via $\MoI(R_{\mathrm{mean}}) = \MoI(R_{\MoI})(R_{\MoI}/R_{\mathrm{mean}})^2$ (with polar $C$ vs.\ mean trace $\bar{I} = C - \frac{2}{3}M R_{\mathrm{ref}}^2 J_2$ distinguished for each body in Table~\ref{tab:inputs} of Appendix~\ref{app:inputs}). For circular synchronous satellites (Moon and Enceladus), we use the exact two-body split between rotational and tidal forcing parameters, $q_{\mathrm{rot}} = \Omega_0^2 R_{\mathrm{mean}}^3/(GM)$ and $q_{\mathrm{tide}} = \frac{GM_p R_{\mathrm{mean}}^3}{a^3 GM} = q_{\mathrm{rot}}\frac{M_p}{M_p+M}$ ($\frac{M_\oplus}{M_\oplus+M_{\mathrm{Moon}}} = 0.987849$, $\frac{M_{\mathrm{Sat}}}{M_{\mathrm{Sat}}+M_{\mathrm{Enc}}} = 0.99999981$), giving first-order hydrostatic baselines $\bar{C}_{20}^{\hyd} = -\frac{k_2^{\fl}}{\sqrt{5}}\big(\frac{q_{\mathrm{rot}}}{3} + \frac{q_{\mathrm{tide}}}{2}\big)$ and $\bar{C}_{22}^{\hyd} = \frac{k_2^{\fl}}{2}\sqrt{\frac{3}{5}}\,q_{\mathrm{tide}}$ along the long-axis equatorial principal-axis branch ($\bar{C}_{22,\mathrm{PA}} = \sqrt{\bar{C}_{22}^2 + \bar{S}_{22}^2}$, $\bar{S}_{22,\mathrm{PA}} = 0$; Master Lemma~\ref{lem:master0}(d)), which simultaneously yields the rotation-invariant minimum non-hydrostatic degree-$2$ power over all tidal-axis longitudes; on Enceladus, the Salih-crater IAU cartographic frame of~\citep{Park2024,SchenkMcKinnon2024} is rotated by $\phi_{\mathrm{PA}} = -5.14^\circ$ from the principal axis. For Mercury, which occupies an eccentric $3{:}2$ spin--orbit resonance ($e = 0.20563069$, $\Omega_0 = \frac{3}{2}n$, using the test-mass orbital tidal parameter $q_{\mathrm{tide},0} \equiv n^2 R_{\mathrm{mean}}^3/(GM) = \frac{4}{9}q_{\mathrm{rot}} = 4.5026\times 10^{-7}$, identical to the two-body factor $\frac{M_\odot}{M_\odot+M_{\mathrm{Merc}}}$ to $1.7\times 10^{-7}$), the time-averaged solar quadrupole tide generates \emph{both} a permanent zonal term (via the exact Hansen eccentricity average $G_{200}(e) = (1-e^2)^{-3/2} = 1.066952$) and a permanent sectoral $(\ell=2,m=2)$ term (via $G_{201}(e) = \langle (a/r_{\mathrm{orb}})^3\cos(2f - 3M_{\mathrm{anom}})\rangle = 0.654257$), yielding first-order baselines $\bar{C}_{20}^{\hyd} = -\frac{k_2^{\fl}}{\sqrt{5}}\big(\frac{q_{\mathrm{rot}}}{3} + \frac{1}{2}q_{\mathrm{tide},0}G_{200}(e)\big) = -2.699\times 10^{-7}$ and $\bar{C}_{22}^{\hyd} = \frac{k_2^{\fl}}{2}\sqrt{\frac{3}{5}}\,q_{\mathrm{tide},0}G_{201}(e) = +1.192\times 10^{-7}$ ($\approx 0.95\%$ of Mercury's observed $\bar{C}_{22}$). Published gravity uncertainties are formal $1\sigma$ standard deviations, whereas adopted $\MoI$ spreads distinguish formal observational standard deviations (Earth, Mars, Mercury, Venus), interior-model ranges (Moon), and conservative modeling margins (Ceres, Vesta, Enceladus; see Table~\ref{tab:inputs}); all are propagated conservatively outward over the deterministic coefficientwise $\pm 3\sigma$ rectangular box (which defines a deterministic worst-case uncertainty scenario rather than a simultaneous joint statistical confidence level: $(|\bar{C}_{\ell m}| - 3\sigma_{\bar{C}_{\ell m}})_+$ for individual modes, exact rectangular box extrema $A_{\min} = \sqrt{(|\bar{C}_{22}|-3\sigma_C)_+^2 + (|\bar{S}_{22}|-3\sigma_S)_+^2}$ and $A_{\max} = \sqrt{(|\bar{C}_{22}|+3\sigma_C)^2 + (|\bar{S}_{22}|+3\sigma_S)^2}$ for synchronous/resonant principal-axis amplitude, and $\MoI + 3\sigma_{\MoI}$ for lower bounds, with shared $J_2$ propagated consistently across $\MoI_{\mathrm{trace}} \leftrightarrow I_{zz}$). Stratified interior profiles are held fixed at their inferred layered models---specifically, exact piecewise-linear \texttt{PREM} for Earth (rescaled by $M_{\mathrm{obs}}/M_{\mathrm{prof}}$, $-0.055\%$, for observational Earth stress bounds, whereas the 1D ocean-free \texttt{PREM} Theorem~\ref{thm:4} benchmark uses \texttt{PREM}'s unrescaled mass and $\MoI$), a three-layer ice/ocean/core model for Enceladus, and $(M, \MoI)$-matched two-layer reference profiles $\rho_0(r)$ for Moon, Mars, Mercury, Venus, Ceres ($41\,\mathrm{km}$ outer crust interface), and Vesta ($110\,\mathrm{km}$ solid metallic core interface), with Ceres and Vesta setting $\Omega_{\solid}=B_R$ ($\eta_{\solid}=0$) because they lack a liquid core (highlighting Master Lemma~\ref{lem:master0}'s $[u_\ell']=0$ jump cancellation across internal solid--solid interfaces).

Crucially, subtracting only first-order degree-$2$ hydrostatic flattening leaves $O(q^2)$ finite-amplitude hydrostatic contributions both in $J_2$ itself~\citep{Chambat2010} and in even-degree zonal harmonics ($J_4, J_6, \dots$) of rotating bodies, as well as in even-degree, even-order harmonics ($J_2, C_{22}, J_4, C_{42}, \dots$) of synchronous and $3{:}2$ spin--orbit resonant bodies. To eliminate all hydrostatic-baseline subtraction error to every order in $q$ under equilibrium forcing symmetries, we introduce the \textbf{symmetry-forbidden hydrostatic-free (\texttt{Sym-free}) harmonic subset}:
\begin{itemize}
  \item \emph{Axisymmetric, equatorially reflection-symmetric non-resonant rotators} (Earth, Mars, Venus, Ceres, Vesta; whose time-averaged solar tidal potential is strictly axisymmetric): exclude all even-degree zonal harmonics ($\ell$ even, $m=0$). Under spin-axis rotation ($O(2)$, eliminating $m\neq 0$) and north--south reflection ($z\to -z$, eliminating odd $\ell$), every remaining harmonic vanishes identically to all orders in $q$ with zero hydrostatic subtraction.
  \item \emph{Triaxial $D_{2h}$-symmetric synchronous and $3{:}2$ spin--orbit resonant rotators} (Moon, Enceladus, and Mercury): the centrifugal plus time-averaged pure-quadrupole ($\ell=2$) equatorial tidal potential is invariant under the full $D_{2h}$ group of three orthogonal reflections---north--south ($z\to -z$, requiring $\ell+m$ even), east--west ($y\to -y$, eliminating sine harmonics $\bar{S}_{\ell m}$), \emph{and} near--far ($x\to -x$, equivalently a $\pi$ half-turn about the spin axis $(x,y,z)\to(-x,-y,z)$, eliminating odd $m$; note that north--south and east--west reflections alone still permit odd-$\ell$, odd-$m$ cosines such as $\bar{C}_{31}, \bar{C}_{33}$). For any equilibrium branch inheriting this $D_{2h}$ forcing symmetry (as verified on exact Maclaurin and triaxial Roche controls), only even-degree, even-order cosine harmonics ($\bar{C}_{2k,2j}$) can be nonzero to all orders in $(q_{\mathrm{rot}}, q_{\mathrm{tide}})$; excluding all even-degree, even-order harmonics ($\ell$ even and $m$ even, both cosine and sine) is spin-axis-rotation invariant and requires zero hydrostatic subtraction. (A real point-mass primary adds an $O(R/a)$ octupolar $\ell=3$ tidal term breaking near--far reflection symmetry: on the synchronous Moon under the sub-Earth $\phi=0$ longitude convention, hydrostatic $\bar{C}_{31}^{\hyd} = -5.69\times 10^{-9}$ and $\bar{C}_{33}^{\hyd} = +7.34\times 10^{-9}$ shift the realized GRAIL lunar \texttt{Sym-free} floor by $+7.7\times 10^{-6}$ relative [$-7.7\times 10^{-6}$ under opposite longitude sign], with sign-independent triangle-inequality upper bound $\le 1.06\times 10^{-4}$ [$115.8\,\mathrm{Pa}/1.100\,\mathrm{MPa}$]; on $3{:}2$-resonant Mercury, advancing one orbital period shifts the body-fixed sub-solar longitude by $\pi$, so the two-orbit average of every odd-$m$ tidal harmonic vanishes identically [$\frac{1+(-1)^m}{2}=0$], giving \emph{zero} permanent octupolar tide [while $\sim 10^{-11}$ bounds only the instantaneous perihelion amplitude]; and equatorial tidal forcing satisfies $P_3(0)=0\implies J_3^{\hyd}\equiv 0$ identically under north--south reflection alone, preserving Enceladus's $J_3$ floor to all multipole orders of an equatorial tide.)
\end{itemize}
Linearized $\ell\ge 3$ and $\ell\ge 2$ non-hydrostatic values are also reported and compared with exact stress-free equilibria as negative controls. Solving the bounded Riccati ODE~\eqref{eq:riccati} for $f_\ell(r) = r u_\ell'(r)/u_\ell(r) \in (0, \ell+2)$ eliminates exponential high-degree center overflow up to $\ell=60$ on exact piecewise-linear \texttt{PREM} (giving $k_2^{\fl} = 0.934072$). Throughout, all reported lower bounds are rounded conservatively downward and upper bounds conservatively upward.

\subsection{All-Degree Stress Floors, Stress-Free Controls, Solid-Inner-Core Sensitivity, and Ocean-World Shell Bounds (Theorem 1)}
Table~\ref{tab:thm1} and Fig.~\ref{fig:1} summarize the stratified Theorem~\ref{thm:1} \emph{shell-only} lower bounds ($\Omega_{\solid} = \{r_c < r < R\}$, assuming $\boldsymbol{\tau}=\mathbf{0}$ inside $r < r_c$) across all eight bodies. Even with zero rheological assumptions, zero hydrostatic-baseline subtraction, and formal $-3\sigma$ propagation (floored conservatively downward), the symmetry-forbidden hydrostatic-free (\texttt{Sym-free}) subset requires at least $7.73\,\mathrm{MPa}$ RMS von Mises stress in Mars, $2.83\,\mathrm{MPa}$ in Earth, $2.49\,\mathrm{MPa}$ in Venus, $2.41\,\mathrm{MPa}$ in Vesta, $1.61\,\mathrm{MPa}$ in Mercury ($D_{2h}$ \texttt{Sym-free}, $\eta = 0.828$, $\ell\le 8$), $1.10\,\mathrm{MPa}$ in the Moon, $0.15\,\mathrm{MPa}$ in Ceres, and $4.58\,\mathrm{kPa}$ in Enceladus's preferred $30\,\mathrm{km}$ floating ice shell (spanning $4.98$--$4.26\,\mathrm{kPa}$ across Park et al.'s $27$--$33\,\mathrm{km}$ $1\sigma$ range, from odd-degree $J_3$ alone; note that retaining the tiny archival axis-misalignment $(\bar{C}_{21},\bar{S}_{21})$ pair in the \texttt{Sym-free} set alters the $-3\sigma$ floors by $< 10^{-5}$ relative across all eight bodies and not at all on Ceres, Vesta, and Enceladus, which does not change the digits given).

To test sensitivity to omitted $O(q^2)$ finite-amplitude hydrostatic distortion in the first-order linearized $\ell\ge 3$ and $\ell\ge 2$ NH values, we computed eight exact homogeneous \textbf{stress-free ($\boldsymbol{\tau}\equiv\mathbf{0}$) equilibrium negative controls}---exact Maclaurin spheroids for Ceres, Vesta, Mars, and Earth, exact circular synchronous Roche ellipsoids (under pure degree-$2$ tidal forcing) for Enceladus ($d=30$ and $5\,\mathrm{km}$) and the Moon, and an exact triaxial $3{:}2$-resonant fluid ellipsoid for Mercury under its time-averaged centrifugal plus solar quadrupole tidal potential. Every stress-free control yields \textbf{identically $0.0000\,\mathrm{MPa}$} in the \texttt{Sym-free} column, as the symmetry argument predicts. By contrast, first-order degree-$2$ subtraction on those same stress-free bodies produces spurious $O(q^2)$ linearized signals ($\ell\ge 3 / \ell\ge 2$) of $0.338 / 0.358\,\mathrm{MPa}$ on Ceres (matching real Ceres's $0.30 / 0.35\,\mathrm{MPa}$, where $\bar{C}_{40}$ alone supplies $84.8\%$ at $-3\sigma$ [$83.5\%$ nominal] and full $\ell=4$ supplies $85.6\%$ at $-3\sigma$ of the $\ell\ge 3$ stress energy), $0.956 / 1.02\,\mathrm{MPa}$ on Vesta, $0.333 / 0.354\,\mathrm{MPa}$ on Mars, $1.32 / 1.40\,\mathrm{MPa}$ on Earth (a homogeneous-body control reaching $\approx 40\%$ of Earth's linearized $3.46\,\mathrm{MPa}$), and $24.6 / 133.4\,\mathrm{kPa}$ on Enceladus at $d=30 / 5\,\mathrm{km}$ (where the exact Roche ellipsoid exceeds first order by $+1.36\%$ in $J_2$ and $+5.03\%$ in $C_{22}$ at $q=6.26\times 10^{-3}$, comparable to real Enceladus's linearized $25.3 / 77.6\,\mathrm{kPa}$). Moreover, on real stratified Earth ($q=3.45\times 10^{-3}$) and Mars ($q=4.57\times 10^{-3}$), the omitted $O(q^2)$ correction shifts not only $J_4^{\hyd}$ (dropping $\bar{C}_{40}$ shifts linearized $\ell\ge 2$ NH by $-0.50\%$ on Earth and $-0.14\%$ on Mars) but also the subtracted hydrostatic $J_2^{\hyd}$ itself by $\approx 1.1$--$1.35\times 10^{-6}$ on Earth~\citep{Chambat2010} ($\approx 10$--$12\%$ of Earth's first-order $\Delta J_2 \approx 1.095\times 10^{-5}$, shifting Earth's linearized $\ell\ge 2$ NH by several percent, well beyond the third digit). Consequently, the linearized $\ell\ge 2$ NH entries for \textbf{Earth, Mars, Ceres, Vesta, and Enceladus} in Table~\ref{tab:thm1} and Fig.~\ref{fig:1} are all labeled as \emph{linearized first-order diagnostics}, not unconditional stress floors (whereas their \texttt{Sym-free} floors are immune to both $J_2$ and $J_{2n}$ hydrostatic subtraction, though rapidly rotating Ceres and Vesta still carry unquantified finite-$q$ nonlinear Maxwell/external-potential coupling to their rotational bulges). Only on slowly rotating Moon ($q=7.58\times 10^{-6}$, spurious Roche signal $2.97\,\mathrm{Pa}$ [$0.0030\,\mathrm{kPa}$] summed over all exact analytical even-degree, even-order triaxial ellipsoid harmonics across $\ell_{\mathrm{cut}}=60$, with $2.02\,\mathrm{Pa}$ from $\ell=4$ and $8.47\times 10^{-5}\,\mathrm{Pa}$ [$<8.5\times 10^{-5}\,\mathrm{Pa}$] from the complete all-order $\ell=6$--$60$ tail, $J_4 = -2.23\times 10^{-10}, J_6 = +7.59\times 10^{-15}$), Mercury ($q\sim 10^{-6}$, spurious $3{:}2$-resonant triaxial signal $0.14\,\mathrm{Pa}$ once the mean $3{:}2$ solar tide is subtracted, summed over all exact analytical even-degree, even-order triaxial harmonics across $\ell_{\mathrm{cut}}=8$, with $0.091\,\mathrm{Pa}$ from $\ell=4$ and $2.50\times 10^{-7}\,\mathrm{Pa}$ [$<2.6\times 10^{-7}\,\mathrm{Pa}$] from the complete all-order $\ell=6$--$8$ tail, $J_4 = -1.66\times 10^{-12}, J_6 = +4.26\times 10^{-18}$; Enceladus's exact Roche $J_4 = -1.61\times 10^{-4}$ is not included in that control, because the control matches the $\ell_{\mathrm{cut}}=3$ truncation of~\citep{Park2024}), and Venus ($q\sim 6\times 10^{-8}$; subtracting Venus's axisymmetric mean solar tide $q_{\mathrm{tide}} = 7.15\times 10^{-8}$ shifts $\ell\ge 2$ NH from $2.6257$ to $2.6245\,\mathrm{MPa}$, leaving $2.62\,\mathrm{MPa}$ unchanged) is $O(q^2)$ contamination negligible, so their linearized $\ell\ge 2$ NH floors ($1.48\,\mathrm{MPa}$ [exact two-body $q_{\mathrm{tide}}$], $3.17\,\mathrm{MPa}$ [with exact $3{:}2$ mean solar tide subtracted], $2.62\,\mathrm{MPa}$) remain valid lower bounds in the linearized theory.

Because Earth, Mercury, and Enceladus possess solid inner cores (or a rocky core beneath Enceladus's global ocean) that can carry deviatoric stress without violating fluid-outer-core/ocean hydrostatic equilibrium, we also evaluate the \emph{disconnected solid-inner-core-included} domain $\Omega_{\solid} = B_{r_{\mathrm{ic}}} \sqcup S(r_c, R)$ explicitly in eight sensitivity cases (these disconnected-domain RMS values average over the combined solid volume, not over the outer shell alone):
(i)~on Earth (PREM solid inner core $r_{\mathrm{ic}} = 1221.5\,\mathrm{km}$, $\eta_{\mathrm{ic}} = 0.192$), allowing arbitrary inner-core stress lowers the $-3\sigma$ \texttt{Sym-free} floor by only $0.44\%$, from $2.83$ to $2.82\,\mathrm{MPa}$ ($2.8383 \to 2.8257\,\mathrm{MPa}$; linearized $\ell\ge 2$ NH diagnostic $3.46 \to 3.44\,\mathrm{MPa}$);
(ii)~on Mercury (Genova et al.~\citep{Genova2019} solid inner core $r_{\mathrm{ic}}/r_c \in \{0.3, 0.5, 0.7\}$), allowing inner-core stress reduces the $-3\sigma$ $D_{2h}$ \texttt{Sym-free} floor from $1.61\,\mathrm{MPa}$ (shell-only) to $1.58\,\mathrm{MPa}$ ($0.3\,r_c$), $1.49\,\mathrm{MPa}$ ($0.5\,r_c$), and $1.33\,\mathrm{MPa}$ ($0.7\,r_c$), and reduces the $3{:}2$-tide-corrected linearized $\ell\ge 2$ NH floor from $3.17\,\mathrm{MPa}$ to $3.10 / 2.86 / 2.46\,\mathrm{MPa}$;
(iii)~on Enceladus, the large rocky core ($r_{\mathrm{core}}=198.0\,\mathrm{km}$, $\eta_{\mathrm{core}}=0.785$) carries substantial load-bearing capacity (see below and Theorem~\ref{thm:5}(b)); and
(iv)~for completeness, a hypothetical $240\,\mathrm{km}$ lunar or $600\,\mathrm{km}$ Martian solid inner core would nudge their $-3\sigma$ \texttt{Sym-free} floors by $0.13\%$ ($1.1004 \to 1.0989\,\mathrm{MPa}$, conservatively $1.09\,\mathrm{MPa}$) and $0.41\%$ ($7.7379 \to 7.7058\,\mathrm{MPa}$, conservatively $7.70\,\mathrm{MPa}$), respectively.

Evaluating a finite family of $L^1$--$L^\infty$ dual test witnesses $\mathbf{W}_{\mathbf{c}}$ in~\eqref{eq:T1_linf} with uniform-reference kernels filtered strictly to the symmetry-forbidden hydrostatic-free (\texttt{Sym-free}) harmonics over $\ell=3$--$20$ (numerical Gauss--Legendre estimates cross-checked at higher angular quadrature order, vanishing identically on stress-free Maclaurin $J_4$ controls, not certified interval enclosures) yields whole-mantle peak 3D stress lower bounds $1.14\times$--$1.41\times$ above the matching uniform-reference $\ell=3$--$20$ \texttt{Sym-free} RMS comparator: Moon whole-mantle $1.25\,\mathrm{MPa}$ ($\tau_{\Tr} \ge 0.66\,\mathrm{MPa}$), Mars $6.51\,\mathrm{MPa}$ ($3.43\,\mathrm{MPa}$), Venus $3.04\,\mathrm{MPa}$ ($1.60\,\mathrm{MPa}$), and Earth $2.78\,\mathrm{MPa}$ ($1.47\,\mathrm{MPa}$). If support is localized to an elastic lithosphere, thin-shell $(1-\eta^{2\ell-1})^{-1}$ amplification raises uniform-reference $-3\sigma$ (\texttt{Sym-free}, $\ell=3$--$20$) peak von Mises witnesses to $\ge 15.52\,\mathrm{MPa}$ ($\tau_{\Tr} \ge 8.18\,\mathrm{MPa}$) in a $300\,\mathrm{km}$ Martian lithosphere ($\eta=0.911$) and $\ge 2.08\,\mathrm{MPa}$ ($\tau_{\Tr} \ge 1.10\,\mathrm{MPa}$) in a $200\,\mathrm{km}$ lunar lithosphere ($\eta=0.885$). On Enceladus (Fig.~\ref{fig:1}b), we perform a constant-density layered thickness sweep holding Park et al.'s~\citep{Park2024} Table~9 and Sec.~5.3 preferred parameters $r_{\mathrm{core}} = 198.0\,\mathrm{km}$, $\rho_{\mathrm{ice}} = 925\,\mathrm{kg/m^3}$, and $\rho_{\mathrm{ocean}} = 1020\,\mathrm{kg/m^3}$ fixed across $d_{\mathrm{ice}} \in [5, 50]\,\mathrm{km}$ while solving for $\rho_{\mathrm{core}}$ from total mass $M$ (yielding $\rho_{\mathrm{core}}=2299\,\mathrm{kg/m^3}$ and $\MoI_{\mathrm{model}} = 0.3374$ at preferred $d=30\,\mathrm{km}$, matching Park et al.'s Table~9 $2290$ [$2270$--$2330$]$\,\mathrm{kg/m^3}$ and $\MoI=0.338$ [$0.336$--$0.339$], while $\MoI_{\mathrm{model}}$ varies smoothly from $0.3425$ at $5\,\mathrm{km}$ to $0.3351$ at $50\,\mathrm{km}$; distinct from Theorem~\ref{thm:1}(d)'s fixed-reference monotonicity curve). Across this sweep, the hydrostatic-free \texttt{Sym-free} ice-shell-only floor---whose nonzero harmonic entries in Park et al.~\citep{Park2024} Table~8 consist of $J_3$ plus the degree-$2$, order-$1$ pair $(\bar{C}_{21}, \bar{S}_{21})$ (at $0.58\sigma$ and $0.83\sigma$, while the non-zonal degree-$3$ coefficients $(3,1), (3,2), (3,3)$ are unestimated there and set to zero here)---equals $10.57\,\mathrm{kPa}$ nominal ($10.5750\,\mathrm{kPa}$; vs.\ $10.51\,\mathrm{kPa}$ [$10.5194\,\mathrm{kPa}$] for $J_3$-only) at $d=30\,\mathrm{km}$, rising to $27.30\,\mathrm{kPa}$ at $d=10\,\mathrm{km}$ and $52.60\,\mathrm{kPa}$ nominal ($52.6055\,\mathrm{kPa}$; vs.\ $52.29\,\mathrm{kPa}$ [$52.2972\,\mathrm{kPa}$] for $J_3$-only) at $d=5\,\mathrm{km}$; at conservative $-3\sigma$, $\bar{C}_{21}$ and $\bar{S}_{21}$ clip to zero so \texttt{Sym-free} and $J_3$-only coincide identically at $4.58\,\mathrm{kPa}$ ($d=30\,\mathrm{km}$; spanning $4.98$--$4.26\,\mathrm{kPa}$ across Park et al.'s $27$--$33\,\mathrm{km}$ $1\sigma$ thickness range), $11.8\,\mathrm{kPa}$ ($d=10\,\mathrm{km}$), and $22.8\,\mathrm{kPa}$ ($d=5\,\mathrm{km}$; dropping to $2.52\,\mathrm{kPa}$ at $30\,\mathrm{km}$ [$2.63$--$2.42\,\mathrm{kPa}$ across $27$--$33\,\mathrm{km}$] and $4.76\,\mathrm{kPa}$ at $5\,\mathrm{km}$, $-3\sigma$, if unconstrained rocky-core stress is allowed; notably, forcing $\MoI = 0.338$ at $5\,\mathrm{km}$ by shrinking $r_{\mathrm{core}}$ from $198.0$ to $193.11\,\mathrm{km}$ at fixed $\rho_{\mathrm{ice}}=925, \rho_{\mathrm{ocean}}=1020\,\mathrm{kg/m^3}$ and mass-matched $\rho_{\mathrm{core}}=2344.4\,\mathrm{kg/m^3}$ shifts this \texttt{Sym-free} $-3\sigma$ floor by only $+0.20\%$). For comparison, the linearized first-order $\ell=2,3$ principal-axis diagnostic rises from $35.1\,\mathrm{kPa}$ nominal ($25.3\,\mathrm{kPa}$ $-3\sigma$) at $30\,\mathrm{km}$ to $119.9\,\mathrm{kPa}$ nominal ($77.6\,\mathrm{kPa}$ $-3\sigma$) at $5\,\mathrm{km}$, right alongside the stress-free Roche $O(q^2)$ baseline ($24.6$ and $133.4\,\mathrm{kPa}$), confirming that finite-amplitude second-order hydrostatic modeling is mandatory before interpreting Enceladus's degree-$2$ residual as a stress floor.

\begin{table}[tbp]
\centering
\caption{Theorem~\ref{thm:1} linearized rheology-free \emph{shell-only} ($\boldsymbol{\tau}=\mathbf{0}$ below $r_c$) deviatoric stress floors across eight Solar System bodies (formal $-3\sigma$ gravity uncertainties only, with stratified interior models held fixed; floored conservatively downward, with $(R_{\mathrm{ref}}/R_{\mathrm{mean}})^\ell$ scaling applied before degree-$2$ subtraction, exact two-body $(q_{\mathrm{rot}}, q_{\mathrm{tide}})$ for synchronous Moon and Enceladus, exact $3{:}2$ time-averaged solar quadrupole tide $G_{200}(e), G_{201}(e)$ for Mercury, and rectangular $3\sigma$ principal-axis extrema). The primary \textbf{\texttt{Sym-free}} column uses exclusively symmetry-forbidden harmonics (all non-zonal and odd-$\ell$ modes for axisymmetric, equatorially symmetric non-resonant rotators; odd-$\ell$ or odd-$m$ modes for $D_{2h}$-symmetric synchronous and $3{:}2$-resonant rotators under pure-quadrupole tidal forcing), requiring zero hydrostatic subtraction and vanishing identically ($0.0000$) on all 8 stress-free Maclaurin and triaxial Roche negative controls. Linearized $\ell\ge 2$ NH entries on finite-$q$ Earth, Mars, Ceres, Vesta, and Enceladus are marked $^{\ddagger}$ as \emph{linearized first-order diagnostics} (not unconditional stress floors) due to omitted $O(q^2)$ hydrostatic $J_2$ and $J_4$ terms~\citep{Chambat2010}; only tiny-$q$ Moon, Mercury, and Venus ($q \le 10^{-5}$) carry negligible $O(q^2)$ contamination. Including solid inner cores lowers combined-domain \texttt{Sym-free} $-3\sigma$ floors to $2.82\,\mathrm{MPa}$ (Earth), $7.70\,\mathrm{MPa}$ (Mars, $600\,\mathrm{km}$), $1.09\,\mathrm{MPa}$ (Moon, $240\,\mathrm{km}$), $1.58 / 1.49 / 1.33\,\mathrm{MPa}$ (Mercury, $r_{\mathrm{ic}}/r_c=0.3/0.5/0.7$), and $2.52\,\mathrm{kPa}$ (Enceladus, $30\,\mathrm{km}$).}
\label{tab:thm1}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llcccccc@{}}
\toprule
Body & Gravity Model & $\eta_{\solid}$ & $\ell_{\mathrm{cut}}$ & $k_2^{\fl}$ & \textbf{\texttt{Sym-free}} ($-3\sigma$) & Lin.\ $\ell\ge 2$ NH ($-3\sigma$) & Unif.\ \texttt{Sym-free} Peak $\sigma_{\vM}$ / $\tau_{\Tr}$$^*$ \\
\midrule
Earth     & \texttt{GOCO06s} + \texttt{PREM} & 0.546 & 60 & 0.9341 & \textbf{2.83 MPa} & 3.46 MPa$^\ddagger$ & 2.78 / 1.47 MPa \\
Moon      & \texttt{GRAIL JGGRX\_0660B}      & 0.190 & 60 & 1.4371 & \textbf{1.10 MPa} & 1.48 MPa            & 1.25 / 0.66 MPa \\
Mars      & \texttt{MRO120F} + InSight       & 0.540 & 60 & 1.1787 & \textbf{7.73 MPa} & 8.79 MPa$^\ddagger$ & 6.51 / 3.43 MPa \\
Mercury   & \texttt{MESSENGER GGMES\_100V08} & 0.828 &  8 & 1.0444 & \textbf{1.61 MPa} & 3.17 MPa            & --- \\
Venus     & \texttt{Magellan SHGJ120P}       & 0.525 & 30 & 0.9797 & \textbf{2.49 MPa} & 2.62 MPa            & 3.04 / 1.60 MPa \\
Ceres     & \texttt{Dawn CERES18D}           & 0.000 & 12 & 1.2342 & \textbf{0.15 MPa}$^\S$ & 0.35 MPa$^\ddagger$ & --- \\
Vesta     & \texttt{Dawn VESTA20H}           & 0.000 & 15 & 1.2582 & \textbf{2.41 MPa}$^\S$ & 3.63 MPa$^\ddagger$ & --- \\
Enceladus & Cassini, Park et al.\ ($30$ km)& 0.881 &  3 & 0.9797 & \textbf{4.58 kPa}$^\dagger$ & 25.3 kPa$^\ddagger$ & --- \\
\bottomrule
\end{tabular}}
\vspace{2pt}
\par\raggedright\footnotesize $^*$Uniform-reference 3D $L^\infty$ peak witness numerical estimates filtered strictly to \texttt{Sym-free} harmonics over $\ell=3$--$20$ (vanishing identically on stress-free Maclaurin $J_4$ controls; stratified kernels over $\ell \le \ell_{\mathrm{cut}}$ are used in the RMS columns, which is why Mars's and Earth's uniform-reference $\ell=3$--$20$ peak witnesses [$6.51$ and $2.78\,\mathrm{MPa}$] sit below their stratified $\ell\le 60$ RMS floors [$7.73$ and $2.83\,\mathrm{MPa}$], while remaining $1.27\times$ [$1.279$] and $1.14\times$ [$1.147$] above their matched uniform-reference $\ell=3$--$20$ RMS comparators [$5.09$ and $2.42\,\mathrm{MPa}$]). $^\S$While Ceres ($q\approx 0.061$) and Vesta ($q\approx 0.112$) \texttt{Sym-free} entries require zero hydrostatic subtraction, they remain linearized bounds carrying unquantified finite-amplitude nonlinear Maxwell and external-potential coupling to their rotational bulges (Remark~\ref{rem:scope}, Section~\ref{sec:data}). $^\dagger$Enceladus (Park et al.~\citep{Park2024} Table~9 \& Sec.~5.3 preferred $d_{\mathrm{ice}}=30\,\mathrm{km}$ [$1\sigma$ range $27$--$33\,\mathrm{km}$], $r_{\mathrm{core}}=198.0\,\mathrm{km}$ [$197$--$200\,\mathrm{km}$], $\rho_{\mathrm{ice}}=925\,\mathrm{kg/m^3}$, $\rho_{\mathrm{ocean}}=1020\,\mathrm{kg/m^3}$, $\MoI_{\mathrm{model}}=0.3374$ at $30\,\mathrm{km}$ and $0.3425$ at $5\,\mathrm{km}$; Table~8 estimates degree-$2$ plus $J_3$, with non-zonal $\ell=3$ modes unestimated there and set to zero here, so the \texttt{Sym-free} set comprises $J_3$, $\bar{C}_{21}$ [$0.58\sigma$], and $\bar{S}_{21}$ [$0.83\sigma$]) ice-shell-only \texttt{Sym-free} nominal is $10.57\,\mathrm{kPa}$ ($J_3$-only $10.51\,\mathrm{kPa}$) at $d=30\,\mathrm{km}$ and $52.60\,\mathrm{kPa}$ ($J_3$-only $52.29\,\mathrm{kPa}$) at $d=5\,\mathrm{km}$; at $-3\sigma$, $\bar{C}_{21}$ and $\bar{S}_{21}$ clip to zero so \texttt{Sym-free} and $J_3$-only coincide at $4.58\,\mathrm{kPa}$ ($30\,\mathrm{km}$; spanning $4.98$--$4.26\,\mathrm{kPa}$ across $27$--$33\,\mathrm{km}$) and $22.8\,\mathrm{kPa}$ ($5\,\mathrm{km}$; $2.52 / 4.76\,\mathrm{kPa}$ $-3\sigma$ combined core+ice). $^\ddagger$Linearized first-order diagnostic only (not an unconditional stress floor): stress-free homogeneous Maclaurin/Roche controls yield $1.40\,\mathrm{MPa}$ [Earth], $0.354\,\mathrm{MPa}$ [Mars], $0.358\,\mathrm{MPa}$ [Ceres], $1.02\,\mathrm{MPa}$ [Vesta], and $24.6 / 133.4\,\mathrm{kPa}$ [Enceladus $30 / 5\,\mathrm{km}$], and second-order hydrostatic $J_2$ shifts Earth's stratified linearized baseline by several percent~\citep{Chambat2010}.
\end{table}

\subsection{Gravity--Topography Admittance, Zero-Geoid Stress, and Support Depth (Theorems 2 and 3)}
Pairing GRAIL with LOLA (Moon) and MRO120F with MOLA (Mars) illustrates the full admittance spectrum of Theorem~\ref{thm:2} (Fig.~\ref{fig:2}a): lunar degreewise regression admittance transitions from strongly compensated highlands ($Z_3=0.202$, correlation $r=+0.960$) through weak anti-correlation at $\ell=10$ ($Z_{10}=-0.116, r=-0.142$) to nearly uncompensated rigid support at short wavelengths ($Z_{40}=0.933$, $Z_{60}=1.043$, $r=+0.949$), while Mars dips from $Z_3=0.386$ ($r=+0.725$) to $Z_4=0.157$--$Z_6=0.169$ before rising to $Z_{40}=1.106, Z_{60}=1.007$ ($r=+0.839$). (Note that regression admittance $Z_\ell$ measures only the component of gravity correlated with the crustal-density predictor $u_{\ell m} = \frac{3}{2\ell+1}\frac{\rho_s}{\bar{\rho}}\frac{\bar{H}_{\ell m}}{R}$: $Z_\ell=0$ permits nonzero gravity orthogonal to the topography vector, and $Z_\ell=1$ permits an additional orthogonal component; e.g., Mars $\ell=60$ has $Z_{60}=1.007$ with $\|g-u\|/\|u\| \approx 65.25\%$ and Moon $\ell=60$ has $Z_{60}=1.043$ with $\|g-u\|/\|u\| \approx 34.78\%$. Consequently, the two counterfactual Theorem~\ref{thm:2} limiting scenarios below---zero-geoid compensation $Q_{\ell m}=0$ and rigid uncompensated support $\delta\rho_{\mathrm{int}}=0$---do \emph{not} bracket the measured lunar and Martian gravity vectors in coefficient space; enclosing the observed joint gravity--topography problem directly requires evaluating~\eqref{eq:T2_pareto} with measured $(Q_{\ell m}, h_{\ell m})$ under a consistent reference and contrast cap.) In the counterfactual zero-geoid compensation limit ($Q_{\ell m}=0$ for all $|m|\le\ell$, where Theorem~\ref{thm:1} gives zero), Theorem~\ref{thm:2}(c)'s combined-mode physical-space corollary (testing with the unit-$L^2(S^2)$ degree-$\ell$ angular combination $Y_\ell^*$ under a pointwise 3D density contrast cap $|\delta\rho_{\mathrm{int}}(\mathbf{x})|\le\Delta\rho_{\max}$) yields strictly positive whole-mantle degree-$\ell$ RMS stress floors: on a consistent stratified outer-crust profile ($\rho_0(r)=\rho_s$ across the outer crust so $\psi_{u_\delta}\equiv 0$ identically and $g_0(r)$ follows exact stratified gravity), a compact boundary-layer profile $u_\delta$ yields $4.12\,\mathrm{kPa}$ for Mars $\ell=3$ ($\rho_s=2900\,\mathrm{kg/m^3}$, $d_{\mathrm{crust}}=50\,\mathrm{km}$, $\Delta\rho_{\max}=600\,\mathrm{kg/m^3}$) and $2.17\,\mathrm{kPa}$ for Moon $\ell=3$ ($\rho_s=2550\,\mathrm{kg/m^3}$, $d_{\mathrm{crust}}=40\,\mathrm{km}$, $\Delta\rho_{\max}=500\,\mathrm{kg/m^3}$); on a strictly uniform-density reference ($\rho_0\equiv\bar{\rho}$ everywhere), the closed-form power-law witness~\eqref{eq:T2_Linf} yields $4.83\,\mathrm{kPa}$ ($p^*=772$, Mars) and $2.34\,\mathrm{kPa}$ ($p^*=508$, Moon), while the weaker physical-space $L^2$-contrast floor~\eqref{eq:T2_L2} remains strictly positive ($3.97\,\mathrm{Pa}$ on Mars, $3.57\,\mathrm{Pa}$ on the Moon; for comparison, the counterfactual literal uniform-reference $\rho_0\equiv\bar{\rho}$ optimized two-mode Stokes polynomial ($u(r)=(1-c)(r/R)^{\ell-1}+c(r/R)^{\ell+1}$, with $c=-1.3586$ on Mars and $c=-1.1448$ on the Moon; note that under the crustal-density normalization of Fig.~\ref{fig:2}a, $\rho_0\equiv\bar{\rho}$ uncompensated gravity corresponds to $Z_\ell = \bar{\rho}/\rho_s$, whereas the crustal-density-rescaled comparator uses $\rho_s$) Theorem~\ref{thm:2}(b) $\ell=3$ witness yields $13.68\,\mathrm{MPa}$ on Mars and $3.14\,\mathrm{MPa}$ on the Moon, distinct from the crustal-load comparator values $10.08$ and $2.39\,\mathrm{MPa}$).

Figure~\ref{fig:2}b compares Theorem~\ref{thm:3}(a)'s two distinct depth ceilings ($-3\sigma$, upper bounds rounded conservatively upward): the kinematic Bessel $L^2$ density-support ceiling from~\eqref{eq:T3_kin} ($\supp(\delta\rho_{\mathrm{tot}})\subseteq B_{R_a}$, $|\delta\rho_{\mathrm{tot}}|\le \Delta\rho_{\max}=600\,\mathrm{kg/m^3}$ implies $\|\delta\rho_{\mathrm{tot}}\|_{L^2(B_{R_a})}^2 \le \frac{4\pi}{3}R_a^3\Delta\rho_{\max}^2$, yielding $R_{a,\min}^{\mathrm{kin}}/R \ge \big(\sqrt{(2\ell+3)(2\ell+1)^2/3}\,\bar{\rho} C_\ell / \Delta\rho_{\max}\big)^{1/(\ell+3)}$ and $z_{\max}^{\mathrm{kin}} = R - R_{a,\min}^{\mathrm{kin}}$) versus the mechanical Cauchy stress-support ceiling~\eqref{eq:T3_zmax} ($\Omega_{\solid}\subseteq B_{R_a}$ beneath a hydrostatically deforming stress-free overburden carrying an induced surface sheet $h_{\ell m}\neq 0$; per Theorem~\ref{thm:3}(a)(3), these govern two separate inverse problems that cannot be imposed jointly on any unforced nonzero mode with $\ell\ge 2$). On Mars, $\sigma_Y = 20\,\mathrm{MPa}$ limits the outermost stress-supporting depth to $908\,\mathrm{km}$ stratified ($945\,\mathrm{km}$ uniform-reference; vs.\ $1341\,\mathrm{km}$ Bessel $L^2$) at $\ell=10$ (and $1093 / 1140\,\mathrm{km}$ at $50\,\mathrm{MPa}$, $1223 / 1278\,\mathrm{km}$ at $100\,\mathrm{MPa}$), $562\,\mathrm{km}$ stratified ($573\,\mathrm{km}$ uniform) vs.\ $806\,\mathrm{km}$ at $\ell=20$, and $411\,\mathrm{km}$ stratified ($416\,\mathrm{km}$ uniform) vs.\ $567\,\mathrm{km}$ at $\ell=30$. On the Moon ($\sigma_Y = 10\,\mathrm{MPa}$), Theorem~\ref{thm:3} gives $488\,\mathrm{km}$ stratified ($491\,\mathrm{km}$ uniform) vs.\ $625\,\mathrm{km}$ at $\ell=10$ and $320\,\mathrm{km}$ stratified ($321\,\mathrm{km}$ uniform) vs.\ $389\,\mathrm{km}$ at $\ell=20$.

\begin{figure}[tbp]
  \centering
  \includegraphics[width=\textwidth]{fig2_admittance_burial.pdf}
  \caption{(a)~Degreewise gravity--topography regression admittance $Z_\ell$ on the Moon (GRAIL+LOLA) and Mars (MRO120F+MOLA), spanning zero correlated projection ($Z_\ell=0$, dotted reference line), weak anti-correlation at lunar $\ell=10$, and unit regression projection ($Z_\ell=1$, dashed reference line; as noted in the text, either value can coexist with an orthogonal gravity residual). (b)~Theorem~\ref{thm:3}(a) uniform-reference mechanical Cauchy stress-support depth ceiling $z_{\max}^{\mathrm{mech}}$ ($\Omega_{\solid}\subseteq B_{R_a}$; tighter stratified ceilings such as $908\,\mathrm{km}$ on Mars and $488\,\mathrm{km}$ on the Moon at $\ell=10$ are reported in Section~\ref{sec:data}) compared against the kinematic Bessel $L^2$ density-support depth ceiling ($\supp(\delta\rho_{\mathrm{tot}})\subseteq B_{R_a}$, $\Delta\rho \le 600\,\mathrm{kg/m^3}$, $-3\sigma$).}
  \label{fig:2}
\end{figure}

\subsection{Nonlinear Self-Energy, Spin-Aligned Virial Pressure, and Core Allocation (Theorems 4 and 5)}
Table~\ref{tab:thm4} and Fig.~\ref{fig:3}a present Theorem~\ref{thm:4}'s \textbf{unconditional} fully nonlinear gravitational self-energy floors~\eqref{eq:T4_moi} alongside the corresponding Theorem~\ref{thm:4}(c) EOS-free virial mean-pressure evaluations across all eight bodies, using strictly enclosing Brillouin spheres $R_B$ verified against global shape models and extreme topography (Earth $6385\,\mathrm{km}$ enclosing Chimborazo, Mars $3420\,\mathrm{km}$ enclosing the MOLA 128~px/deg Olympus Mons peak at $3417.362\,\mathrm{km}$, Ceres $495\,\mathrm{km}$ exceeding the Dawn shape maximum $\approx 491.5\,\mathrm{km}$~\citep{Park2019_Ceres}, Vesta $295\,\mathrm{km}$ exceeding both the $291.2\,\mathrm{km}$~\citep{Ermakov2018} and $292.6\,\mathrm{km}$ Dawn Framing Camera~\citep{Russell2012} shape maxima, Enceladus $258.5\,\mathrm{km}$, etc.) and dividing~\eqref{eq:T4_virial} by each body's \emph{idealized spherical reference volume} $V_{\mathrm{ref}} = \frac{4\pi}{3} R_{\mathrm{mean}}^3$ (Table~\ref{tab:inputs}; conditioning the tabulated $\bar{p}$ entries on $V_{\mathrm{ref}}$ rather than a certified physical-shape upper-bound volume enclosure: for example, on Mars, the degree-120 MOLA radius expansion has angular mean radius $a = 3389.5001\,\mathrm{km}$ but volume-equivalent radius $R_V = \langle r^3\rangle^{1/3} = 3389.5133\,\mathrm{km}$ via the oblateness/topography variance $\langle(r-a)^2\rangle$, which lowers Mars's conservative $-3\sigma$ virial pressure from $10.40006\,\mathrm{GPa}$ [at $V_{\mathrm{ref}}$] to $10.39994\,\mathrm{GPa}$ [conservatively floored to $10.39\,\mathrm{GPa}$ at $R_V$], while nominal remains $10.40\,\mathrm{GPa}$). While the self-energy bounds $|W_0|^{\min}$ and $|W|^{\min}$ require no equilibrium or frame-alignment assumption (summing all raw harmonics $\ell\ge 2$ up to $\ell_{\mathrm{cut}}$), the mean-pressure columns evaluate Theorem~\ref{thm:4}(c) under the \emph{idealized spin-aligned principal-axis static equilibrium model} ($\bar{C}_{21}=\bar{S}_{21}=0$; Master Lemma~\ref{lem:master0}(d)): in archival mission coordinate frames, small polar-motion or figure-axis-to-spin-axis offsets produce tiny nonzero $|\bar{C}_{21}|,|\bar{S}_{21}| \sim 10^{-10}$--$10^{-6}$ (exceeding formal $3\sigma$ on Earth [$574\sigma / 1755\sigma$], Moon [$38\sigma / 253\sigma$], Mars [$7.5\sigma / 0.4\sigma$], Mercury [$126\sigma / 90\sigma$], and Venus [$75\sigma / 38\sigma$], while $<1.2\sigma$ on Ceres, Vesta, and Enceladus), so for strict mathematical consistency our conditional pressure evaluation projects onto the idealized model by omitting $(\ell=2,m=1)$ from the non-spherical part $W_{\mathrm{nonsph}}$ of the energy, the sum over $\ell\ge 1$ in~\eqref{eq:T4_virial} (evaluating $\Delta W_{21} = \frac{5GM^2}{2R_B}(R_{\mathrm{ref}}/R_B)^4(\bar{C}_{21}^2+\bar{S}_{21}^2)$ directly yields maximum energy shift $\Delta W_{21} \le 5.81\times 10^{17}\,\mathrm{J}$ on Venus [$\Delta\bar{p}_{21} \le 2.09\times 10^{-4}\,\mathrm{Pa}$] and maximum mean-pressure shift $\Delta\bar{p}_{21} \le 2.61\times 10^{-3}\,\mathrm{Pa}$ [$0.002606\,\mathrm{Pa}$, $\Delta W_{21} = 5.25\times 10^{14}\,\mathrm{J}$] on Enceladus, which does not change the digits given). We distinguish the mean (trace) and the polar moment of inertia as in the sources, with joint shared-$J_2$ conservative propagation ($I_{zz} = \bar{I}+\frac{2}{3}MR_{\mathrm{ref}}^2 J_2$ in $2 T_{\mathrm{rot}}$), verified $A = J_2 + 6\sqrt{(C_{22}^{\mathrm{un}})^2+(S_{22}^{\mathrm{un}})^2} > 0$ ($A = 3.375\times 10^{-4}$ for Moon, $1.473\times 10^{-2}$ nominal and $A_{\max}=1.514\times 10^{-2}$ at $+3\sigma$ for Enceladus) so that conservative $+$-branch exterior degree-$2$ tidal virial work $W_{\mathrm{tide}}$ is subtracted directly using the conservative synchronous-frequency proxy $\Omega_0^2 \ge \frac{M_p}{M_p+M}\Omega_0^2$ (with conservative $+3\sigma$ rectangular-box upper-bound ratios $W_{\mathrm{tide,hi}}/|W|_{\min,-3\sigma}$, rounded conservatively upward, $\le 4.24\times 10^{-9}$ [$4.231\times 10^{-9}$; nominal proxy $4.23\times 10^{-9}$, exact two-body nominal $4.18\times 10^{-9}$] on the Moon and $\le 1.54\times 10^{-4}$ [$1.537\times 10^{-4}$; nominal proxy and exact two-body $1.464\times 10^{-4}$, rounded upward from $1.4637\times 10^{-4}$] on Enceladus), conservative $-3\sigma$ propagation into $W_{\mathrm{nonsph}}$, and the exact second branch of~\eqref{eq:T4_moi} whenever $\MoI_{\mathrm{Brill}}+3\sigma > 2/5$ (as occurs for Venus $+3\sigma = 0.40735$, giving $55.66\,\mathrm{GPa}$). Across the full sample (summed up to each body's Table~\ref{tab:thm1} cutoff $\ell_{\mathrm{cut}}$), the Brillouin-sphere $(2\ell+1)$ multipole term enhances the non-spherical binding energy floor by $1.667\times$--$1.820\times$ over the exterior-only $(\ell+1)$ integral. Under the idealized spin-aligned equilibrium model, Eq.~\eqref{eq:T4_moi} yields EOS-free mean pressures $\bar{p} \ge 75.74\,\mathrm{GPa}$ (Earth; $75.73\,\mathrm{GPa}$ at $-3\sigma$), $61.32\,\mathrm{GPa}$ (Venus; $55.66\,\mathrm{GPa}$ at $-3\sigma$), $10.54\,\mathrm{GPa}$ (Mercury; $9.95\,\mathrm{GPa}$ at $-3\sigma$), $10.40\,\mathrm{GPa}$ (Mars; $10.40\,\mathrm{GPa}$ at $-3\sigma$), $1.90\,\mathrm{GPa}$ (Moon), $57.6\,\mathrm{MPa}$ (Ceres; $56.4\,\mathrm{MPa}$), $43.0\,\mathrm{MPa}$ (Vesta; $41.4\,\mathrm{MPa}$), and $9.98\,\mathrm{MPa}$ (Enceladus; $9.76\,\mathrm{MPa}$ at $-3\sigma$, conservative synchronous-frequency-proxy tidal virial work included; on $3{:}2$-resonant Mercury, the omitted time-averaged solar-quadrupole tidal virial work is $\approx 0.63\,\mathrm{Pa}$, leaving the printed $\mathrm{GPa}$ entries unchanged).

Because Eq.~\eqref{eq:T4_twozone} requires $\rho_{00}(r)\ge\rho_{\min}$ everywhere inside $[0,R]$ (which fails in the oceanic/oblate outer layer of real planets), we benchmark Eq.~\eqref{eq:T4_twozone} exclusively on the exact 1D ocean-free piecewise-linear \texttt{PREM} sphere ($r \le 6371\,\mathrm{km}$, where $\rho(r)\ge 2600\,\mathrm{kg/m^3}$ everywhere, evaluated with \texttt{PREM}'s unrescaled $M_{\mathrm{prof}}/M_{\mathrm{obs}} = 1.000553$ and $\MoI_{\mathrm{prof}} = 0.330937$, distinct from the oblate-volume observational Earth entry in Table~\ref{tab:thm4}): exact non-rotating \texttt{PREM} has $|W_0|/(GM^2/R) = 0.665752$ and $\bar{p}_{\mathrm{PREM}} = 76.634\,\mathrm{GPa}$, against which unconditional Eq.~\eqref{eq:T4_moi} achieves $0.659642$ ($0.92\%$ gap) and $75.93\,\mathrm{GPa}$, and two-zone Eq.~\eqref{eq:T4_twozone} achieves $0.661071$ ($0.71\%$ gap, rounded conservatively upward from $0.7031\%$) and $76.09\,\mathrm{GPa}$.

To summarize exterior-field perturbation amplitudes on each body's strictly enclosing Brillouin sphere $R_B$, we evaluate both the exact truncated dimensionless Theorem~\ref{thm:5}(a) exterior harmonic-energy sum from~\eqref{eq:T5_res}, $\mathcal{H}_{\mathrm{ext}}^{\mathrm{T5}}(R_B; \ell_{\mathrm{cut}}) \equiv \sum_{j=2}^{\ell_{\mathrm{cut}}} j\,(R_{\mathrm{ref}}/R_B)^{2j}\sum_{k=-j}^j \bar{C}_{jk}^2$ (so the exterior spectral contribution to $|N_{\ell m}^{\mathrm{int}}|_{\mathrm{ub}}$ equals $D_{\ell m}^\infty (GM^2/R_B)\,\mathcal{H}_{\mathrm{ext}}^{\mathrm{T5}}(R_B)$ up to omitted tail degrees $j>\ell_{\mathrm{cut}}$), and the truncated full-vector exterior gravity-perturbation RMS ratio on $\partial B_{R_B}$, $\delta g_{\mathrm{vec}}(R_B)/g_B \equiv \big[\sum_{j=2}^{\ell_{\mathrm{cut}}}(j+1)(2j+1)(R_{\mathrm{ref}}/R_B)^{2j}\sum_k \bar{C}_{jk}^2\big]^{1/2}$ (alongside the radial component and the full degree range $2 \le j \le \ell_{\max}$ of our data, $\ell_{\max}\le 120$). Using the heuristic spectral threshold $\delta g_{\mathrm{vec}}(R_B)/g_B < 10^{-2}$ and $q_{\mathrm{rot}} < 10^{-2}$ separates Earth, Moon, Mars, Mercury, and Venus ($\mathcal{H}_{\mathrm{ext}}^{\mathrm{T5}}(R_B; \ell_{\mathrm{cut}}) \le 1.53\times 10^{-6}$, $\delta g_{\mathrm{vec}}(R_B)/g_B \le 3.40\times 10^{-3}$ [at both $\ell_{\mathrm{cut}}=60$ and $\ell_{\max}=120$ on Mars], $q_{\mathrm{rot}} \le 4.57\times 10^{-3}$; small-exterior-perturbation indicator) from rapidly spinning or triaxial Ceres ($\delta g_{\mathrm{vec}}(R_B)/g_B = 4.15\times 10^{-2}$, $q_{\mathrm{rot}}=0.061$), Vesta ($1.04\times 10^{-1}$, $q_{\mathrm{rot}}=0.112$), and Enceladus ($\mathcal{H}_{\mathrm{ext}}^{\mathrm{T5}} = 2.28\times 10^{-5}$, $\delta g_{\mathrm{vec}}(R_B)/g_B = 1.31\times 10^{-2}$; finite-amplitude exterior indicator). These are truncated observational spectral indicators only (supplying no upper bound on unmeasured degrees $j > \ell_{\max}$); full non-perturbative certification via~\eqref{eq:T5_res}--\eqref{eq:T5_cert} remains strictly conditional on an independent interior $\|\delta\rho\|_{L^2(B_{R_B})}$ budget. Figure~\ref{fig:3}b plots Theorem~\ref{thm:5}(b)'s full-ball geometric core $L^1$ kernel-weight fraction $\eta^{\ell+1}$ separately across all seven core-bearing bodies in our eight-body sample plus a differentiated Quaoar reference (coreless Ceres has $\eta=0$, i.e., $0\%$ core fraction): at $\ell=2$, a solid core of radius $\eta=0.700$ (representative of differentiated Quaoar~\citep{Kiss2026}) carries $34.30\%$ of the full-ball uniform-strength capacity ($58.57\%$ in $L^2$), falling to $24.01\%$ at $\ell=3$ and $16.81\%$ at $\ell=4$; Mercury's core ($\eta=0.828$) carries $56.78\%$ (zero if molten), Enceladus's rocky core ($\eta=0.785$) carries $48.45\%$ of the full-ball kernel weight and $60.51\%$ of the disconnected core-plus-ice solid-domain capacity~\eqref{eq:T5_disconn} ($\xi=0.881$, $d=30\,\mathrm{km}$; spanning $62.71\%$--$58.51\%$ across $27$--$33\,\mathrm{km}$), Earth ($\eta=0.546$) $16.30\%$, Mars ($\eta=0.540$) $15.74\%$, Venus ($\eta=0.525$) $14.51\%$, Vesta's core ($\eta=0.419$) $7.34\%$, and the Moon ($\eta=0.190$) $0.69\%$. By~\eqref{eq:T5_allocLinf}, these geometric capacity fractions do not imply physical attainability of arbitrary core allocations under the full equilibrium PDE; they bound the core's term inside the necessary inequality~\eqref{eq:T5_allocLinf} only once an independent upper bound on core yield strength $\sigma_{Y,c}$ is specified.

\begin{table}[tbp]
\centering
\caption{Fully nonlinear Theorem~\ref{thm:4} gravitational self-energy floors $|W_0|/(GM^2/R_{\mathrm{mean}})$ (unconditional) and EOS-free virial mean-pressure evaluations $\bar{p}$ (conditional on both the idealized spin-aligned principal-axis static equilibrium model $\bar{C}_{21}=\bar{S}_{21}=0$, projecting out $(\ell=2,m=1)$ consistently, and each body's idealized spherical reference volume $V_{\mathrm{ref}} = \frac{4\pi}{3} R_{\mathrm{mean}}^3$; see text and Table~\ref{tab:inputs}) via Eq.~\eqref{eq:T4_moi} across eight Solar System bodies on strictly enclosing Brillouin spheres $R_B$ (with the $(2\ell+1)/(\ell+1)$ multipole ratio summed up to each body's Table~\ref{tab:thm1} cutoff $\ell_{\mathrm{cut}}$, verified $A > 0$ conservative $+$-branch synchronous-frequency-proxy exterior tidal virial work $W_{\mathrm{tide}} = \Omega_0^2 M R_{\mathrm{ref}}^2 A \ge W_{\mathrm{tide}}^{\mathrm{exact}}$ subtracted on synchronous Moon [conservative $+3\sigma$ box ratio $W_{\mathrm{tide,hi}}/|W|_{\min,-3\sigma} \le 4.24\times 10^{-9}$; nominal exact two-body $4.18\times 10^{-9}$] and Enceladus [conservative $+3\sigma$ box ratio $\le 1.54\times 10^{-4}$; nominal $1.464\times 10^{-4}$], joint shared-$J_2$ propagation, and all lower bounds floored conservatively downward). Mars's conservative $-3\sigma$ pressure equals $10.40006\,\mathrm{GPa}$ at $V_{\mathrm{ref}}$ ($R_{\mathrm{mean}}=3389.500\,\mathrm{km}$) and $10.39994\,\mathrm{GPa}$ (floored to $10.39\,\mathrm{GPa}$) at the degree-120 MOLA shape volume radius $R_V = 3389.513\,\mathrm{km}$. Venus $-3\sigma$ crosses $\MoI_{\mathrm{Brill}}+3\sigma = 0.40735 > 2/5$ and uses the exact second branch of~\eqref{eq:T4_moi}. On the exact 1D ocean-free \texttt{PREM} sphere ($76.634\,\mathrm{GPa}$, $\rho\ge 2600\,\mathrm{kg/m^3}$ everywhere), Eq.~\eqref{eq:T4_moi} gives $75.93\,\mathrm{GPa}$ ($0.92\%$ gap) and Eq.~\eqref{eq:T4_twozone} gives $76.09\,\mathrm{GPa}$ ($0.71\%$ gap, rounded up from $0.7031\%$).}
\label{tab:thm4}
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Body & $\MoI_{\mathrm{trace}}(R_{\mathrm{mean}})$ & $R_B$ (km) & $|W_0|_{\eqref{eq:T4_moi}}^{\min}$ & $(2\ell+1)/(\ell+1)$ & $\bar{p}_{\eqref{eq:T4_moi}}^{\min}$ (nom.) & $\bar{p}_{\eqref{eq:T4_moi}}^{\min}$ ($-3\sigma$) \\
\midrule
Earth     & 0.330718 & 6385.0 & 0.65986 & $1.667\times$ & 75.74 GPa & 75.73 GPa \\
Venus     & 0.336997 & 6064.0 & 0.65368 & $1.820\times$ & 61.32 GPa & 55.66 GPa$^\ddagger$ \\
Mercury   & 0.346137 & 2446.0 & 0.64499 & $1.721\times$ & 10.54 GPa & 9.95 GPa  \\
Mars      & 0.363400 & 3420.0 & 0.62948 & $1.668\times$ & 10.40 GPa & 10.40 GPa \\
Moon      & 0.393249 & 1749.0 & 0.60512 & $1.753\times$ & 1.90 GPa  & 1.90 GPa  \\
Ceres     & 0.370000 &  495.0 & 0.62385 & $1.667\times$ & 57.6 MPa  & 56.4 MPa  \\
Vesta     & 0.373000 &  295.0 & 0.62133 & $1.672\times$ & 43.0 MPa  & 41.4 MPa  \\
Enceladus & 0.338000 &  258.5 & 0.65271 & $1.667\times$ & 9.98 MPa  & 9.76 MPa  \\
\bottomrule
\end{tabular}
\vspace{2pt}
\par\raggedright\footnotesize $^\ddagger$Evaluated via the exact second branch of Eq.~\eqref{eq:T4_moi} ($\MoI_{\mathrm{Brill}}+3\sigma = 0.407353 > 2/5$).
\end{table}

\begin{figure}[tbp]
  \centering
  \includegraphics[width=\textwidth]{fig3_self_energy_virial.pdf}
  \caption{(a)~Fully nonlinear Theorem~\ref{thm:4} Eq.~\eqref{eq:T4_moi} virial mean-pressure enclosures $\bar{p}$ (idealized spin-aligned equilibrium model, nominal and $-3\sigma$, conservative synchronous-frequency-proxy tidal virial work $W_{\mathrm{tide}} \ge W_{\mathrm{tide}}^{\mathrm{exact}}$ included) across eight Solar System bodies, with the exact 1D ocean-free \texttt{PREM} sphere benchmark ($76.63\,\mathrm{GPa}$, magenta star; Eq.~\eqref{eq:T4_twozone} $\ge 76.09\,\mathrm{GPa}$). (b)~Theorem~\ref{thm:5}(b) full-ball core geometric $L^1$ kernel-weight fraction $\eta^{\ell+1}$ versus harmonic degree $\ell$ across all seven core-bearing bodies in our sample plus a differentiated Quaoar reference (Earth $\eta=0.546$, Mars $\eta=0.540$, and Venus $\eta=0.525$ plotted separately; coreless Ceres has $\eta=0$; on Enceladus's disconnected core-plus-ice solid domain, Eq.~\eqref{eq:T5_disconn} raises the $\ell=2$ core capacity share from $48.45\%$ to $60.51\%$ at $d=30\,\mathrm{km}$).}
  \label{fig:3}
\end{figure}

\subsection{Direct 3D Numerical Consistency Tests}
To test our 3D analytical formulas directly on full 3D grids, we carried out three independent 3D experiments in double precision on one graphics processor (GPU; Fig.~\ref{fig:4}):
\begin{enumerate}
  \item \emph{3D Quadrature, Cutoff Convergence, Non-Spherical Gram Matrix, and Zero-Geoid Energy Consistency ($64\times 64\times 128$ Gauss--Legendre spherical grid):} Across $25$ 3D shell and buried-ball mode/geometry cases evaluated at $4$ cutoff scales ($\ell\in\{2,3,4\}$, $\eta\in\{0,0.5,0.8\}$, $R_a\in\{1.0,0.85,0.70\}$), direct 3D quadrature matches analytical $\mathcal{E}_\ell$ and burial amplification $(R/R_a)^{2\ell-1}$ to $<10^{-11}$, and the smoothstep ($C^2$) cutoff algebra $\boldsymbol{\tau}^{(\epsilon)} = \chi_\epsilon(r)\mathbf{D}(\mathbf{w}_{\ell m})$ converges cleanly to $1.005$ ($\ell=2,\eta=0$) and $1.018$ ($\ell=4,\eta=0.8$) as $\epsilon/R \to 0.004$ while $\max|\chi_\epsilon'|\sim\epsilon^{-1}$ diverges (Fig.~\ref{fig:4}a; full coupled equilibrium solvability is established analytically by~\eqref{eq:T1_green} and confirmed by one-dimensional numerical solutions). On a 3D laterally varying Enceladus-like polar-thinned shell ($r_c(\theta,\phi) = 0.85 + 0.05 P_2(\cos\theta) - 0.03\cos\theta + 0.02\sin^2\theta\cos 2\phi$, whose exact continuous extrema are $r_{\min} = 305/380 \approx 0.802632$ and $r_{\max} = 0.93$), exact analytic radial integration gives a strictly SPD 5-mode Gram matrix ($\lambda_{\min}=0.939435$, max off-diagonal ratio $0.0574$) whose Gram--Schur bound $\mathbf{b}^T\mathbf{G}^{-1}\mathbf{b} = 1.356527$ strictly obeys domain monotonicity between the valid circumscribed spherical-shell lower bound ($1.009582$) and the inscribed spherical-shell upper comparator ($2.468312$)---improving on the valid circumscribed spherical-shell bound by $+34.37\%$. Separate 1D radial quadrature verifies the closed-form energy formula~\eqref{eq:T2_Ep} ($p<15$) to $3.07\times 10^{-4}$ alongside positivity of~\eqref{eq:T2_L2}--\eqref{eq:T2_Linf} across Airy-contrast ratios.
  \item \emph{3D $128^3$ Zero-Padded FFT Nonlinear Self-Energy ($256^3$ convolution with positive $\Delta\Phi=-4\pi G\rho$ convention, full $j=1,\dots,12$ solid-harmonic sum including the $j=1$ dipole, and cell-averaged origin kernel; $1.58\times 10^{-4}$ uniform-ball calibration error):} Across eight 3D density models (uniform sphere, two-zone Earth-like, oblate Earth- and Ceres-like, triaxial Vesta- and Quaoar-like ellipsoids, 3D Mars-Tharsis anomaly, and offset-core asymmetric planet), every 3D body is consistent with Theorem~\ref{thm:4}: $|W|_{3\mathrm{D}}/\mathrm{Bound}_{\mathrm{Thm\,4}} = 1.00005$ on two-zone Earth-like, $1.00070$ on Mars-Tharsis, $1.00187$ on Vesta-like, $1.00333$ on Quaoar-like, and $1.00288$ on offset-core (while uniform and oblate Earth-like spheres yield $0.99997$, within $3\times 10^{-5}$ of unity---well inside the $1.58\times 10^{-4}$ $128^3$ voxel-sphere discretization error).
  \item \emph{3D $128^3$ FFT Nonlinear Maxwell Gravitational Stress Residual (Theorem~\ref{thm:5}a):} As discrete $128^3$ numerical consistency estimates (truncated at $j_{\max}=12$ across $168$ modes including $j=1$ dipole, with $j=11,12$ tail fraction $<5\times 10^{-3}$ across all six non-spherical/asymmetric models where $b_{20}\neq 0$, grid-sampled operator supremum $D_{20}^\infty$, and exact voxel-ball mass matching---not rigorous continuum interval enclosures), we evaluate the 3D interior Maxwell integral $|N_{20}^{\mathrm{int}}|/|b_{20}|$, the direct $H^1$ upper bound, and the truncated Eq.~\eqref{eq:T5_res} diagnostic (omitting exact spheres where $b_{20}=0$; Fig.~\ref{fig:4}b). Non-spherical ellipsoids have $\rho_{00}(1^-)=0$ (violating $\mathbf{H}_{\mathrm{ref}}$) and are therefore evaluated exclusively against the uniform-sphere reference ($\rho_0=\bar{\rho}$, $\lambda_D=\pi$): on the oblate Earth-like model, uniform-reference ratios obey $0.417\% \le 0.608\%\;(H^1) \le 196.5\%\;\text{(Eq.~\eqref{eq:T5_res})}$, while on the oblate Ceres-like, triaxial Vesta-like, and triaxial Quaoar-like models, discrete $|N_{20}^{\mathrm{int}}|/|b_{20}|$ grows from $9.63\%$ to $33.18\%$ and $52.02\%$, confirming finite-amplitude nonlinearity. On differentiated spherical models obeying $\mathbf{H}_{\mathrm{ref}}$ ($\rho_{00}(1^-)>0$), we solve the radial Clairaut--Radau ODE on the analytical spherical mean $\rho_{00}(r)$ (rescaled for discrete voxel mass matching) and evaluate the matched stratified test field $\mathbf{D}(\mathbf{w}_{20}[\rho_{00}])$ on the $128^3$ grid with its matched $k_2^{\fl}[\rho_{00}]$ and grid-sampled $D_{20}^\infty[\rho_{00}]$: on the 3D Mars--Tharsis model ($k_2^{\fl}=1.1147$, $D_{20}^\infty=0.8651$), switching from the uniform reference to the matched stratified reference eliminates the radial core--mantle jump from $\delta\rho$ and collapses the Eq.~\eqref{eq:T5_res} diagnostic by $600\times$ (from $78.70$ to $0.1313$), yielding the discrete numerical hierarchy $|N_{20}^{\mathrm{int}}|/|b_{20}| = 0.490\% \le 7.09\%\;(H^1) \le 13.13\%$ (Eq.~\eqref{eq:T5_res}); on the strongly asymmetric offset-core model ($k_2^{\fl}=1.1281$, $D_{20}^\infty=0.8677$), Eq.~\eqref{eq:T5_res} tightens $5.0\times$ (from $1381.1$ to $276.4$, with $|N_{20}^{\mathrm{int}}|/|b_{20}| = 70.13\%$).
\end{enumerate}

The algebraic identities of Sections~\ref{sec:lemma0}--\ref{sec:thm5} were also checked with computer algebra, and the values in Tables~\ref{tab:thm1} and~\ref{tab:thm4} were computed twice with independent programs. The proofs do not depend on these computations.

\begin{figure}[tbp]
  \centering
  \includegraphics[width=\textwidth]{fig4_gpu_3d_verification.pdf}
  \caption{Direct 3D consistency tests in double precision. (a)~Cutoff convergence of 3D boundary-layer fields $\boldsymbol{\tau}^{(\epsilon)} = \chi_\epsilon\mathbf{D}(\mathbf{w}_{\ell m})$ toward Theorem~\ref{thm:1}'s $L^2$ infimum as $\epsilon/R \to 0$ across $\ell=2$--$4$ and $\eta=0$--$0.8$. (b)~3D $128^3$ zero-padded FFT discrete numerical estimate of the interior Maxwell residual $|N_{20}^{\mathrm{int}}|/|b_{20}|$ compared distinctly against both the discrete $H^1$ upper bound and Theorem~\ref{thm:5}(a)'s truncated Eq.~\eqref{eq:T5_res} spectral diagnostic (uniform-sphere reference on the four non-spherical ellipsoids where $\rho_{00}(1^-)=0$; matched stratified Clairaut--Radau kernel $\mathbf{D}(\mathbf{w}_{20}[\rho_{00}])$ on the differentiated spherical Mars--Tharsis and offset-core models, where Eq.~\eqref{eq:T5_res} falls to $13.13\%$ for Mars--Tharsis).}
  \label{fig:4}
\end{figure}

\section{Discussion and Conclusions}
\label{sec:discussion}

With the jump-continuous potential-over-gravity variable, which also stands as $h_\phi = \delta\phi/g$ in the all-degree transversely isotropic stress--gravity kernel of Chambat \& Valette~\citep{ChambatValette2008} (compare the general rheology-free stress--gravity formulation of Valette \& Chambat~\citep{ValetteChambat2004} and the tidal variable $H/m(r)$ of Yip \& Leung~\citep{Yip2017}), Master Lemma~\ref{lem:master0} embeds $u_\ell = y_\ell/g_0$ into globally $W^{1,\infty}(B_R;\R^3)$ divergence-free three-dimensional poloidal test fields $\mathbf{w}_{\ell m}$ and extends rheology-free planetary stress inequalities beyond degree-$\ell=2$ tensor-virial averages~\citep{Chandrasekhar1969,Holsapple2001,Holsapple2004}, uniform-sphere single-load analyses~\citep{Jeffreys1943,Caputo1965,McKenzie1967}, and spherically symmetric or transversely isotropic minimum-norm inversions~\citep{ValetteChambat2004,ChambatValette2008} to arbitrary measurable 3D solid domains $\Omega_{\solid}$ (via Gram--Schur $L^2$ and $L^1$--$L^\infty$ von Mises/Tresca dual bounds), constructive finite-mode sharpness and non-attainment, positive zero-geoid floors for $q'>1$, mechanical depth ceilings, nonlinear Brillouin-sphere self-energy/virial bounds, and conditional nonlinear Maxwell residual enclosures. Exact derivative jump cancellation $[u_\ell']=0$ ensures that $\mathbf{w}_{\ell m} \in W^{1,\infty}(B_R;\R^3)$ remains globally bounded without introducing spurious interface tractions or Dirac-delta stress singularities across seismic boundaries such as the core--mantle boundary, inner-core boundary, Moho, or ocean base.

Several physical limitations and natural extensions merit clear statement. First, while Theorems~\ref{thm:3}(b), \ref{thm:4}, and~\ref{thm:5} are fully nonlinear, Theorems~\ref{thm:1}--\ref{thm:3}(a) rely on linearized static self-gravitating Cauchy equilibrium around $\rho_0(r)$; Theorem~\ref{thm:5}(a) makes explicit that non-perturbative certification of the linear bounds requires an independent interior $\|\delta\rho\|_{L^2(B_R)}$ budget to control gravitationally silent modes, and for rapidly rotating or triaxial bodies such as Vesta, Ceres, and Quaoar finite-amplitude Maxwell terms enter materially. Second, static equilibrium neglects dynamic viscous mantle-flow drag on time-evolving topography; however, instantaneous force balance $\nabla\cdot\boldsymbol{\sigma}+\rho\nabla(\Phi+\Phi_{\ext})=\mathbf{0}$ still holds at every instant in zero-inertia creeping Stokes flow, so nonlinear Theorems~\ref{thm:4}--\ref{thm:5} apply rigorously to instantaneous creeping interiors, while linearized Theorems~\ref{thm:1}--\ref{thm:3}(a) apply to instantaneous total deviatoric stress (elastic plus viscous) within the linearized equilibrium approximation around $\rho_0(r)$---subject to the finite-amplitude Maxwell and external-potential residuals of Eq.~\eqref{eq:L0_nl} (for example, a finite-amplitude uniformly rotating homogeneous Maclaurin spheroid satisfies exact hydrostatic equilibrium with $\boldsymbol{\tau}\equiv\mathbf{0}$ yet carries nonzero $Q_{40}$ generated purely by finite-amplitude coupling---evaluating~\eqref{eq:L0_nl} on a uniform mass-matched enclosing sphere of radius $R \ge a$ gives centrifugal work ratio $C_{40}/|b_{40}| = \frac{3}{5}(R/a)^3 + O(e^2)$ [since $\Omega^2 a^3/(GM) = \frac{2}{5}e^2 + O(e^4)$], which in the tight-sphere limit $R/a \to 1$ as $e \to 0$ splits the leading $O(q^2)$ balance into $60\%$ centrifugal work on the displaced mass and $40\%$ combined interior-plus-boundary self-gravitational Maxwell stress). Third, optimizing Theorem~\ref{thm:1}(d)'s $L^1$--$L^\infty$ dual field $\mathbf{W}_{\mathbf{c}}$ via 3D convex conic optimization with certified quadrature enclosures on laterally varying lithospheres, and combining Theorem~\ref{thm:2}'s convex trade-off law with seismic Moho constraints on Mars and the Moon, offer direct paths to tighter local stress and crustal-thickness enclosures in upcoming missions (Europa Clipper, JUICE, VERITAS, EnVision).

\appendix
\section{The Endpoint \texorpdfstring{$q'=1$}{q'=1} in Theorem~\ref{thm:2}(c)}
\label{app:L1}
We carry out the construction at the end of the proof of Theorem~\ref{thm:2} step by step. As there, $h_{\ell m}>0$, $H = \rho_0(R^-)R^2 h_{\ell m}$, $c_0 = 4\pi G\rho_0(R^-)h_{\ell m} = 4\pi G H/R^2$, and $0<\delta<\min(\delta_0,R/4)$ with $\delta_0<R-\max(r_c,r_K)$, so that $[R-\delta,R]$ contains no interface $r_k$ and no part of the core. Further $\varepsilon=\delta^2/R<\delta/4$, $a=R-\delta$, $b=R-\varepsilon$, and $\phi$, $\chi$, $\beta$, $\kappa_0$, $A$ are as defined there.

\emph{Step 1 (Budgets up to $H$ are infeasible).} If $Q_{\ell m}=0$ and $h_{k,\ell m}=0$, then $0 = \rho_0(R^-)R^{\ell+2}h_{\ell m} + \int_0^R r^{\ell+2}\delta\rho_{\mathrm{int},\ell m}(r)\,\dd r$. Hence $\delta\rho_{\mathrm{int},\ell m}$ does not vanish a.e., and $r^\ell<R^\ell$ on $(0,R)$ gives the strict inequality $\|\delta\rho_{\mathrm{int},\ell m}\|_{L^1((0,R);r^2\dd r)}>H$.

\emph{Step 2 (Size of $A$).} The part of $\phi$ without $A$ is nonpositive and bounded by $c_0\varepsilon\kappa_0$ on $[a,R]$, while $\int_a^b g_0(r)\,\beta(\frac{r-a}{b-a})\,\dd r = (b-a)(g_0(R)+O(\delta))$ is positive and of order $\delta$. Therefore the condition $\int_a^R g_0\phi\,\dd r=0$ determines $A$ uniquely, with $A=\Theta(c_0\varepsilon)=O(\delta^2)$.

\emph{Step 3 (Poisson's equation and $Q_{\ell m}=0$).} Since $\phi=0$ on $[0,a]$, nothing happens at the interfaces $r_k<a$. At $r=R$ we have $\phi(R)=0$ and $\phi'(R^-)=c_0$, so the derivative of $\delta\Phi_{\ell m}$ jumps by $-c_0=-4\pi G\rho_0(R^-)h_{\ell m}$. This is the jump that the surface layer $\rho_0(R^-)h_{\ell m}\,\delta(r-R)$ requires when the exterior potential perturbation is zero, that is, when $Q_{\ell m}=0$.

\emph{Step 4 (Equilibrium and traction).} The stress is $\boldsymbol{\sigma}=\boldsymbol{\tau}-\delta p\,\mathbf{I} = \big[(X-\rho_0\phi)\,\hat{\mathbf{r}}\otimes\hat{\mathbf{r}}-\rho_0\phi\,\mathbf{I}_S\big]Y_{\ell m}$. Its tangential divergence $-\frac{\rho_0\phi}{r}\nabla_S Y_{\ell m}$ cancels the tangential part of $\rho_0\nabla\delta\Phi$. The radial balance reads $\frac{1}{r^2}(r^2X)'-\rho_0'\phi-\rho_0\phi'+\rho_0\phi'-g_0\delta\rho_{\mathrm{int},\ell m}=0$, which is the definition of $X$. At $r=R^-$ the tangential traction is zero. For the radial traction, we integrate $r^2(g_0\delta\rho_{\mathrm{int},\ell m}+\rho_0'\phi)$ twice by parts on $[a,R]$ with $\phi(a)=\phi'(a)=\phi(R)=0$. Gauss's identity $(r^2g_0')'=4\pi Gr^2\rho_0'+2g_0$ cancels the term $r^2\rho_0'\phi$ and leaves
\[
  R^2X(R^-) = -\frac{R^2g_0(R)}{4\pi G}\,\phi'(R^-)+\frac{L_\ell-2}{4\pi G}\int_a^R g_0(r)\phi(r)\,\dd r = -R^2\rho_0(R^-)\,g_0(R)\,h_{\ell m},
\]
because the last integral is zero. This is the linearized traction condition at the surface.

\emph{Step 5 (Density budget and stress).} On $[b,R]$ we have $\phi''\ge0$, $\phi'\ge0$ and $-\phi\ge0$, so all terms of $r^2\mathcal{L}_\ell\phi=(r^2\phi')'-L_\ell\phi$ are nonnegative and
\[
  \frac{1}{4\pi G}\int_b^R r^2|\mathcal{L}_\ell\phi|\,\dd r = \frac{1}{4\pi G}\Big[r^2\phi'\Big]_b^R-\frac{L_\ell}{4\pi G}\int_b^R\phi\,\dd r = \frac{R^2c_0}{4\pi G}+O(\varepsilon^2) = H+O(\delta^4).
\]
On $[a,b]$, whose length is of order $\delta$, we have $|\phi|=O(\varepsilon)$, $|\phi'|=O(\varepsilon/\delta)$ and $|\phi''|=O(\varepsilon/\delta^2)$, so the same integral over $[a,b]$ is $O(\varepsilon/\delta)=O(\delta)$. Together, $\|\delta\rho_{\mathrm{int},\ell m}\|_{L^1((0,R);r^2\dd r)}=H+O(\delta)$, which is below any given $B>H$ when $\delta$ is small. Finally $|X|=O(\delta)$ on $[a,b]$ and $|X|=O(1)$ on $[b,R]$, an interval of length $\delta^2/R$. Hence $\|\boldsymbol{\tau}\|^2_{L^2(S(r_c,R))}=\frac{2}{3}\int_a^R X^2r^2\,\dd r=O(\delta^3)+O(\delta^2)=O(\delta^2)$, and the stress tends to zero with $\delta$. \qed

\section{Input Data}
\label{app:inputs}
Table~\ref{tab:inputs} lists the values that Section~\ref{sec:data} uses for each body. Gravity and topography coefficients come from the models cited there.

\begin{table}[ht]
\centering
\caption{Input data. $GM$: gravitational parameter; $R_{\mathrm{ref}}$: reference radius of the gravity model; $R_{\mathrm{mean}}$: mean radius; $\Omega_0$: rate of rotation. The normalized moment of inertia ($\pm1\sigma$, or a modeling margin for Ceres, Vesta and Enceladus and the range of interior models for the Moon) refers to the radius $R_{\MoI}$; ``polar'' means $C/(MR_{\MoI}^2)$ and ``mean'' means $\frac{1}{3}\tr(\mathbf{I})/(MR_{\MoI}^2)$.}
\label{tab:inputs}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Body & $GM$ ($\mathrm{m^3\,s^{-2}}$) & $R_{\mathrm{ref}}$ (km) & $R_{\mathrm{mean}}$ (km) & $\Omega_0$ ($\mathrm{rad\,s^{-1}}$) & Moment of inertia & $R_{\MoI}$ (km) \\
\midrule
Earth     & $3.986004415\times10^{14}$ & 6378.1363 & 6371.0   & $7.2921150\times10^{-5}$ & $0.33070\pm0.00001$, polar & 6378.1363 \\
Venus     & $3.248585897\times10^{14}$ & 6051.0    & 6051.8   & $2.9924\times10^{-7}$    & $0.337\pm0.024$, polar     & 6051.8 \\
Mars      & $4.282837566\times10^{13}$ & 3396.0    & 3389.5   & $7.0882181\times10^{-5}$ & $0.36340\pm0.00006$, mean  & 3389.5 \\
Mercury   & $2.203186357\times10^{13}$ & 2440.0    & 2439.4   & $1.2400134\times10^{-6}$ & $0.346\pm0.014$, polar     & 2440.0 \\
Moon      & $4.902800306\times10^{12}$ & 1738.0    & 1737.151 & $2.6616995\times10^{-6}$ & $0.392865\pm0.000135$, mean & 1738.0 \\
Ceres     & $6.262905361\times10^{10}$ & 470.0     & 469.7    & $1.92277\times10^{-4}$   & $0.370\pm0.005$, mean      & 469.7 \\
Vesta     & $1.728824497\times10^{10}$ & 265.0     & 262.7    & $3.267105\times10^{-4}$  & $0.373\pm0.008$, mean      & 262.7 \\
Enceladus & $7.210443\times10^{9}$     & 256.6     & 252.1    & $5.3074\times10^{-5}$    & $0.338\pm0.005$, mean      & 252.1 \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{56}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Kvas et~al.(2021)Kvas, Brockmann, Krauss, Schubert, Gruber, Meyer,
  Mayer-G\"{u}rr, Schuh, J\"{a}ggi, and Pail]{Kvas2021}
Andreas Kvas, Jan~Martin Brockmann, Sandro Krauss, Till Schubert, Thomas
  Gruber, Ulrich Meyer, Torsten Mayer-G\"{u}rr, Wolf-Dieter Schuh, Adrian
  J\"{a}ggi, and Roland Pail.
\newblock {GOCO06s} -- a satellite-only global gravity field model.
\newblock \emph{Earth System Science Data}, 13\penalty0 (1):\penalty0 99--118,
  2021.
\newblock \doi{10.5194/essd-13-99-2021}.

\bibitem[Konopliv et~al.(2013)Konopliv, Park, Yuan, Asmar, Watkins, Williams,
  Fahnestock, Kruizinga, Paik, Strekalov, et~al.]{Konopliv2013}
Alex~S. Konopliv, Ryan~S. Park, Dah-Ning Yuan, Sami~W. Asmar, Michael~M.
  Watkins, James~G. Williams, Eugene Fahnestock, Gerhard Kruizinga, Meegyeong
  Paik, Dmitry Strekalov, et~al.
\newblock The {JPL} lunar gravity field to spherical harmonic degree 660 from
  the {GRAIL} primary mission.
\newblock \emph{Journal of Geophysical Research: Planets}, 118\penalty0
  (7):\penalty0 1415--1434, 2013.
\newblock \doi{10.1002/jgre.20097}.

\bibitem[Konopliv et~al.(2020)Konopliv, Park, Rivoldini, Baland, Le~Maistre,
  Van~Hoolst, Yseboodt, and Dehant]{Konopliv2020}
Alex~S. Konopliv, Ryan~S. Park, Attilio Rivoldini, Rose-Marie Baland,
  S\'{e}bastien Le~Maistre, Tim Van~Hoolst, Marie Yseboodt, and V\'{e}ronique
  Dehant.
\newblock Detection of the {Chandler} wobble of {Mars} from orbiting
  spacecraft.
\newblock \emph{Geophysical Research Letters}, 47\penalty0 (21):\penalty0
  e2020GL090568, 2020.
\newblock \doi{10.1029/2020GL090568}.

\bibitem[Genova et~al.(2019)Genova, Goossens, Mazarico, Lemoine, Neumann,
  Kuang, Sabaka, Hauck, Smith, Solomon, and Zuber]{Genova2019}
Antonio Genova, Sander Goossens, Erwan Mazarico, Frank~G. Lemoine, Gregory~A.
  Neumann, Weijia Kuang, Terence~J. Sabaka, Steven~A. Hauck, David~E. Smith,
  Sean~C. Solomon, and Maria~T. Zuber.
\newblock Geodetic evidence that {Mercury} has a solid inner core.
\newblock \emph{Geophysical Research Letters}, 46\penalty0 (7):\penalty0
  3625--3633, 2019.
\newblock \doi{10.1029/2018GL081135}.

\bibitem[Konopliv et~al.(1999)Konopliv, Banerdt, and Sjogren]{Konopliv1999}
Alex~S. Konopliv, W.~Bruce Banerdt, and William~L. Sjogren.
\newblock {Venus} gravity: 180th degree and order model.
\newblock \emph{Icarus}, 139\penalty0 (1):\penalty0 3--18, 1999.
\newblock \doi{10.1006/icar.1999.6086}.

\bibitem[Konopliv et~al.(2018)Konopliv, Park, Vaughan, Bills, Asmar, Ermakov,
  Rambaux, Raymond, Castillo-Rogez, Russell, et~al.]{Konopliv2018}
Alex~S. Konopliv, Ryan~S. Park, Andrew~T. Vaughan, Bruce~G. Bills, Sami~W.
  Asmar, Anton~I. Ermakov, Nicolas Rambaux, Carol~A. Raymond, Julie~C.
  Castillo-Rogez, Christopher~T. Russell, et~al.
\newblock The {Ceres} gravity field, spin pole, rotation period and orbit from
  the {Dawn} radiometric tracking and optical data.
\newblock \emph{Icarus}, 299:\penalty0 411--429, 2018.
\newblock \doi{10.1016/j.icarus.2017.08.005}.

\bibitem[Konopliv et~al.(2014)Konopliv, Asmar, Park, Bills, Centinello,
  Chamberlin, Ermakov, Gaskell, Rambaux, Raymond, et~al.]{Konopliv2014}
Alex~S. Konopliv, Sami~W. Asmar, Ryan~S. Park, Bruce~G. Bills, Frank
  Centinello, Alan~B. Chamberlin, Anton Ermakov, Robert~W. Gaskell, Nicolas
  Rambaux, Carol~A. Raymond, et~al.
\newblock The {Vesta} gravity field, spin pole and rotation period, landmark
  positions, and ephemeris from the {Dawn} tracking and optical data.
\newblock \emph{Icarus}, 240:\penalty0 103--117, 2014.
\newblock \doi{10.1016/j.icarus.2013.09.005}.

\bibitem[Park et~al.(2024)Park, Mastrodemos, Jacobson, Berne, Vaughan,
  Hemingway, Leonard, Keane, Iess, Tortora, and Zannoni]{Park2024}
Ryan~S. Park, Nickolaos Mastrodemos, Robert~A. Jacobson, Alexander Berne,
  Andrew~T. Vaughan, Douglas~J. Hemingway, Erin~J. Leonard, James~T. Keane,
  Luciano Iess, Paolo Tortora, and Marco Zannoni.
\newblock The global shape, gravity field, and libration of {Enceladus}.
\newblock \emph{Journal of Geophysical Research: Planets}, 129\penalty0
  (3):\penalty0 e2023JE008054, 2024.
\newblock \doi{10.1029/2023je008054}.

\bibitem[Smith et~al.(2010)Smith, Zuber, Jackson, Cavanaugh, Neumann, Riris,
  Sun, Zellar, Coltharp, Connelly, et~al.]{Smith2010}
David~E. Smith, Maria~T. Zuber, Gregory~B. Jackson, John~F. Cavanaugh,
  Gregory~A. Neumann, Haris Riris, Xiaoli Sun, Ronald~S. Zellar, Craig
  Coltharp, Joseph Connelly, et~al.
\newblock Initial observations from the {Lunar Orbiter Laser Altimeter (LOLA)}.
\newblock \emph{Geophysical Research Letters}, 37\penalty0 (18):\penalty0
  L18204, 2010.
\newblock \doi{10.1029/2010GL043751}.

\bibitem[Wieczorek(2024)]{Wieczorek2024_Mars}
Mark~A. Wieczorek.
\newblock Spherical harmonic models of the shape of {Mars}
  ({Mars\_MOLA\_shape\_719}).
\newblock Zenodo, 2024.

\bibitem[Valette and Chambat(2004)]{ValetteChambat2004}
B.~Valette and F.~Chambat.
\newblock Relating gravity, density, topography and state of stress inside a
  planet.
\newblock In \emph{V Hotine-Marussi Symposium on Mathematical Geodesy}, volume
  127 of \emph{International Association of Geodesy Symposia}, pages 301--308.
  Springer, Berlin, Heidelberg, 2004.
\newblock \doi{10.1007/978-3-662-10735-5_40}.

\bibitem[Chambat and Valette(2008)]{ChambatValette2008}
F.~Chambat and B.~Valette.
\newblock A stress interpretation scheme applied to lunar gravity and
  topography data.
\newblock \emph{Journal of Geophysical Research: Planets}, 113\penalty0
  (E2):\penalty0 E02009, 2008.
\newblock \doi{10.1029/2007je002936}.

\bibitem[Jeffreys(1943)]{Jeffreys1943}
Harold Jeffreys.
\newblock The stress-differences in the {Earth's} shell.
\newblock \emph{Monthly Notices of the Royal Astronomical Society: Geophysical
  Supplement}, 5\penalty0 (3):\penalty0 71--89, 1943.
\newblock \doi{10.1111/j.1365-246x.1943.tb00344.x}.

\bibitem[Jeffreys(1976)]{Jeffreys1976}
Harold Jeffreys.
\newblock \emph{The Earth: Its Origin, History and Physical Constitution}.
\newblock Cambridge University Press, Cambridge, 6th edition, 1976.

\bibitem[Caputo(1965)]{Caputo1965}
Michele Caputo.
\newblock The minimum strength of the {Earth}.
\newblock \emph{Journal of Geophysical Research}, 70\penalty0 (4):\penalty0
  955--963, 1965.
\newblock \doi{10.1029/jz070i004p00955}.

\bibitem[McKenzie(1967)]{McKenzie1967}
Dan~P. McKenzie.
\newblock Some remarks on heat flow and gravity anomalies.
\newblock \emph{Journal of Geophysical Research}, 72\penalty0 (24):\penalty0
  6261--6273, 1967.
\newblock \doi{10.1029/jz072i024p06261}.

\bibitem[Backus(1967)]{Backus1967}
George~E. Backus.
\newblock Converting vector and tensor equations to scalar equations in
  spherical coordinates.
\newblock \emph{Geophysical Journal of the Royal Astronomical Society},
  13\penalty0 (1--3):\penalty0 71--101, 1967.
\newblock \doi{10.1111/j.1365-246x.1967.tb02147.x}.

\bibitem[Johnson-McDaniel and Owen(2013)]{JohnsonMcDaniel2013}
Nathan~K. Johnson-McDaniel and Benjamin~J. Owen.
\newblock Maximum elastic deformations of relativistic stars.
\newblock \emph{Physical Review D}, 88\penalty0 (4):\penalty0 044004, 2013.
\newblock \doi{10.1103/physrevd.88.044004}.

\bibitem[Chandrasekhar(1969)]{Chandrasekhar1969}
Subrahmanyan Chandrasekhar.
\newblock \emph{Ellipsoidal Figures of Equilibrium}.
\newblock Yale University Press, New Haven, 1969.

\bibitem[Holsapple(2001)]{Holsapple2001}
Keith~A. Holsapple.
\newblock Equilibrium configurations of solid cohesionless bodies.
\newblock \emph{Icarus}, 154\penalty0 (2):\penalty0 432--448, 2001.
\newblock \doi{10.1006/icar.2001.6683}.

\bibitem[Holsapple(2004)]{Holsapple2004}
Keith~A. Holsapple.
\newblock Equilibrium figures of spinning bodies with self-gravity.
\newblock \emph{Icarus}, 172\penalty0 (1):\penalty0 272--303, 2004.
\newblock \doi{10.1016/j.icarus.2004.05.023}.

\bibitem[Kiss and Farkas-Tak\'{a}cs(2026)]{Kiss2026}
Csaba Kiss and Anik\'{o} Farkas-Tak\'{a}cs.
\newblock {Quaoar's} shape and gravity: Constraints on differentiation and
  nonhydrostatic support.
\newblock \emph{Publications of the Astronomical Society of the Pacific},
  138\penalty0 (12):\penalty0 124402, 2026.
\newblock \doi{10.1088/1538-3873/aecaf8}.

\bibitem[Artyushkov(1973)]{Artyushkov1973}
E.~V. Artyushkov.
\newblock Stresses in the lithosphere caused by crustal thickness
  inhomogeneities.
\newblock \emph{Journal of Geophysical Research}, 78\penalty0 (32):\penalty0
  7675--7708, 1973.
\newblock \doi{10.1029/jb078i032p07675}.

\bibitem[Turcotte et~al.(1981)Turcotte, Willemann, Haxby, and
  Norberry]{Turcotte1981}
D.~L. Turcotte, R.~J. Willemann, W.~F. Haxby, and J.~Norberry.
\newblock Role of membrane stresses in the support of planetary topography.
\newblock \emph{Journal of Geophysical Research: Solid Earth}, 86\penalty0
  (B5):\penalty0 3951--3959, 1981.
\newblock \doi{10.1029/JB086iB05p03951}.

\bibitem[Dahlen(1981)]{Dahlen1981}
F.~A. Dahlen.
\newblock Isostasy and the ambient state of stress in the oceanic lithosphere.
\newblock \emph{Journal of Geophysical Research: Solid Earth}, 86\penalty0
  (B9):\penalty0 7801--7807, 1981.
\newblock \doi{10.1029/jb086ib09p07801}.

\bibitem[Dahlen(1982)]{Dahlen1982}
F.~A. Dahlen.
\newblock Isostatic geoid anomalies on a sphere.
\newblock \emph{Journal of Geophysical Research: Solid Earth}, 87\penalty0
  (B5):\penalty0 3943--3947, 1982.
\newblock \doi{10.1029/jb087ib05p03943}.

\bibitem[Beuthe et~al.(2016)Beuthe, Rivoldini, and Trinh]{Beuthe2016}
Mikael Beuthe, Attilio Rivoldini, and Antony Trinh.
\newblock {Enceladus's} and {Dione's} floating ice shells supported by minimum
  stress isostasy.
\newblock \emph{Geophysical Research Letters}, 43\penalty0 (19):\penalty0
  10088--10096, 2016.
\newblock \doi{10.1002/2016gl070650}.

\bibitem[Beuthe(2021)]{Beuthe2021}
Mikael Beuthe.
\newblock Isostasy with {Love} -- {I}: Elastic equilibrium.
\newblock \emph{Geophysical Journal International}, 225\penalty0 (3):\penalty0
  2157--2193, 2021.
\newblock \doi{10.1093/gji/ggab073}.

\bibitem[Hemingway and Matsuyama(2017)]{Hemingway2017}
Douglas~J. Hemingway and Isamu Matsuyama.
\newblock Isostatic equilibrium in spherical coordinates and implications for
  crustal thickness on the {Moon}, {Mars}, {Enceladus}, and elsewhere.
\newblock \emph{Geophysical Research Letters}, 44\penalty0 (15):\penalty0
  7695--7705, 2017.
\newblock \doi{10.1002/2017gl073334}.

\bibitem[Bott and Smith(1958)]{BottSmith1958}
M.~H.~P. Bott and R.~A. Smith.
\newblock The estimation of the limiting depth of gravitating bodies.
\newblock \emph{Geophysical Prospecting}, 6\penalty0 (1):\penalty0 1--10, 1958.
\newblock \doi{10.1111/j.1365-2478.1958.tb01639.x}.

\bibitem[Parker(1974)]{Parker1974}
Robert~L. Parker.
\newblock Best bounds on density and depth from gravity data.
\newblock \emph{Geophysics}, 39\penalty0 (5):\penalty0 644--649, 1974.
\newblock \doi{10.1190/1.1440454}.

\bibitem[Parker(1975)]{Parker1975}
Robert~L. Parker.
\newblock The theory of ideal bodies for gravity interpretation.
\newblock \emph{Geophysical Journal of the Royal Astronomical Society},
  42\penalty0 (2):\penalty0 315--334, 1975.
\newblock \doi{10.1111/j.1365-246x.1975.tb05864.x}.

\bibitem[Ander and Huestis(1987)]{AnderHuestis1987}
Mark~E. Ander and Stephen~P. Huestis.
\newblock Gravity ideal bodies.
\newblock \emph{Geophysics}, 52\penalty0 (9):\penalty0 1265--1278, 1987.
\newblock \doi{10.1190/1.1442387}.

\bibitem[Yip and Leung(2017)]{Yip2017}
Kenny L.~S. Yip and P.~T. Leung.
\newblock Tidal {Love} numbers and moment--{Love} relations of polytropic
  stars.
\newblock \emph{Monthly Notices of the Royal Astronomical Society},
  472\penalty0 (4):\penalty0 4965--4981, 2017.
\newblock \doi{10.1093/mnras/stx2363}.

\bibitem[Rubincam(1979)]{Rubincam1979}
David~Parry Rubincam.
\newblock Gravitational potential energy of the {Earth}: A spherical harmonic
  approach.
\newblock \emph{Journal of Geophysical Research: Solid Earth}, 84\penalty0
  (B11):\penalty0 6219--6225, 1979.
\newblock \doi{10.1029/jb084ib11p06219}.

\bibitem[Cunden et~al.(2019)Cunden, Facchi, Ligab\`{o}, and Vivo]{Cunden2019}
Fabio~Deelan Cunden, Paolo Facchi, Marilena Ligab\`{o}, and Pierpaolo Vivo.
\newblock Third-order phase transition: Random matrices and screened {Coulomb}
  gas with hard walls.
\newblock \emph{Journal of Statistical Physics}, 175\penalty0 (6):\penalty0
  1262--1297, 2019.
\newblock \doi{10.1007/s10955-019-02281-9}.

\bibitem[Horn and Johnson(2013)]{HornJohnson2013}
Roger~A. Horn and Charles~R. Johnson.
\newblock \emph{Matrix Analysis}.
\newblock Cambridge University Press, Cambridge, 2nd edition, 2013.

\bibitem[Kopal(1960)]{Kopal1960}
Zden\v{e}k Kopal.
\newblock \emph{Figures of Equilibrium of Celestial Bodies}.
\newblock University of Wisconsin Press, Madison, 1960.

\bibitem[Dahlen and Tromp(1998)]{DahlenTromp1998}
F.~A. Dahlen and Jeroen Tromp.
\newblock \emph{Theoretical Global Seismology}.
\newblock Princeton University Press, Princeton, 1998.

\bibitem[Brezis(2011)]{Brezis2011}
Haim Brezis.
\newblock \emph{Functional Analysis, Sobolev Spaces and Partial Differential
  Equations}.
\newblock Springer, New York, 2011.

\bibitem[Phelps(2001)]{Phelps2001}
Robert~R. Phelps.
\newblock \emph{Lectures on {Choquet's} Theorem}, volume 1757 of \emph{Lecture
  Notes in Mathematics}.
\newblock Springer, Berlin, 2nd edition, 2001.

\bibitem[Courant and Hilbert(1953)]{CourantHilbert1953}
Richard Courant and David Hilbert.
\newblock \emph{Methods of Mathematical Physics, Vol.~1}.
\newblock Interscience, New York, 1953.

\bibitem[Dziewonski and Anderson(1981)]{Dziewonski1981}
Adam~M. Dziewonski and Don~L. Anderson.
\newblock Preliminary reference {Earth} model.
\newblock \emph{Physics of the Earth and Planetary Interiors}, 25\penalty0
  (4):\penalty0 297--356, 1981.
\newblock \doi{10.1016/0031-9201(81)90046-7}.

\bibitem[Chambat et~al.(2010)Chambat, Ricard, and Valette]{Chambat2010}
Fr\'{e}d\'{e}ric Chambat, Yanick Ricard, and Bernard Valette.
\newblock Flattening of the {Earth}: Further from hydrostaticity than
  previously estimated.
\newblock \emph{Geophysical Journal International}, 183\penalty0 (2):\penalty0
  727--732, 2010.
\newblock \doi{10.1111/j.1365-246x.2010.04771.x}.

\bibitem[Williams et~al.(2014)Williams, Konopliv, Boggs, Park, Yuan, Lemoine,
  Goossens, Mazarico, Nimmo, Weber, et~al.]{Williams2014}
James~G. Williams, Alex~S. Konopliv, Dale~H. Boggs, Ryan~S. Park, Dah-Ning
  Yuan, Frank~G. Lemoine, Sander Goossens, Erwan Mazarico, Francis Nimmo,
  Renee~C. Weber, et~al.
\newblock Lunar interior properties from the {GRAIL} mission.
\newblock \emph{Journal of Geophysical Research: Planets}, 119\penalty0
  (7):\penalty0 1546--1578, 2014.
\newblock \doi{10.1002/2013je004559}.

\bibitem[Wieczorek et~al.(2013)Wieczorek, Neumann, Nimmo, Kiefer, Taylor,
  Melosh, Phillips, Solomon, Andrews-Hanna, Asmar, et~al.]{Wieczorek2013}
Mark~A. Wieczorek, Gregory~A. Neumann, Francis Nimmo, Walter~S. Kiefer,
  G.~Jeffrey Taylor, H.~Jay Melosh, Roger~J. Phillips, Sean~C. Solomon,
  Jeffrey~C. Andrews-Hanna, Sami~W. Asmar, et~al.
\newblock The crust of the {Moon} as seen by {GRAIL}.
\newblock \emph{Science}, 339\penalty0 (6120):\penalty0 671--675, 2013.
\newblock \doi{10.1126/science.1231530}.

\bibitem[St\"{a}hler et~al.(2021)St\"{a}hler, Khan, Banerdt, Lognonn\'{e},
  Giardini, Ceylan, Drilleau, Duran, Garcia, Huang, et~al.]{Stahler2021}
Simon~C. St\"{a}hler, Amir Khan, W.~Bruce Banerdt, Philippe Lognonn\'{e},
  Domenico Giardini, Savas Ceylan, M\'{e}lanie Drilleau, A.~Cecilia Duran,
  Rapha\"{e}l~F. Garcia, Quancheng Huang, et~al.
\newblock Seismic detection of the {Martian} core.
\newblock \emph{Science}, 373\penalty0 (6553):\penalty0 443--448, 2021.
\newblock \doi{10.1126/science.abi7730}.

\bibitem[Margot et~al.(2012)Margot, Peale, Solomon, Hauck, Ghigo, Jurgens,
  Yseboodt, Giorgini, Padovan, and Campbell]{Margot2012}
Jean-Luc Margot, Stanton~J. Peale, Sean~C. Solomon, Steven~A. Hauck, Frank~D.
  Ghigo, Raymond~F. Jurgens, Marie Yseboodt, Jon~D. Giorgini, Sebastiano
  Padovan, and Donald~B. Campbell.
\newblock {Mercury's} moment of inertia from spin and gravity data.
\newblock \emph{Journal of Geophysical Research: Planets}, 117\penalty0
  (E12):\penalty0 E12009, 2012.
\newblock \doi{10.1029/2012je004161}.

\bibitem[Margot et~al.(2021)Margot, Campbell, Giorgini, Jao, Snedeker, Ghigo,
  and Bonsall]{Margot2021}
Jean-Luc Margot, Donald~B. Campbell, Jon~D. Giorgini, Joseph~S. Jao,
  Lawrence~G. Snedeker, Frank~D. Ghigo, and Amber Bonsall.
\newblock Spin state and moment of inertia of {Venus}.
\newblock \emph{Nature Astronomy}, 5:\penalty0 676--683, 2021.
\newblock \doi{10.1038/s41550-021-01339-7}.

\bibitem[Park et~al.(2016)Park, Konopliv, Bills, Rambaux, Castillo-Rogez,
  Raymond, Vaughan, Ermakov, Zuber, Fu, et~al.]{Park2016}
R.~S. Park, A.~S. Konopliv, B.~G. Bills, N.~Rambaux, J.~C. Castillo-Rogez,
  C.~A. Raymond, A.~T. Vaughan, A.~I. Ermakov, M.~T. Zuber, R.~R. Fu, et~al.
\newblock A partially differentiated interior for {(1) Ceres} deduced from its
  gravity field and shape.
\newblock \emph{Nature}, 537:\penalty0 515--517, 2016.
\newblock \doi{10.1038/nature18955}.

\bibitem[Ermakov et~al.(2017)Ermakov, Fu, Castillo-Rogez, Raymond, Park,
  Preusker, Russell, Smith, and Zuber]{Ermakov2017}
Anton~I. Ermakov, Roger~R. Fu, Julie~C. Castillo-Rogez, Carol~A. Raymond,
  Ryan~S. Park, Frank Preusker, Christopher~T. Russell, David~E. Smith, and
  Maria~T. Zuber.
\newblock Constraints on {Ceres'} internal structure and evolution from its
  shape and gravity measured by the {Dawn} spacecraft.
\newblock \emph{Journal of Geophysical Research: Planets}, 122\penalty0
  (11):\penalty0 2267--2293, 2017.
\newblock \doi{10.1002/2017je005302}.

\bibitem[Park et~al.(2019)Park, Vaughan, Konopliv, Ermakov, Mastrodemos,
  Castillo-Rogez, Joy, Nathues, Polanskey, Preusker, Raymond, Roatsch, Russell,
  and Zuber]{Park2019_Ceres}
R.~S. Park, A.~T. Vaughan, A.~S. Konopliv, A.~I. Ermakov, N.~Mastrodemos, J.~C.
  Castillo-Rogez, S.~P. Joy, A.~Nathues, C.~A. Polanskey, F.~Preusker, C.~A.
  Raymond, T.~Roatsch, C.~T. Russell, and M.~T. Zuber.
\newblock High-resolution shape model of {Ceres} from stereophotoclinometry
  using {Dawn} imaging data.
\newblock \emph{Icarus}, 319:\penalty0 812--827, 2019.
\newblock \doi{10.1016/j.icarus.2018.10.024}.

\bibitem[Russell et~al.(2012)Russell, Raymond, Coradini, McSween, Zuber,
  Nathues, De~Sanctis, Jaumann, Konopliv, Preusker, et~al.]{Russell2012}
C.~T. Russell, C.~A. Raymond, A.~Coradini, H.~Y. McSween, M.~T. Zuber,
  A.~Nathues, M.~C. De~Sanctis, R.~Jaumann, A.~S. Konopliv, F.~Preusker, et~al.
\newblock {Dawn} at {Vesta}: Testing the protoplanetary paradigm.
\newblock \emph{Science}, 336\penalty0 (6082):\penalty0 684--686, 2012.
\newblock \doi{10.1126/science.1219381}.

\bibitem[Ermakov et~al.(2018)Ermakov, Park, and Bills]{Ermakov2018}
A.~I. Ermakov, R.~S. Park, and B.~G. Bills.
\newblock Power laws of topography and gravity spectra of the solar system
  bodies.
\newblock \emph{Journal of Geophysical Research: Planets}, 123\penalty0
  (8):\penalty0 2038--2064, 2018.
\newblock \doi{10.1029/2018je005562}.

\bibitem[Iess et~al.(2014)Iess, Stevenson, Parisi, Hemingway, Jacobson, Lunine,
  Nimmo, Armstrong, Asmar, Ducci, and Tortora]{Iess2014}
Luciano Iess, D.~J. Stevenson, M.~Parisi, D.~Hemingway, R.~A. Jacobson, J.~I.
  Lunine, F.~Nimmo, J.~W. Armstrong, S.~W. Asmar, M.~Ducci, and P.~Tortora.
\newblock The gravity field and interior structure of {Enceladus}.
\newblock \emph{Science}, 344\penalty0 (6179):\penalty0 78--80, 2014.
\newblock \doi{10.1126/science.1250551}.

\bibitem[Schenk and McKinnon(2024)]{SchenkMcKinnon2024}
Paul~M. Schenk and William~B. McKinnon.
\newblock New global topography of {Enceladus}: Hypsometry, basins, spherical
  harmonics, shell thickness, and true polar wander revisited.
\newblock \emph{Icarus}, 408:\penalty0 115827, 2024.
\newblock \doi{10.1016/j.icarus.2023.115827}.

\end{thebibliography}
\end{document}